\documentclass{article}
\usepackage{graphicx} 
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage{xcolor}
\usepackage{tikz}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cR}{\mathcal R}
\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\hd}[1]{\paragraph{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert_{\rm var}}
\renewcommand{\epsilon}{\varepsilon}

\newif\ifdraftcomments
\draftcommentstrue

\definecolor{alexpurple}{HTML}{800080}
\definecolor{hannapink}{HTML}{B6316C}
\definecolor{billblue}{HTML}{0000FF}

\title{Optimal List Labeling}
\author{
  Michael A. Bender\thanks{Supported by NSF grants CCF-2247577 and IIS-2551616, Broadcom, Sandia National Laboratories, and the John L. Hennessy Chaired Professorship}\\
  Stony Brook University
  \and
  Alex Conway\thanks{Supported by NSF grants CNS-2504470 and IIS-2551615}\\
  Cornell University
  \and
  Mart\'in Farach-Colton\thanks{Supported in part by NSF grants IIS-2551614, CCF-2420942, CCF-2247576, and CCF-2230742, and by the Leonard J. Shustek Professorship}\\
  New York University
  \and
  Hanna Koml\'os\\
  Max Planck Institute for Informatics
  \and
  Michal Kouck\'y\thanks{Partially supported by Charles Univ.\ project UNCE 24/SCI/008}\\
  Charles University
  \and
  William Kuszmaul\thanks{Partially supported by NSF grant CNS-2504471, by NSF CAREER award CCF-2542165, and by a Jane Street Research Grant}\\
  Carnegie Mellon University
  \and
  Michael Saks\\
  Rutgers University
}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We give a randomized list-labeling algorithm that stores up to $n$ elements in $\lceil(1+\epsilon)n\rceil$ slots with amortized expected cost $O(\epsilon^{-1}\log n)$ per operation, uniformly for $0<\epsilon\le 1$. For constant $\epsilon$, this settles the complexity of the list-labeling problem at $\Theta(\log n)$. Thus the cost of keeping a changing set of elements in sorted order in a linear-size array with constant fractional slack is asymptotically no greater than the cost of maintaining a classical binary search tree.
\end{abstract}

\section{Introduction}

First introduced in 1981 by Itai, Konheim, and Rodeh \cite{IKR81}, the \emph{list-labeling problem} (also known as the \emph{sparse-table problem} \cite{IKR81} and the \emph{dynamic sorting problem} \cite{kuszmaul-thesis}) captures the following basic task. We must store a dynamically changing set of up to $n$ elements in sorted order in an array of $m$ slots, with at most one element per slot. Elements are inserted and deleted over time by an oblivious adversary, and on each operation the \emph{cost} that the algorithm pays is the number of elements that the algorithm chooses to move within the array (i.e., the number of elements whose position or ``label'' changes). Our main focus is the \emph{linear regime}, where $m = \lceil(1+\epsilon)n\rceil$ for some constant $\epsilon > 0$. We also give an explicit bound when $\epsilon$ decreases with $n$.

The classic solution to the list-labeling problem \cite{IKR81} is a simple algorithm that achieves $O(\log^2 n)$ amortized cost per operation. Despite a great deal of work on variations of this algorithm \cite{Willard82,Willard86,Willard92,Zhang93,BCDFZ02,BenderHu07,BirdSa07,BBJKMPSSZ16,BFGKM17,DFGK17,BCFKK24}, and on applications to both theory \cite{Dietz82,Tsakalidis84,DS87,BCDFZ02,BDF05,BDIW04,BFJ02} and practice \cite{BenderHu07,WX18,WX21,PWXB21}, the basic question of whether the $\log^2 n$ bound could be improved remained open for nearly four decades. On the lower bound side, it was shown that $\log^2 n$ is optimal for large classes of algorithms, including smooth algorithms \cite{DZ90} and deterministic algorithms \cite{BKS15}. But, for algorithms outside these classes, the best known lower bound stood at $\Omega(\log n)$ \cite{DSZ04,BKS13}.

Then, in 2022, Bender, Conway, Farach-Colton, Koml\'os, Kuszmaul, and Wein~\cite{BCFKKW22} showed how to break through the $\log^2 n$ barrier, obtaining an algorithm with expected cost $O(\log^{3/2} n)$. A major idea behind their solution was to leverage a property from the privacy literature known as \emph{history independence} in order to provably limit the adversary's ability to force the data structure into bad states. They also proved that this $O(\log^{3/2} n)$ bound is optimal among history independent algorithms, suggesting that the bound might in fact be optimal in general.

In 2024, however, Bender, Conway, Farach-Colton, Koml\'os, Kouck\'y, Kuszmaul, and Saks~\cite{BCFKKKS24} gave an alternative algorithm that achieves amortized expected cost $O(\log n \cdot (\log \log n)^3)$. The new algorithm was, in some sense, the opposite of history independent: it decomposed the array into a tree, and embedded in each node a statistical predictor to anticipate where future insertions would go, rebuilding subtrees based on these predictions. Somewhat remarkably, this predictions-based approach was able to achieve a better bound not just on specific highly-structured sequences of operations, but even on worst-case inputs.

What has remained open is whether the optimal complexity is, in fact, $O(\log n)$, or whether there is a lower bound of the form $\omega(\log n)$. This problem is also listed as one of the top 500 open questions in the TCS500 benchmark~\cite{TCS500}.

\paragraph{This paper: an $O(\log n)$ solution.} We resolve this question by giving a randomized algorithm that achieves $O(\log n)$ expected amortized cost per operation for constant $\epsilon$.
\begin{theorem}\label{thm:main}
For every $0<\epsilon\le 1$, there is a randomized list-labeling algorithm that stores up to $n$ elements in an array of $\lceil(1+\epsilon)n\rceil$ slots and incurs amortized expected cost $O(\epsilon^{-1}\log n)$ per insertion and deletion. The implicit constant is absolute.
\end{theorem}

On a word RAM, the algorithm of Theorem~\ref{thm:main} uses $O(n)$ words of auxiliary space and $O(n + \epsilon^{-1}T \log n)$ expected time on a sequence of $T$ operations (Section~\ref{sec:prelims} and Appendix~\ref{sec:ram}). For $\epsilon>1$ we can use the algorithm with $\epsilon=1$ on the first $2n$ slots.

For constant $\epsilon$, this result settles the complexity of the list-labeling problem. Moreover, and somewhat counterintuitively, it implies that there is no asymptotic gap between the cost of maintaining a sorted array and the cost of maintaining a balanced binary search tree. Both methods of keeping data sorted incur the same fundamental $O(\log n)$ cost per operation.

\paragraph{Packed-memory arrays.}
What if we also require a constant bound on the number of empty
slots between successive live keys? Theorem~\ref{thm:packed-tight}
achieves this guarantee for every outcome of the random choices
with the same $O(\epsilon^{-1}\log n)$ amortized expected moves
and time per update. It uses the fixed-density construction of the
companion draft~\cite{packed-proof} only in sufficiently sparse subarrays.
We also give a simpler variant that uses just one layout throughout
and costs $O((\epsilon^{-1}+\log\log n)\log n)$ per update
(Theorem~\ref{thm:packed}). Both variants handle deletions directly.

\paragraph{High-level technical approach.}
Consider an array of $4n$ slots that initially holds $n$ elements in sorted order. Our goal is to insert up to $n$ more elements at an amortized expected cost of $O(\log n)$ moves per insertion. Throughout these insertions, at least half the slots in the array are free.

At a basic level, our algorithm builds on the predictions-based framework developed in~\cite{BCFKKKS24}. As in \cite{BCFKKKS24}, the algorithm maintains a nearly balanced binary tree over the elements; each node owns a contiguous subarray and divides it between its two children; each node uses its history of past insertions to \emph{predict} which child will receive more future insertions; and then each node performs rebuilds in which it skews its division of space toward the child it thinks will get more insertions.

The difficulty is the cost of rebuilding nodes in order to act on predictions: rebuilding a node with $s$ elements costs $s$. The node's ``lifetime'' is only $O(s)$ insertions, and intuitively the node needs to be able to react to insertion trends which last (potentially) much shorter than the lifetime of the node. But, if the node performs $\omega(1)$ rebuilds during those $O(s)$ insertions, then that alone would cause the node to incur $\omega(1)$ amortized cost per operation; and, indeed, this bottleneck is the main reason that the algorithm in \cite{BCFKKKS24} incurs cost $\omega(\log n)$.

To get around this bottleneck, our algorithm coordinates rebuilds among nearby nodes in the tree. The key observation is that rebuilding a subtree of $s$ elements costs $s$ whether we are acting on a single node's prediction or acting on the predictions of multiple nodes in that subtree at once: once we know the new space allocations for those nodes, we can move every element directly to its new slot in a single rebuild. We therefore partition the levels of the tree into \emph{groups} of consecutive levels and have the root of each group periodically rebuild its subtree at randomly chosen times, implementing the predictions for all nodes in the group at once. This effectively parallelizes the rebuild work across all $G$ levels of the group, allowing nodes to update their predictions $\omega(1)$ times during their lifetimes while paying only $O(1)$ amortized cost per level. Note that, because different predictions vary in strength and duration (and in how frequently they need to be updated), our algorithm actually uses different group sizes for different scales of predictions: stronger or longer-range predictions are handled in small groups (or individually), while weaker, shorter-range predictions (which are updated more frequently) are shared across larger groups of levels, so that summed over all scales the expected rebuild cost remains $O(1)$ per level and $O(\log n)$ overall.

Coordinating rebuilds across a group, however, introduces a major challenge. Each node $v$ would naturally like to schedule its rebuilds according to its own ``prediction clock'' (i.e., based on how many insertions have reached $v$), since its predictions are about windows of its own insertions (e.g., whether the next $L$ insertions to $v$ will lean left or right). To share rebuilds with the rest of its group, $v$ is forced instead to run on the ``group clock'', which counts insertions reaching the group root $g$: if $v$ lies $d$ levels below $g$, a prediction intended for the next $L$ insertions to $v$ is implemented over the next $2^d L$ insertions to $g$. If insertions across the group are relatively balanced (so every node in the group sends roughly half of its insertions to each child), then $v$ receives roughly a $2^{-d}$ fraction of the insertions into $g$; the two clocks stay roughly synchronized, and there is no major problem. But if insertions are not balanced, the two clocks can drift significantly out of sync: during those $2^d L$ insertions into $g$, $v$ might receive far fewer or far more than $L$ insertions (or miss the start of its window altogether), making the rebuild useless, or even harmful, to $v$.

Crucially, though, this kind of clock desynchronization cannot happen on its own. The only way the number of insertions reaching $v$ can deviate significantly from a $2^{-d}$ fraction of the insertions reaching $g$ is if insertions were unevenly split somewhere along the path from $g$ to $v$. That means some ancestor $w$ higher up in the group must have seen a significant left/right imbalance during that exact same window. And a large left/right imbalance at $w$ is precisely the kind of event that $w$'s own predictions are designed to profit from. Thus, whenever clock drift spoils a prediction at a descendant $v$, there must be an ancestor $w$ higher up in the group that stands to earn a substantial gain from its own rebuilds. If we structure everything properly, this opens the door to a charging argument, where the prediction gains earned by imbalanced ancestors pay for the synchronization errors suffered by their descendants (and because the larger a group is the weaker, shorter-range predictions it concerns, we can argue that even in large groups, the potential losses at descendants are small enough to be absorbed by the gains at their ancestors).

Making this charging argument actually work comes with major technical difficulties. Most importantly, we have to design predictors that are much stronger than those used in previous work~\cite{BCFKKKS24}, because they must succeed under much ``rougher'' conditions. First, even when insertions across a group are fairly balanced (so no ancestor has a large enough imbalance to charge), the prediction and group clocks are still not perfectly aligned: waiting for the group's next rebuild and absorbing minor clock synchronization issues will slightly shift both endpoints of each prediction window. Our predictors therefore need to remain useful even in the face of small clock errors. Second, an imbalance at an ancestor does not need to persist until the end of its lifetime in order to break a descendant's clock. Even a temporary imbalance (such as a short burst of insertions going left, followed later by a compensating burst going right) is enough to throw off the group clock for a descendant running a shorter prediction, even though the two bursts cancel out over the ancestor's full lifetime. A predictor that only profits from a node's net imbalance would gain nothing here, leaving nothing to charge the descendant's loss against; our predictors must therefore be able to detect and profit from temporary imbalances across all time scales, even ones that subsequently get corrected. Designing an explicit prediction mechanism that succeeds under both of these rougher conditions is one of the main technical contributions of the paper, and it is what allows us to carry out the charging argument above to obtain an $O(\log n)$ bound.

\paragraph{What changes for packed-memory arrays?}
Alternately insert on the left of a cut and delete on its right.
The two sides get equally many visits, yet their populations move
in opposite directions. Following~\cite{packed-proof}, we bound each
population from above by counting every visit as an insertion and
from below by counting every visit as a deletion. Both bounds
depend on the same sequence of left and right visits. Thus we
can keep the predictor and the group clocks while handling
deletions directly.

For the full bound we use predictions to guard against crowding.
When a subtree becomes sufficiently sparse, we hand its $S$ keys
to a separate algorithm. Here the companion construction considers
several possible widths for each interval. Changing one of $K$
equally likely widths only affects the physical layout with
probability $1/K$, but computing the change still takes work.
We run this construction on buckets of $\Theta(B)$ keys, where
$B=2^{\sqrt{\log_2 S}}$ up to rounding. Over $U$ updates we
insert or delete only $O(U/B)$ buckets, so we can afford any
fixed polynomial in $\log S$
in auxiliary work per bucket update. Meanwhile the classical
$O(\log^2 B)$ cost of maintaining order and bounded gaps inside
a bucket is just $O(\log S)$.

\paragraph{Paper outline.}
Section~\ref{sec:prev} discusses previous work.
Section~\ref{sec:prelims} reduces the problem to insertions with constant slack, and
Section~\ref{sec:alg} describes the algorithm.
Section~\ref{sec:geometry} proves that every key always fits, whatever
the random choices. We then work backwards from the cost bound.
Section~\ref{sec:finish} shows how a potential $\Phi$ measuring crowding
pays for moves. Section~\ref{sec:potential} bounds the potential along
insertion paths assuming a Drift Inequality. Section~\ref{sec:reduction}
reduces this inequality to a guarantee on the gain from predictions,
the Shared See-Saw Lemma. Section~\ref{sec:loss} proves the lemma.
Appendix~\ref{sec:ram} describes the word RAM implementation.
Appendices~\ref{sec:packed} and~\ref{sec:packed-tight} extend the
algorithm to packed-memory arrays.

\paragraph{AI Usage. }This result was first obtained as part of a long-running discussion with GPT (the discussion ranged through models 6 through 6.3), which built on directions that the authors had proposed in their internal notes on the project. The discussion was primarily focused on developing an $\Omega(\log n (\log \log n)^2)$ lower bound for a large class of algorithms (which, in fact, we were able to obtain), and it was in an effort to break out of this class of algorithms (which performs per-node rebuilds) that GPT 6.3 was able to discover the initial version of the algorithm described in this paper. The introduction of this writeup is primarily human-written with assistance from AI for editing. The body of this writeup is drafted primarily by GPT 6.3 and Claude 5.5 with several rounds of guidance and feedback from the authors. This should be viewed as a preliminary draft -- the authors plan to update the writeup as they continue working on it.

\section{Previous Work}\label{sec:prev}

While our focus in this paper is the linear regime $m = (1+\epsilon)n$, list labeling has been studied across the full spectrum of array sizes $m$ (see~\cite{Saks18} for a survey). At the tightest extreme, when the array must be filled completely ($m = n$), the optimal amortized cost for deterministic algorithms jumps to $\Theta(\log^3 n)$ per insertion~\cite{Zhang93,BirdSa07,BKS15}. At the other extreme, when $m$ is polynomial in $n$, a folklore modification of the classic algorithm of Itai, Konheim, and Rodeh~\cite{IKR81} achieves $O(\log n)$ amortized cost, matching the $\Omega(\log n)$ lower bound that holds even for randomized algorithms~\cite{DSZ04,BKS13}. Between these two extremes sits the linear regime $m = (1+\epsilon)n$: here deterministic algorithms and smooth algorithms (those that rebalance by spreading elements evenly across a contiguous subarray) are both stuck at $\Theta(\log^2 n)$~\cite{IKR81,DZ90,BKS15}, whereas randomized algorithms progressed first to $O(\log^{3/2} n)$ via history independence~\cite{BCFKKW22} and then to $O(\log n \cdot (\log\log n)^3)$ via the See-Saw algorithm~\cite{BCFKKKS24}, on which our work builds. Taken together with these earlier bounds, our result reveals a somewhat surprising picture: once randomization is allowed, there is no asymptotic gap between the polynomial and linear regimes. For any constant $\epsilon > 0$, the optimal expected amortized cost is $\Theta(\log n)$ for every $m$ between $(1+\epsilon)n$ and $n^{O(1)}$.

Beyond expected amortized cost, a substantial body of work has explored stronger guarantees and related variants of the problem. Willard~\cite{Willard82,Willard86,Willard92} showed how to deamortize the classic $O(\log^2 n)$ bound to hold in the worst case per operation, and Bender et al.~\cite{BFGKM17} later gave a simpler deamortized construction. Devanny et al.~\cite{DFGK17} studied a per-element analogue called the \emph{online house-numbering problem}, which aims to minimize the maximum number of times any single element is moved rather than the total number of moves. Other work has sought to beat $O(\log^2 n)$ on structured workloads or with auxiliary advice: Bender and Hu~\cite{BenderHu07} introduced the \emph{adaptive packed-memory array}, which achieves $O(\log n)$ cost on common insertion patterns while retaining $O(\log^2 n)$ amortized cost in general, and McCauley et al.~\cite{MMNS23} studied list labeling with learned predictions. Privacy considerations also motivated history-independent packed-memory arrays~\cite{BBJKMPSSZ16}, a line of work that later culminated in the optimal history-independent bound of $O(\log^{3/2} n)$~\cite{BCFKKW22}. Finally, Bender et al.~\cite{BCFKK24} introduced \emph{layered list labeling}, showing how to combine multiple list-labeling algorithms so as to simultaneously inherit the best worst-case, adaptive, and expected bounds of each.

Much of the sustained interest in list labeling comes from its role as a building block in both theory and systems. On the theoretical side, list-labeling algorithms underlie the classical solutions to the \emph{order-maintenance problem}~\cite{Dietz82,Tsakalidis84,DS87,BCDFZ02}, which maintains a dynamic list supporting constant-time order queries between pairs of elements. In the systems and external-memory literature, where list-labeling structures are commonly known as \emph{packed-memory arrays}, their ability to keep elements in sorted order with good spatial locality has made them a key component of cache-oblivious B-trees and dynamic dictionaries~\cite{BDF05,BDIW04,BFJ02}, as well as practical systems for storing dynamic graphs~\cite{WX18,WX21,PWXB21}.

\section{Preliminaries}\label{sec:prelims}

We reduce Theorem~\ref{thm:main} to an insertion problem in which the
array starts one quarter full and never becomes more than half full.

\hd{Problem and cost model.}
Following standard terminology, we refer to the stored elements as
\emph{keys}. The array has $m=\lceil(1+\epsilon)n\rceil$ slots, each
holding at most one key, and the keys appear in sorted order. An update
either inserts a key into a specified gap of the list or deletes the key
of a specified rank. Its cost is the number of surviving keys that move
to a different slot. The adversary is oblivious, so the sequence of
updates is fixed before the algorithm makes its random choices.
As usual, we measure amortized costs starting from an empty array.
For running times we use a word RAM with random words of
$\Theta(\log(n+2))$ bits.

\begin{lemma}[Insertions with constant slack]\label{lem:constant-slack}
Given a sorted list of $n\ge1$ keys, a randomized algorithm can
place them in an array of $4n$ slots and process insertions by rank
online. For every fixed sequence of $T\le n$ insertions, the expected
number of moves after initial placement is $O(T\log(n+2))$.
On the word RAM the algorithm uses $O(n)$ auxiliary words and
$O(n+T\log(n+2))$ expected time, including initial placement.
\end{lemma}

We first show how this lemma gives the general result. The rest of
the main text proves the move bound in the lemma, and
Appendix~\ref{sec:ram} proves its space and time bounds.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:constant-slack}]
Let $n$ denote the maximum number of live keys in the original
problem and let $T$ be the number of updates, including deletions.

\hd{Reducing to insertions with constant slack.}
We want the analysis of the tree to start with a constant fraction
of the slots free, even when $\epsilon$ is small. To do this, we group
consecutive keys into \emph{packets}. A packet occupies one slot in a
virtual array and as many consecutive slots in the physical array as
it has keys. The trick is to keep the size of every packet fixed
throughout a phase, even when we insert a key into its middle.

If $m-n<4$, simply repack on every update, at cost $O(n)=O(1/\epsilon)$.
Otherwise set
\[
       n'=\left\lfloor\frac{m-n}{4}\right\rfloor,\qquad
       \kappa=\left\lceil\frac{n}{n'}\right\rceil .
\]
Then $n'=\Theta(\epsilon n)$ and $\kappa=O(1/\epsilon)$. A phase lasts
$n'$ updates. At its start, divide the live list into packets of
$\kappa$ keys each, except possibly for a shorter last packet. Since
$\kappa n'\ge n$, we have at most $n'$ packets. Append dummy singletons
to bring the count to exactly $n'$. Place these packets in a virtual
array of $4n'$ slots using the initial layout of
Lemma~\ref{lem:constant-slack} with $n'$ starting keys.

\hd{One new packet per insertion.}
A deletion just marks the key as deleted. To insert, find the packet
containing the next live key. Within that packet, insert just before
the live key, then take the first key of the enlarged packet and
place it in a new singleton immediately before the old packet.
For example, inserting $y$ between $x$ and $z$ in $(w,x,z)$ gives
the two packets $(w)$ and $(x,y,z)$. If there is no next live key,
insert the new key as a singleton before the first dummy, or at the
end if there are no dummies. Marks stay with their keys. At the
phase boundary discard the marked and dummy keys and start over.

Concatenating the packets and ignoring marked and dummy keys gives
exactly the live list. The virtual algorithm sees only the packet
identities, which persist even when the contents change. Since the
packet contents depend only on the input, the ranks of the virtual
insertions are fixed independently of the random choices. The virtual
population stays between $n'$ and $2n'$.

\hd{Translating moves.}
Expand each occupied virtual slot into its packet and each empty
slot into one empty physical slot. If the phase starts with $a$ live
keys in $k$ non-dummy packets, the expanded array has length
$4n'+a-k\le m$. This length stays fixed, since each new packet
is a singleton.

How many physical keys move when a packet changes slots?
A packet $A$ in virtual slot $i$ starts at physical slot
\[
                    i+\sum_{B\text{ before }A}(|B|-1).
\]
The sum stays fixed for the lifetime of $A$. Old packets keep their
sizes and relative order, and new packets add zero to the sum.
Thus a packet that keeps its virtual slot also keeps its physical
slots. If $c$ old packets move, at most $\kappa(c+1)$ physical keys
move, counting also the keys of the one packet whose contents may
have changed.

If a phase contains $t$ insertions, then $t\le n'$, so
Lemma~\ref{lem:constant-slack} gives $O(t\log(n'+2))$ expected packet
moves. This also covers a final partial phase. Each completed phase
pays $O(n)$ moves to set up the next one. There are at most $T/n'$
such boundaries, and the initial placement from an empty list moves
no live keys. Summing over all phases gives
\[
       O\big(\kappa T\log(n'+2)+nT/n'\big)
          =O\big(\epsilon^{-1}T\log(2+\epsilon n)\big)
\]
expected moves, proving the theorem. With a supplied initial list
we pay at most one additional move per initial key.

\hd{Implementing the reduction.}
Keep an order-statistic tree on the physical keys, including marked
keys, with counts of live keys. Link each key to its packet in a
second order-statistic tree on all packet identities. In
$O(\log(n+2))$ time we can mark a deletion or find an insertion's
successor and the rank of its packet. At the right end we keep a
pointer to the first dummy, if any. Only the inserted key and the
key placed in the new singleton need new packet links.

Store with each packet the fixed sum in its physical position formula.
A new singleton inserted before a packet copies that packet's sum.
At the end of the list use $a-k$. Thus we can find the destination
of a moved packet in constant time. Copying a packet or changing its
contents takes $O(\kappa)$ time, using linear temporary space to
avoid overwriting keys.

Since $\kappa n'=O(n)$, building both trees and initializing the
arrays costs $O(n)$ time per phase. The lemma gives $O(n'+t\log(n'+2))$
expected time in a phase with $t$ insertions. Even allowing
$O(\kappa)$ time per step of that algorithm, the total expected time is
\[
 O\big(n+(n/n')T+T\log(n+2)+\kappa T\log(n'+2)\big)
          =O\big(n+\epsilon^{-1}T\log(n+2)\big).
\]
The auxiliary space is $O(n)$ words. When $m-n<4$, direct repacking
also satisfies these bounds.
\end{proof}

\hd{Parameters and conventions.}
In Sections~\ref{sec:alg}--\ref{sec:loss} and Appendix~\ref{sec:ram}
we use $n$ and $T$ as in Lemma~\ref{lem:constant-slack}.
For ease of exposition, we suppress rounding of counts of slots,
keys, visits and levels except where it matters to the algorithm.
A \emph{dyadic power} is $2^i$ for an integer $i$. Fix one sufficiently
large absolute power of two $\lambda$. We describe the algorithm
for sufficiently large $n$ depending only on $\lambda$. For smaller
$n$ repack the array on every insertion.
The constants in the algorithm are large, and we make no attempt to
optimize them. Logarithms are natural unless a base is given. The
letters $c,C$ denote positive absolute constants, which can change
between occurrences. A subscript on $C$ allows dependence on that
parameter. We write $a_1\asymp a_2$ when the ratio of $a_1$ and $a_2$ is
bounded above and below by positive absolute constants.

\section{The Algorithm}\label{sec:alg}

An internal node of our tree predicts how its next insertions will
split between its two children. Giving the busier child more space
can require moving every key in the subtree. Our main idea is to use
those same moves to implement predictions at many levels of the tree
at once. We begin with a single node and then show how to coordinate
the predictions of a whole group. Table~\ref{tab:notation} collects
the notation.

\subsection{The tree}\label{sec:tree}

We start with $n$ keys in an array of $4n$ slots and process a fixed
sequence of $T\le n$ insertions by rank. Thus the array always has
at least two slots per key. Write $H=\lceil\log_2(n+2)\rceil$.
As in See-Saw~\cite{BCFKKKS24}, we maintain a binary tree over the
sorted list. The root holds all the keys and owns the entire array.
Each node holds a consecutive part of the list and owns a contiguous
subarray. Its \emph{population} is the number of keys it holds and its
\emph{width} is the number of slots it owns. The root has depth zero,
and the nodes at one depth form a \emph{level}.

\hd{Pivots and skews.}
An internal node divides both its keys and its slots between its
children. When we create the node, we put the first half of its keys
on the left and choose the last of these keys as the \emph{pivot}.
Every subsequent insertion that precedes the pivot goes left, and
every other insertion goes right. The pivot stays fixed for the
node's lifetime.

The algorithm implements its predictions by choosing the \emph{skew}
$x$ that divides the slots between the children. At a node of width
$m$, the left child gets the first
\begin{equation}
                  \left\lfloor m(1+x)/2\right\rfloor
                  \label{eq:split}
\end{equation}
slots and the right child gets the rest. Initially $x=0$. To act on
a prediction of more insertions on the left, we increase $x$. This
gives the left child more room without changing which keys go left.

\hd{Visits and lifetimes.}
An insertion \emph{visits} the nodes on its path from the root to a
leaf. At each internal node record the \emph{sign} of the visit,
$+1$ if it goes left and $-1$ if it goes right. The \emph{imbalance}
of an interval of visits is the sum of their signs.

Suppose a node starts with $s$ keys. Loosely, its \emph{slack} $b$
is the fraction of its slots that are empty at birth. We give the node
a \emph{visit limit} $h$ equal to a small constant times $b^4s$.
Thus the more crowded the node, the fewer insertions we allow before
replacing it. Both $b$ and $h$ stay fixed even if the node gains or
loses slots. Section~\ref{sec:details} gives the precise definitions.

After $h$ visits we \emph{replace} the node and its entire subtree,
choosing fresh medians. The time from birth to replacement is the
node's \emph{lifetime}. An operation at an ancestor can end it earlier.
We write $s_v,b_v,h_v$, and so on when we need to identify the node $v$.

\hd{Leaves.}
We stop splitting and make the node a \emph{leaf} if $sb^4<H^5$.
For constant $b$, this leaves only $O(\log^5 n)$ keys to maintain
locally. Within each leaf we use the classical deterministic
list-labeling algorithm~\cite{IKR81}. As we show in
Section~\ref{sec:geometry}, an $\Omega(b)$ fraction of the leaf's
slots stays empty throughout its lifetime. After a linear-cost
initial placement, each insertion costs $O(b^{-1}\log^2 s)$ amortized
moves, even if a rebuild cuts the sequence short
(Lemma~\ref{lem:leaf-cost}).

\subsection{Making and implementing a prediction}\label{sec:pred}

Consider a single internal node $v$. Its visits give us a sequence of
signs, one at a time. Just before a visit, we can use the signs seen
so far to predict the imbalance of the next $L$ visits. We call this
interval of visits a \emph{prediction window} $K$. Write $f_K$ for
the predicted imbalance, with $|f_K|\le L$, and $S_K$ for the actual
imbalance. For example, $f_K=L/2$ predicts that three quarters of the
visits will go left.

\hd{The prediction in See-Saw.}
In the See-Saw algorithm of FOCS~'24~\cite{BCFKKKS24}, a node chooses
a random window length at birth and divides its visits into consecutive
windows of that length. In each pair of windows it uses the imbalance
of the first to predict the imbalance of the second. For instance,
if six of the first eight visits go left, the node predicts an
imbalance of $6-2=4$ for the next eight visits. It skews the split
in favor of the left child for those eight visits, then returns to
an even split for the next pair.

How well does this prediction do? If the windows have imbalances
$S_1$ and $S_2$, the product $S_1S_2$ is positive when the same
child is busier in both windows and negative when the busier child
changes. We call this product the \emph{unscaled gain}. It is half
the difference between $(S_1+S_2)^2$ and $S_1^2+S_2^2$. The same
squares appear when we consider windows twice as long.

\hd{Predictions at several scales.}
Imagine making predictions at all scales and deciding separately
which ones to implement. Divide a \emph{parent window} $V$ into $B$
equal \emph{child windows} $V_1,\ldots,V_B$. Just before $V_i$
begins, we know the imbalance $X_i=\sum_{h<i}S_{V_h}$ so far in $V$.
For $B=2$ the See-Saw rule simply uses $X_2=S_{V_1}$ to predict
$S_{V_2}$. For general $B$ we can use $X_i$ as an unscaled prediction
for $V_i$. The resulting products satisfy
\begin{equation}
           2\sum_{i=1}^B X_i S_{V_i}
                 = S_V^2-\sum_{i=1}^B S_{V_i}^2 .
           \label{eq:basic}
\end{equation}
For a window of $B^k$ visits, repeat the rule inside each child
window down to single visits. Each square we subtract at one scale
reappears with a plus sign at the next. Each individual sign has
square one, so the total unscaled gain inside $V$ is exactly
$(S_V^2-|V|)/2$ on \emph{every} sequence of signs.

Our algorithm uses $B=2^{16}$. At the birth of $v$, round the visit
limit $h_v$ up to a power $N$ of $B$. Partition the integer visit
indices into windows of length $N$, shifting the partition by a
uniform integer modulo $N$. Recursively divide each window into $B$
equal child windows down to single visits. Visits start at index one,
and earlier indices have sign zero. For each child window $K$ that
starts at an actual visit we make a prediction based on the imbalance
so far in its parent. Thus $L=|K|\le N/B\le h_v$. Since $X_i$ can be
as large as $(B-1)L$ in magnitude, we scale the prediction down to
keep $|f_K|\le L$. Section~\ref{sec:details} gives the exact rule,
including two corrections that help when nodes share a rebuild.

\hd{Implementing predictions.}
Prediction windows at different scales can overlap. To \emph{implement}
a prediction we temporarily add a contribution $x_K$ of the same sign
as $f_K$ to the skew at $v$. The skew is the sum of all contributions
currently in force. A positive contribution helps on each left visit
and hurts on each right visit. Over the window its \emph{linear gain}
is $x_K S_K$ (Section~\ref{sec:reduction}). When we choose $x_K$
proportional to $f_K$, the gain is proportional to $f_K S_K$.

\hd{How often can we act on a prediction?}
Changing the skew can cost a move for every key in the subtree.
A node born with $s$ keys gets only $O(s)$ visits in its lifetime.
To spend $O(1)$ moves per visit at this level, we can afford only
$O(1)$ full rebuilds. How can we respond to trends lasting much
less than $s$ visits?

\subsection{Sharing rebuilds across levels}\label{sec:groups}

Suppose we want to change every split in the top $G$ levels of a
subtree with $s$ keys. We can compute each key's final slot from the
new skews along its path down the tree and move it there directly.
Updating all $G$ levels together costs at most
$s$ moves. In principle, we can now rebuild $G$ times as often for
the same cost per level.

\hd{Tiling the tree.}
Fix a group size $G$, measured in levels. Cut the tree just above
each positive depth that is a multiple of $G$. Each resulting tree is
a \emph{group}. Its top node $g$ is its \emph{group root}. For a node
$v$ in this group write $d$ for its distance from $g$, so
$0\le d<G$. The \emph{last level} of the group is
$k=\operatorname{depth}(g)+G-1$, even on a branch that ends sooner.

We use several tilings of the same tree, one for each size
\[
                 G=1,\ 2^{16},\ (2^{16})^2,\ \ldots,\qquad G\le H.
\]
Each node belongs to exactly one group of each size. Since each size
divides the next, two groups that meet are nested
(Figure~\ref{fig:groups}). A node can implement some predictions on
its own ($G=1$) and share others with many levels of the tree.
Section~\ref{sec:classes} determines which group handles each prediction.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.2cm,y=-.84cm,
    tile/.style={rounded corners=5pt,draw=teal!75!black,dashed,
                 line width=.65pt,fill=teal!7},
    vertex/.style={circle,inner sep=0pt,minimum size=5pt,fill=black}]
  \draw[rounded corners=7pt,line width=.8pt] (-4.13,-.55) rectangle (4.13,3.55);
  \draw[tile] (-2.46,-.36) rectangle (2.46,1.36);
  \foreach \x in {-3,-1,1,3}
    \draw[tile] (\x-.88,1.64) rectangle (\x+.88,3.36);
  \foreach \i in {0,...,3}
    \node[anchor=east,font=\small] at (-4.2,\i) {depth \i};
  \foreach \x in {-2,2} {
    \draw (0,0) -- (\x,1);
    \foreach \s in {-1,1} {
      \draw (\x,1) -- (\x+\s,2);
      \foreach \t in {-.5,.5} {
        \draw (\x+\s,2) -- (\x+\s+\t,3);
        \node[vertex] at (\x+\s+\t,3) {};
      }
      \node[vertex] at (\x+\s,2) {};
    }
    \node[vertex] at (\x,1) {};
  }
  \node[vertex] at (0,0) {};
\end{tikzpicture}
\caption{Two tilings, using sizes two and four for illustration.
The solid outline encloses a single four-level group. The dashed
outlines divide it into five two-level groups. A node at depth three
shares a rebuild with its parent in the smaller tiling and with the
root in the larger one.}
\label{fig:groups}
\end{figure}

\hd{What survives a rebuild?}
If every rebuild at $g$ replaced its children, the children would lose
the very histories on which their predictions were based. A
\emph{rebuild} on behalf of a group therefore preserves every node
in the affected subtree through the group's last level $k$, including
its pivot, visit history and active contributions. It replaces each
subtree rooted at level $k+1$ with a subtree of newly created nodes
(with empty visit histories). The contributions at the old nodes
disappear with them. We use the current skews to assign slots
throughout the affected subtree, repacking even the leaves that
survive. We use this rule both when starting predictions at $g$ and
when undoing them in smaller subtrees of the group.

\subsection{Coordinating predictions with clocks}\label{sec:clocks}

Sharing a rebuild requires the nodes to change their skews at the same
time. In See-Saw the length a node chooses at birth determines both
how far ahead it predicts and when it rebuilds. Two nodes may choose
quite different lengths. Even if we give them the same length, one
might receive all the next hundred insertions while the other receives
none. We will let each node make predictions on its own visits and
give the group root control over when to implement them.

\hd{Sampling predictions at a single node.}
Consider a node in See-Saw and fix a sequence of signs for its full
quota of $Q$ visits. Ignoring rounding, draw all the windows it could
use, for every possible choice of scale. At scale $i$ the windows
have length $L_i=Q/2^i$. See-Saw chooses this scale with probability
\[
             p_i=2^{-(i+1)}(1+i/i_{\max}),
             \qquad 1\le i\le i_{\max},
\]
where $i_{\max}$ is the largest scale index. The remaining probability
goes to scale zero, which has just one window and hence no prediction.

Represent the quota by $[0,Q)$. In each even-numbered window at
scale $i$, mark an initial interval of length
\[
                     p_iQ=\frac{L_i}{2}(1+i/i_{\max})\le L_i.
\]
Pick one point uniformly in $[0,Q)$ and select every prediction
whose marked interval contains the point.
For any particular even-numbered window, the probability of selecting
its prediction is exactly $p_i$, just as in See-Saw. What changes is
which predictions we select together. See-Saw selects all the
predictions at one scale. The random point can select predictions at
several scales, all available at the same instant.

In our algorithm a clock rings at a random time shared by the whole
group. We change both the predictions and their probabilities, but
we can still calculate the probability of selecting each prediction
separately.

\hd{Two clocks.}
The \emph{prediction clock} of $v$ counts visits to $v$. This is the
clock on which $v$ observes signs and predicts the imbalance of its
next $L$ visits. The \emph{group clock} counts visits to $g$. It
determines when a prediction takes effect and when it expires.
If every split along the path from $g$ to $v$ sends half the visits
each way, $v$ receives one visit for every $2^d$ visits to $g$ on
average. We therefore give the prediction a \emph{duration}
\[
                    W=2^d L \qquad\text{visits to }g.
\]
For example, a prediction for $L$ visits to the left child of $g$
and one for $2L$ visits to $g$ have the same duration.

The group clock rings once every $P$ visits to $g$, with a uniformly
random phase. An eligible prediction is \emph{available} for at most
the first $\delta W$ group visits after its window begins, where
$\delta$ is a small fraction. When the clock rings, a single rebuild
implements a \emph{batch} of available predictions. Each selected
prediction runs for its full duration starting at the ringing, unless
its node is replaced. Section~\ref{sec:when} specifies $P$, $\delta$
and the selection rule.

\hd{Compensating for the rarity of rebuilds.}
Ideally we would add $\lambda f_K/s_v$ to the skew at $v$ for all
visits in $K$. Suppose the prediction is available and would pass
the selection test at all $\delta W$ possible starts. Fix the visits
and predictions while leaving the phase uniform, as justified in
Section~\ref{sec:details}. Since $\delta W<P$ (Section~\ref{sec:skew}),
the probability of a ringing during those visits is
$p=\delta W/P=(\delta 2^d/P)L$. For a fixed node and clock this is
proportional to the window length. In the See-Saw example the same
proportionality holds within a factor of two.

When the clock rings, we amplify the skew by $1/p$.
If we could cover precisely the visits in $K$, with imbalance $S_K$,
the expected linear gain would be
\[
          p\cdot\frac{\lambda f_K}{s_v p}\,S_K
                    =\frac{\lambda f_K}{s_v}\,S_K .
\]
Thus sampling alone preserves the expected linear gain, even when
many predictions share a clock. We still have to pay for larger
skews, whose cost is quadratic, and for predictions that are
dropped or cover the wrong visits.

\hd{When the clocks disagree.}
Suppose $g$ sees two runs of visits,
\[
          \underbrace{+\,+\,\cdots\,+}_{2L\text{ visits}}\qquad
          \underbrace{-\,-\,\cdots\,-}_{2L\text{ visits}} .
\]
Over all $4L$ visits each child gets exactly half. Yet a prediction
for $L$ visits to the left child that takes effect at the start of
the first run covers $2L$ visits to that child. One that takes effect
at the start of the second run covers none.

The same $2L$ visits that spoil the child's timing give $g$ a chance
to profit from a large imbalance. More generally, whenever the clocks
disagree substantially, some split between $g$ and $v$ must have sent
unequal numbers of visits to its children. We want the gain at that
split to pay for the loss at $v$. How many levels can afford to share
a clock before these losses become too large?

\subsection{Which predictions can share a rebuild?}\label{sec:classes}

Two properties of a prediction determine how large a group it can use.

\hd{Weak predictions limit the loss from clock errors.}
Measure gain in units of predicted imbalance times actual imbalance,
leaving out the factor $\lambda/s_v$. In the example above, predicting
either run exactly would earn $(2L)^2$ at the parent. Now suppose the
child's prediction has $|f_K|\le aL$. If the clock makes it cover
$2L$ visits of imbalance $S'$ in place of the intended $L$ visits
of imbalance $S_K$, the resulting error is at most
\[
                  |f_K(S'-S_K)|\le aL(2L+L)=3aL^2.
\]
For this child, every possible start covers at most $2L$ visits.
Thus the bound holds after averaging over the clock phase, since
the amplification cancels the sampling probability. The parent and
child have comparable populations. A small $a$ therefore leaves
room for many descendants to charge losses to the same ancestor.
It also limits the combined effect of the amplified skews along a path.

\hd{Short predictions let a batch finish before the next ringing.}
Sharing across more levels lets the group clock ring more often.
Even a very weak prediction could then remain in force for many
ringings if its window were long. We want successive batches on the
same clock to be disjoint. When the populations along the path are
nearly balanced, $s_v\asymp 2^{-d}s_g$, so
\[
                         \frac{W}{s_g}\asymp\frac{L}{s_v}.
\]
Bounding the relative window length $L/s_v$ therefore bounds the
duration relative to the size of the group root. Together with the
visit limit and the choice of period, this will give $W\le P/2$
(Section~\ref{sec:skew}).

\hd{Prediction classes.}
Ignore zero predictions. Round
$\max\{|f_K|/L,L/s_v\}$ up to the smallest dyadic power
$a=a_j=2^{-j}$ that bounds it. We say the prediction and its
window $K$ have \emph{class} $j\ge0$.
Then
\begin{equation}
 |f_K|\le aL,\qquad L\le as_v,\qquad
 \text{either } |f_K|>aL/2\ \text{or } L>as_v/2 .
 \label{eq:class}
\end{equation}
At least one of the two bounds is tight within a factor of two.
A short window with a strong prediction and a long window with a
weak prediction both require a small group.

Fix $\nu=1/4096$. For class $j$ use the tiling of size
\[
             G_j=\max(1,z_j/\lambda)^{16},
              \qquad z_j=2^{\lfloor\nu j\rfloor}.
\]
Since $\lambda$ is a power of two, these are exactly the sizes
described in Section~\ref{sec:groups}, with classes for which $G_j>H$
omitted. When $z_j\le\lambda$, each node implements its own
predictions of class $j$. As $j$ grows, $G_j$ grows much more slowly
than $1/a_j$. Indeed $G_j\le z_j^{16}$ while $a_j\le z_j^{-4096}$.
Each group root has a separate clock for each class it handles,
even when several classes use the same tiling.

\subsection{Implementing a batch of predictions}\label{sec:when}

Starting a batch takes one rebuild. Ending it can be more expensive.
If the batch includes predictions of ten different durations, we
may have to undo its changes at ten different times. We will rebuild
only the affected subtrees at each expiration. We will also be
selective about starting a short prediction when much longer ones
cover the same keys.

\hd{Setting the clock.}
Fix a class $j$ and a group root $g$ for this class. Dropping the
subscript $j$, the parameters we use are
\begin{equation}
 z=2^{\lfloor\nu j\rfloor},\qquad G=\max(1,z/\lambda)^{16},
 \qquad \delta=\frac1{\lambda z^4},\qquad R=\frac{\lambda}{a^2}.
 \label{eq:params}
\end{equation}
Here $\delta$ limits the delay in starting a prediction and $R$
controls when to drop a short prediction because longer ones cover
the same keys. At the birth of $g$, round $b_g^2s_g/(\lambda^4 z^{10})$
up to a power of two $P\ge1$, the \emph{period} of its class-$j$
clock. Use fresh random bits to choose its \emph{phase} $\phi$ uniformly from
$\{0,\ldots,P-1\}$. The clock rings at visits $r\equiv\phi\pmod P$
to $g$, so its ringing probability at a given visit is $\pi=1/P$.
Visit numbers start at one.

\hd{Checking the path.}
Before allowing a node $v$ to use this clock, we check that the
populations and reference splits along the path from $g$ to $v$ are
nearly balanced. At $v$'s birth, for each split on this path let
$n_L,n_R$ be the current child populations and $x$ the skew used
to compute $v$'s reference width (Section~\ref{sec:details}). Require
\[
       \max\bigg\{|x|,\frac{|n_L-n_R|}{n_L+n_R}\bigg\}
                              \le\frac{1}{1000 G^2}.
\]
The empty path passes. Use the same decision throughout $v$'s lifetime.
This test ensures the comparison of populations in
Section~\ref{sec:classes}. Future visits may still be arbitrarily
imbalanced.

\hd{When is a prediction available?}
A prediction is \emph{eligible} if $f_K\ne0$, $G\le H$, $\delta L\ge1$
and the path passes the test. The \emph{origin} of the prediction is
the first visit in $K$. Suppose this is visit $r_0$ to $g$ and recall
that $W=2^dL$. At group visits
\[
                         r_0+1,\ldots,r_0+\delta W
\]
an eligible prediction is \emph{available} if $v$ still exists and
the next visit to $v$ would still belong to $K$. The current insertion
need not go to $v$. In particular, a single ringing can implement
predictions on both sides of $g$.

\hd{Selecting the batch.}
When the clock rings, consider all available predictions of class $j$
in the group. For each key $y$ currently in $g$, let $D(y)$ be the sum
of the durations of those predictions on its path with $|f_K|>aL/2$.
Let $\overline D_v$ be the average of $D(y)$ over the current keys of
$v$. Keep an available prediction at $v$ exactly when
\begin{equation}
                         R W\ge \overline D_v .
                         \label{eq:select}
\end{equation}
We apply this test simultaneously, computing every $D(y)$ before
discarding any predictions. The kept predictions form the \emph{batch}.

Why this test? Suppose we keep a prediction of duration $W$ at $v$
with $|f_K|>aL/2$. Every key $y$ of $v$ has $D(y)\ge W$, and the
average is at most $RW$. By Markov's inequality, at least half the
keys satisfy
\[
                        W\le D(y)\le 2RW .
\]
Charging the work of undoing the prediction to just these keys at
most doubles the charge per key. For a fixed key $y$, every duration
charged this way lies in $[D(y)/(2R),D(y)]$. This interval contains
at most $1+\log_2(2R)$ distinct powers of two.

The other predictions, those with $|f_K|\le aL/2$, have
$as_v/2<L\le as_v$ by \eqref{eq:class}. Hence $W\asymp as_g$ by
the path test. They add only $O(1)$ distinct durations in the entire
group, which is why we can omit them from $D(y)$.

\hd{Starting the batch.}
For each kept prediction add to the skew of its node $v$ the contribution
\begin{equation}
                 x_K=\frac{\lambda f_K}{s_v\,\pi\,\delta W}.
                 \label{eq:change}
\end{equation}
The denominator uses the nominal sampling probability $\pi\delta W$
from Section~\ref{sec:clocks}, even if some of the possible starts
are missed or rejected. After adding all contributions, rebuild
the subtree of $g$ once. An empty batch does nothing.

\hd{Undoing the changes.}
Keep each contribution for $W$ visits to $g$, including the visit
at which the clock rang, or until $v$ is replaced. For each distinct
duration, record the highest nodes with a kept prediction of that
duration, meaning those with no proper ancestor with such a prediction.
When the duration ends, subtract the surviving contributions of that
duration and rebuild the subtrees at the surviving recorded nodes.
Their subtrees are disjoint. All rebuilds for this batch use the same
last level $k$, even when they start below $g$.

\hd{Work per level.}
For a given duration the subtrees are disjoint, and each can grow
by at most a factor of two before it is rebuilt. Thus each key
present at the start pays $O(1)$ moves per charged duration.
Since $1+\log R=O_\lambda(1+j)=O_\lambda(z)$, the whole batch,
including expirations, costs $O_\lambda(zs_g)$ moves.
Suppose for now that $g$ has constant slack. Its clock rings with
probability $O_\lambda(z^{10}/s_g)$ per visit. Averaged over the
$G$ levels, the expected work per visit for this class is
\[
       \frac{\pi\cdot O_\lambda(zs_g)}{G}
       = O_\lambda\left(\frac{z^{10}}{s_g}\cdot
                    \frac{zs_g}{z^{16}}\right)
       = O_\lambda(z^{-5}).
\]
This is summable over classes since each dyadic $z$ occurs at most
$4096$ times. Section~\ref{sec:finish} gives the full charging
argument and handles crowded group roots.

\subsection{Processing an insertion}\label{sec:insert}

Several clocks may ring during one insertion. A rebuild can replace
the lower part of the insertion path, so we process the clocks in
increasing order of their last level $k$, breaking ties by increasing
class $j$. The part of the path through level $k$ then survives all
subsequent starts. Each insertion proceeds as follows.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item In order of $(k,j)$, check the clocks of group roots on the
current path and start the batches of the clocks that ring. At each
root the current visit number is one more than the count already
recorded there. Use the path left by preceding rebuilds and only
previously recorded signs.
\item Insert the key in the resulting leaf. Increment the visit count
of each node on the path and append one sign at each internal node.
\item If any nodes have reached their visit limits, replace the
highest such node and its subtree.
\item Process the expirations now due at surviving nodes in the same
order of $(k,j)$ as the starts.
\end{enumerate}

\subsection{Details}\label{sec:details}

\hd{Reference widths and visit limits.}
A rebuild can change the width of a node while preserving its visit
history. We want the visit limit to stay fixed as well. To that end we
compute the node's slack using only the splits that will stay fixed
throughout its lifetime.

Tag each skew contribution with the last level of the group that
implemented it. To compute the \emph{reference width} $m_0$ of a node
at level $\ell$, start with the whole array at the root and apply
\eqref{eq:split} down to the node. At each ancestor use only the
contributions tagged with levels strictly less than $\ell$. The
actual layout uses all contributions. A rebuild that changes any
contribution used in computing $m_0$ also replaces the node.
Thus $m_0$ is fixed, and for a node born with $s$ keys we set
\[
              b=1-s/m_0,\qquad h=b^4s/\lambda^{16}.
\]

\hd{Why shift the prediction windows?}
Even when the clocks agree closely, a prediction may start a little
late and end a little early or late. Only signs near the endpoints
can then change its gain. If the endpoints were known in advance,
the input could concentrate its imbalance there. With the random
shift in Section~\ref{sec:pred}, each visit has probability $1/L$
of starting a window of length $L$. Section~\ref{sec:small-errors}
uses this averaging to bound the loss at both endpoints.

\hd{Remembering peaks.}
Consider a window $V$ with the two runs from Section~\ref{sec:clocks}.
Every visit in the first half goes left and every visit in the
second half goes right. By the midpoint the first run has already
thrown off the child's clock. Yet $S_V=0$, so by \eqref{eq:basic}
the basic rule gives back all its earlier gain. To keep some of that
gain, we reduce the prediction in favor of the left child as the
imbalance falls back from its peak.

We track the running maximum and minimum of the imbalance at one
randomly chosen scale. At birth choose $r$ uniformly from the
multiples of $2^{-4H}$ in $[0,1)$, independently of the shift.
Set $q=r^{4096}$ and round $\max(1,qN)$ up to a power $m_*$ of $B$.
For each window $J$ of length $m_*$, let $F_J(t)$ be the sum of the
largest and smallest prefix sums in $J$ strictly before visit $t$,
including the empty prefix.

Let $K=V_i$ be child $i$ of $V$, let $t_V,t$ be the starts of $V,K$,
and put $X=X_i=S_{[t_V,t)}$. If $|V|\le m_*$, take the unique window
$J$ of length $m_*$ containing $V$ and set
\[
                     A_K=2X-\big(F_J(t)-F_J(t_V)\big).
\]
Otherwise set $A_K=0$. For example, if $V=J$ and the imbalance rises
to $M$ and then falls back to $M/2$ without going negative, the
running maximum is still $M$. At this point $2X=M$ but $A_K=0$.
This first term has stopped favoring the left child even though
it still leads by $M/2$ visits.

\hd{Rewarding short bursts.}
Now repeat the two runs many times. The largest prefix imbalance
stays at $|V|/2$, but each repetition can spoil another prediction at
the child. To earn a gain on each repetition we would like to track
peaks in windows comparable in length to a single run. The trouble
is that we choose $m_*=m$ with probability of order $(m/N)^\nu$,
which can be small for short runs.

We therefore add a term that depends on the imbalance \emph{per visit}.
For example, if all visits in the first half of $V$ go left, we
want the same chance of using this term halfway through $V$ whatever
the length of $V$. With $\ind$ denoting an indicator, our final
prediction for $K=V_i$ of length $L$ is
\begin{equation}
           f_K=\frac{A_K+X\,\ind_{\{|X|>q(B+2i)L\}}}{4B}.
           \label{eq:prediction}
\end{equation}
For $0\le y\le1$, $\Pr(q<y)$ differs from $y^\nu$ by at most
$2^{-4H}$. Thus the probability of including the second term is about
$(|X|/((B+2i)L))^\nu$. In the example, at $i=B/2+1$ we have
$X=BL/2$, so this probability is about $(1/(4+4/B))^\nu$,
independent of $L$. The factor $B+2i$ makes a sum telescope in
Section~\ref{sec:ideal-proof}. Since $|X|\le(i-1)L$ and $F_J$
changes by at most one per visit, the normalization ensures
$|f_K|\le L$.

The node can recover each prediction from its past signs when a
clock rings (Appendix~\ref{sec:ram}). It need not explicitly compute
every prediction as its window begins.

\hd{Which random choices can we fix?}
Use independent bits for every shift, scale choice and clock phase.
Fix the input. To determine the lifetimes, reference widths, pivots,
populations and signs through level $\ell$, it suffices to know the
shifts and scales at levels strictly above $\ell$ and the phases of
clocks with last level $k<\ell$. Indeed, every rebuild by a clock
with $k\ge\ell$ preserves all these nodes and the contributions used
in their reference widths. The same pivots therefore route the next
insertion and the same nodes reach their visit limits, giving the
claim by induction.

In particular, a node's signs are independent of its shift and scale.
For a group with last level $k$, also fix the shifts and scales at
level $k$. This determines the available predictions and selection
decisions at every possible start, and the visits each prediction
would cover. Each such start still has ringing probability $\pi$,
even after we fix the phases of earlier classes with the same last
level.

\begin{table}[htb]
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\hline
$s$, $m_0$ & Population at birth and reference width\\
$b$, $h$ & Slack $1-s/m_0$ and visit limit $b^4s/\lambda^{16}$\\
$x$ & Skew determining the split of slots in \eqref{eq:split}\\
$G$, $g$, $d$, $k$ & Group size in levels, group root, distance from $g$, last level\\
$K$, $L$, $f_K$ & Prediction window, its length in visits to $v$, predicted imbalance\\
$W=2^dL$ & Duration in visits to $g$\\
$j$, $a=2^{-j}$ & Prediction class and bound on both $|f_K|/L$ and $L/s_v$\\
$N$, $B$ & Longest window length and number of children per parent window\\
$P$, $\pi=1/P$ & Group clock period and ringing probability per visit to $g$\\
$\delta$, $R$ & Fraction of $W$ allowed for starting and factor in \eqref{eq:select}\\
$x_K$ & Skew contribution of a kept prediction\\
\hline
\end{tabular}
\caption{Notation for the algorithm.}\label{tab:notation}
\end{table}

\section{Deterministic correctness}\label{sec:geometry}

\textbf{Correctness is deterministic, even if every prediction is wrong.}

Can a node run out of space? Imagine a leaf that receives every
insertion while several ancestors simultaneously change their skews,
each giving more space to the other side. We need to bound both how
many keys the leaf gains and how many slots it loses.

\subsection{Limiting growth and skew}

\hd{How many keys can arrive?}
Recall that a node starts with $s$ keys, reference width $m_0$, and
slack $b=1-s/m_0$. Its reference layout has $m_0-s=bm_0\ge bs$
spare slots. Before the node is replaced it can receive at most
\[
       h=\frac{b^4s}{\lambda^{16}}=\alpha b^4s
       \qquad\text{visits, where }\alpha=\lambda^{-16}.
\]
Even if the node lives to its visit limit, the new keys use at most
a $b^3/\lambda^{16}$ fraction of these spare slots.

\hd{How much space can the predictions give away?}
Write $x_{v,j}$ for the total active skew of class $j$ at $v$.
We bound this skew using only the slacks on the path to $v$.

\begin{lemma}[Skew bound]\label{lem:skew}
Suppose that on the path from the root to an internal node $v$,
the slack $b$ is positive and $1/b$ changes by at most four across
each edge. Then for every outcome of the random choices, throughout
the lifetime of $v$,
\[
       |x_{v,j}|\le\frac{b_v^2a_j}{\lambda}\quad\text{for every }j,
       \qquad
       |x_v|\le\sum_j |x_{v,j}|\le\frac{2b_v^2}{\lambda}.
\]
\end{lemma}

Why the hypothesis on $1/b$? The clock at the group root $g$ is set
using $b_g$, but we need to bound the skew at $v$ in terms of $b_v$.
Across a group of $G$ levels, the hypothesis gives
$|1/b_v-1/b_g|\le 4G$, keeping the two slacks within a factor of two
when $1/b_g\ge 8G$. The induction starts at the root, where there
are no edges to check. At each node we use the bound on the edges
above it to control its skew, then use that skew bound to establish
the hypothesis on the edges to its children.

The crucial point is the square. Halving the slack cuts the bound
on the skew by a factor of four. We first show how this keeps $1/b$
from growing too quickly, then prove Lemma~\ref{lem:skew} in
Section~\ref{sec:skew}.

\subsection{Why the skews do not exhaust the slack}

There are two ways in which ancestors affect a node's space. The
splits above it determine how much slack it starts with. Later changes
to those splits can take away space while the node is still alive.
To add up the effects of successive splits, we work with the logarithm
of the number of slots per key. Write
\[
        u_v=\log(m_{0,v}/s_v)=-\log(1-b_v)
\]
for its reference value, and let $m_v,n_v$ be the current width
and population. We have $\min(u_v,1)/2\le b_v\le\min(u_v,1)$.

\begin{lemma}\label{lem:geometry}
For every outcome of the random choices, each node $v$ has
$b_v=\Omega(1/\log n)$ and throughout its lifetime
\[
       \left|\log\frac{m_v}{n_v}-u_v\right|\le \frac{b_v^2}{8}.
\]
\end{lemma}

\begin{proof}
We induct down the tree. The root holds at most $2n$ keys in $4n$
slots, so $b_{\rm root}\ge 1/2$ even when the root is replaced.
Its width never changes, so the change in log space per key is at most
$\log(1+\alpha b_{\rm root}^4)\le b_{\rm root}^2/8$.

We prove the width bound even for layouts that restore just a subset
of the classes omitted from the reference layout. This lets us apply
the bound at a parent when computing its child's reference width.
At the root the path has no edges, so Lemma~\ref{lem:skew} applies
immediately. At each subsequent node we use the parent's skew bound
to verify the lemma's hypothesis on the new edge.

\hd{From parent to child.}
Let $v$ be a child of $p$, and write $s,b,u$ for the parameters of
$p$. Since the pivot was a median and at most $\alpha b^4s$ keys have
arrived, the two children hold fractions $(1\pm d)/2$ of the keys
with $|d|\le\alpha b^4+1/s$. The skew $x$ in $v$'s reference layout
sums a subset of the classes at $p$, so Lemma~\ref{lem:skew} gives
$|x|\le 2b^2/\lambda$. Thus
\[
 |u_v-u|
 \le \underbrace{b^2/8}_{\text{change at }p}
      +\underbrace{|\log(1\pm x)-\log(1\pm d)|}_{\text{split at }p}
      +O(1/s)
 \le b^2/4 .
\]
Rounding costs $O(1/s)$ since the parent has width at least $s$ in
this layout, and $sb^4\ge H^5$ since it is internal. In particular
$u_v>0$ and $|b_v-b|\le b^2/4$. This is where the square pays off.
Since $b_v\ge 3b/4$, the \emph{reciprocal} of the slack changes by
at most a constant on each edge. In particular,
\begin{equation}
        \left|\frac1{b_v}-\frac1b\right|
         =\frac{|b_v-b|}{b_v b}\le 4 .
         \label{eq:reciprocal}
\end{equation}
This lets us apply Lemma~\ref{lem:skew} at $v$ if it is internal.
Each child starts with between $s/3$ and $2s/3$ keys. Thus
$s_v b_v^4=\Omega(H^5)$ even at leaves, and the depth is at most
$D=4H$. Even if every split on the path to depth $\ell$ is unfavorable,
\[
        \frac1{b_v}\le \frac1{b_{\rm root}}+4\ell
             =O(\log n).
\]

\hd{During the lifetime.}
Which ancestors can still take space away from $v$? If a rebuild
above $v$ has last level $k<\ell$, it replaces $v$ and gives
the new node fresh parameters. Otherwise the group making the
change contains level $\ell$. These are precisely the contributions
omitted from $v$'s reference width.

For class $j$, fewer than $G_j$ ancestors can contribute, and none
can if $G_j=1$. An ancestor $w$ at distance $i<G_j$ satisfies
$b_w\le (1+4i)b_v$ by \eqref{eq:reciprocal}. So its class-$j$ skew
is at most $O(G_j^2 b_v^2 a_j/\lambda)$ in magnitude. The same bound
holds for the change in the logarithm of its split fraction, since
each fraction stays close to $1/2$. Summing over ancestors and classes
gives
\[
       \left|\log\frac{m_v}{m_{0,v}}\right|
       \le \frac{C b_v^2}{\lambda}\sum_{j:G_j>1}G_j^3 a_j
           +O(1/s_v).
\]
The rounding errors sum to $O(1/s_v)$ in either layout because
ancestor populations increase geometrically going up the tree.
The sum over classes is bounded by an absolute constant. Indeed,
$G_j^3\le z_j^{48}$ while $a_j\le z_j^{-4096}$, and each dyadic
$z_j$ occurs at most $4096$ times. Thus the classes that can affect
$v$ from far above are also the weakest.

Finally, growth contributes at most
$\log(n_v/s_v)\le\alpha b_v^4$. Combining the two bounds gives
$|\log(m_v/n_v)-u_v|\le b_v^2/8$ for large $\lambda$ and then large
$n$. The argument works for any subset of the omitted classes.
\end{proof}

Since $u_v\ge b_v$, the invariant gives
\[
       \log\frac{m_v}{n_v}\ge b_v-\frac{b_v^2}{8}
                              \ge \frac78 b_v>0 .
\]
Thus $v$ always has room for its keys. Indeed,
$m_v-n_v\ge n_v\log(m_v/n_v)\ge 7b_v s_v/8$.

\subsection{Why the skew at one node is small}\label{sec:skew}

\begin{proof}[Proof of Lemma~\ref{lem:skew}]
Classes with $G>H$ contribute nothing. Fix a remaining class $j$
with group root $g$.
We will show that only one batch can contribute at a time, that it
contains few predictions at $v$, and that each contributes little.

\hd{One batch at a time.}
If the path test fails, no prediction of this class is available
at $v$. Otherwise every node $w$ on the path at distance $i$ from
$g$ satisfies
\begin{equation}
 s_w\asymp 2^{-i}s_g,\qquad b_v\asymp b_g .                       \label{eq:path}
\end{equation}
Indeed the population fractions at $v$'s birth multiply to within a
constant factor of $2^{-i}$. The reference layouts of $v$ and $g$ agree
above $g$ since any dyadic group starting above $g$ and reaching it
contains its entire group of $G$ levels. The path test gives the same
estimate for the product of the slot fractions. Since $m_{0,g}\ge s_g$,
the unrounded width at $w$ is $\Omega(s_w)$, and rounding at successive
splits changes it by only $O(1)$ slots in total. Thus the change in log
width per key from $g$ to $v$ is at most $1/(100G)$, including
$O(G/H^5)$ for rounding. Growth at $g$ adds at most $\alpha b_g^4$ to the
difference from $u_g$. This proves comparability for $b_g\ge1/(8G)$.
For smaller $b_g$ the hypothesis gives $|1/b_v-1/b_g|\le4G$.

For an eligible prediction window, \eqref{eq:path} gives
$W/s_g\asymp L/s_v$. Hence
\[
 \pi W\le C\lambda^4 z^{10}\min\{a/b_g^2,\alpha b_g^2\}
         \le C\lambda^4 z^{10}\sqrt{\alpha a}\le 1/2 ,
\]
since $L\le N/B\le h$, $\lambda^4\sqrt\alpha=\lambda^{-4}$ and
$a\le z^{-4096}$.
Thus every contribution at $v$ expires within half a period, well
before the next ringing. Also $\pi\asymp \lambda^4 z^{10}/(b_g^2s_g)$
whenever a prediction is available.

\hd{How many predictions survive selection?}
For each window length, at most one prediction is available at $v$.
For each kept prediction with $|f_K|>aL/2$, we have
$W\le D(y)\le 2RW$ on at least half the keys of $v$ by \eqref{eq:select}
and Markov's inequality. On a fixed key at most $1+\log_2(2R)$ dyadic
durations satisfy this. Counting pairs of keys and durations gives
at most $2(1+\log_2(2R))$ such predictions at $v$.
Predictions with $|f_K|\le aL/2$ have $W\asymp a s_g$
by \eqref{eq:class} and \eqref{eq:path}. Hence each node keeps
$O(\log\lambda+j)=O(z\log\lambda)$ predictions.

\hd{How much does each kept prediction contribute?}
By \eqref{eq:change} and the bound on $\pi$,
\begin{equation}
 |x_K|\le \frac{C b_v^2}{\lambda^2 z^6}\frac{|f_K|}{L}.
 \label{eq:size}
\end{equation}
Since $|f_K|/L\le a_j$, summing over the active predictions gives
\[
     |x_{v,j}|\le \sum_K |x_K|
         \le \frac{C b_v^2 a_j\log\lambda}{\lambda^2 z^5}
         \le \frac{b_v^2 a_j}{\lambda}.
\]
Summing over classes gives the total skew bound since
$\sum_{j\ge0}a_j=\sum_{j\ge0}2^{-j}=2$.
\end{proof}

The duration bound holds at every participating node, so successive
batches of a given class at $g$ cannot overlap.

\hd{Space and order at the leaves.}
At any point in a leaf's lifetime, if it holds $s'$ keys, the bound
above gives at least $7bs'/8$ spare slots. Thus an $\Omega(b)$
fraction of its slots remains free, enough for the local algorithm
described in the proof of Lemma~\ref{lem:leaf-cost}. Fixed pivots
route each insertion to the correct leaf, and repacking and rebuilds
preserve sorted order.

\section{Bounding the cost with the potential $\Phi$}\label{sec:finish}

Section~\ref{sec:groups} showed how to update the skews at $G$ levels
of a subtree with $s$ keys in at most $s$ moves. Can we keep this
saving over the per-node rebuilds of See-Saw~\cite{BCFKKKS24}
when predictions expire at different times, when we run many clocks
at once, and when the nodes we visit have very little slack?

\subsection{How often can a group afford to rebuild?}

First suppose that every group root has slack bounded below by a
positive constant. Later we will use the fact that the whole array
has constant slack to control how often an insertion visits a crowded
subtree.
Fix a class $j$, write $z=2^{\lfloor j/4096\rfloor}$, and let $g$ be
a group root with initial population $s_g$. Suppress constants
depending on $\lambda$. The parameters of Section~\ref{sec:when}
give a group size $G=\Theta(z^{16})$ and a ringing probability
$\pi=O(z^{10}/s_g)$ per visit to $g$.

Starting a batch costs $O(s_g)$ moves. We will show below that all
its expirations together cost $O(zs_g)$ moves. Charging both to the
visit that starts the batch gives an expected charge of
$O(z^{11})$ per visit to $g$. This would be expensive if we paid
it at every level. But we pay it only once every $G$ levels, so
the expected charge averaged over the group is
\[
    \underbrace{O(z^{10}/s_g)}_{\text{ringing probability}}
    \cdot\underbrace{O(zs_g)}_{\text{entire batch}}
    \cdot\underbrace{O(1/z^{16})}_{\text{one root per group}}
    = O(1/z^5).
\]
Each dyadic $z$ occurs for at most $4096$ classes, so
$\sum_j z_j^{-5}=O(1)$. Over $O(\log n)$ levels, this gives
$O(\log n)$ expected moves per insertion for all classes combined.
As predictions get weaker and shorter, the group size grows faster
than the cost at the group root.

\subsection{Why expirations are affordable}

All the predictions in a batch start together, but each distinct
duration $W$ gives a different expiration time. If we rebuilt
the whole subtree of $g$ at each expiration, even a short prediction
deep in the group could cost us $s_g$ moves to undo.

\hd{Rebuild only the affected subtrees.}
For each duration $W$, the algorithm records the highest nodes
where it keeps a prediction of that duration. Their subtrees are
disjoint. When $W$ ends, only the surviving recorded nodes rebuild their
subtrees. Each has grown by at most a factor of two, so we can
charge the moves to the keys present in those subtrees when the
batch started. Each key pays $O(1)$ for a given duration.

\hd{Limit how many durations a key pays for.}
The selection rule~\eqref{eq:select} drops short predictions when much
longer predictions cover enough of the same keys. Consider a prediction
with $|f_K|>aL/2$ kept at a recorded node $v$. Recall that $D(y)$ sums
the durations of all available predictions meeting this threshold on
the path of key $y$ \emph{before} selection. Every key of $v$ has
$D(y)\ge W$, and the average over these keys is at most $RW$
because the prediction was kept. Thus at least half the keys satisfy
\[
                       W\le D(y)\le 2RW .
\]
Charge the entire rebuild to this half, at most doubling the
charge per key. Now fix a key $y$. Regardless of the number of
available predictions, each duration charged to $y$ this way lies between
$D(y)/(2R)$ and $D(y)$. There are only $O(\log R)=O(z\log\lambda)$
dyadic durations in that range.

For the remaining predictions, $|f_K|\le aL/2$ implies $L\asymp a s_v$
by \eqref{eq:class}. Hence $W=2^dL\asymp a s_g$ by \eqref{eq:path}.
These predictions have only $O(1)$ distinct durations in the entire group.
Since $g$ has $O(s_g)$ keys at the ringing, the total cost is
\[
     \underbrace{O(s_g)}_{\text{start}}
       +\underbrace{O(zs_g\log\lambda)}_{\text{all expirations}}
       = O_\lambda(zs_g).
\]
This bound holds for every batch, regardless of the slack at $g$.

\subsection{What if the group root is crowded?}\label{sec:clock-cost}

With slack $b_g$, the clock can ring more often by a factor of
$1/b_g^2$. Fix the visits to $g$ as in
Section~\ref{sec:details}. The phase of its class-$j$ clock is still
uniform, so each visit has ringing probability
$\pi\le\lambda^4z^{10}/(b_g^2s_g)$. Charging all expirations to
the start of their batch, we get an expected charge per visit of
\[
           \pi\cdot O_\lambda(zs_g)
              =O_\lambda\left(\frac{z^{11}}{b_g^2}\right).
\]
This even pays for inspecting an empty batch. By linearity of
expectation, it suffices to sum these charges along each insertion
path. There are two ways to pay the extra factor $1/b_g^2$.

\hd{When $z\ge 1/b_g$, sharing still suffices.}
The charge at $g$ is at most $O_\lambda(z^{13})$. Dividing by the
group size leaves $O_\lambda(1/z^3)$ per level, still summable.
More precisely, a path of depth at most $D=4H$ visits at most
$\lceil D/G_j\rceil$ group roots of class $j$ at internal nodes.
Since we use only classes with $G_j\le H$, even counting the last
partial group gives
\begin{equation}
    \sum_{j:G_j\le H} z_j^{13}\lceil D/G_j\rceil
      \le C_\lambda D\sum_j z_j^{-3}=O_\lambda(D).
    \label{eq:groupcost}
\end{equation}

\hd{When $z<1/b_g$, charge the crowded node.}
Instead of summing over levels for one class, sum over classes at
one node. Again using the geometric growth of $z$, we obtain
\[
             \sum_{j:z_j<1/b_g}\frac{z_j^{11}}{b_g^2}
                  =O(b_g^{-13}).
\]
All clocks together charge $O_\lambda(D)$ per path plus
$O_\lambda(b_v^{-13})$ per visited node~$v$.

\subsection{Charging moves to the potential}

Consider a node $v$ just before an insertion, after all batches for
that insertion have started. If it has $m_v$ slots and $n_v$ keys, put
\[
       U=\log(m_v/n_v),\qquad \Phi(U)=1+U^{-16}.
\]
By Lemma~\ref{lem:geometry}, $U$ is within $b_v^2/8$ of $u_v$, so
$\Phi(U)\asymp b_v^{-16}$. Think of $\Phi(U)$ as the amount available
to pay for a visit to $v$.

Fix a sequence of $T\le n$ insertions. Let $\Phi_\ell$ be the sum
of $\Phi(U)$ at depth $\ell$ over the $T$ paths, repeating the leaf value
if a path ends early. Thus $\Phi_D$ is the sum of the leaf potentials.
We will use the potential in three ways. A group shares the cost of a
batch across levels, a node spreads the cost of its replacement over
its lifetime, and each insertion pays for local repacking at just one leaf.

\begin{lemma}[Shared rebuilds]\label{lem:batch-cost}
Batches and expirations cost $O_\lambda(\E\sum_{\ell=0}^D \Phi_\ell)$ moves in expectation.
\end{lemma}

\begin{proof}
Section~\ref{sec:clock-cost} bounds the expected cost by the expected
sum of two charges. The first is $O_\lambda(D)$ per path. The constant
term in $\Phi$ pays for it, since even a short path contributes at
least $D+1$ to $\sum_{\ell=0}^D \Phi_\ell$. The second is
$O_\lambda(b_v^{-13})$ per visited node $v$, which is
$O_\lambda(\Phi(U))$ by the choice of exponent.
\end{proof}

\begin{lemma}[Replacements]\label{lem:replacement-cost}
For every outcome of the random choices, replacements at visit
limits cost $O_\lambda(\sum_{\ell=0}^D \Phi_\ell)$ moves.
\end{lemma}

\begin{proof}
A node that reaches its limit has had $h=b^4s/\lambda^{16}$ visits
to pay for $O(s)$ moves. Charge each of these visits
$O(s/h)=O_\lambda(b^{-4})=O_\lambda(\Phi(U))$. A node replaced
earlier incurs no separate charge. Its replacement is part of the
operation that rebuilt its subtree.
\end{proof}

\begin{lemma}[Leaf maintenance]\label{lem:leaf-cost}
For every outcome of the random choices, local repacking at the leaves
costs $O((1+\log^2 H)\Phi_D)$ moves. Within a leaf, the amortized cost
per insertion is $O(b^{-1}\log^2 s)$ on every prefix after each
placement of the leaf.
\end{lemma}

\begin{proof}
Whenever we lay out a leaf with $s'$ keys, we use its leftmost
$m'=s'+bs'/8$ slots as a local array. Section~\ref{sec:geometry}
guarantees at least $7bs'/8$ spare slots, so this array fits. At most
$h\le b^4s'/\lambda^{16}$ insertions can arrive before the next
rebuild or replacement. Thus at least a $\beta=b/32$ fraction of
the local array stays free.

The operation that lays out the leaf pays for spreading the keys
evenly in the local array. To spread $k$ keys in $m$ slots, place
them in sorted order at offsets $\lfloor im/k\rfloor$ for $0\le i<k$.
Set $L_0=16\log_2(m'+2)/\beta$. If $m'<2L_0$, repack the array on
every insertion. Otherwise bisect it to a common depth $r$ so the
bottom intervals have lengths between $L_0$ and $2L_0+1$. At height
$i$ above the bottom, limit the density to $1-\beta/2-i\beta/(2r)$.
The whole array always meets its limit of $1-\beta$.

Assign the new key to the bottom interval of its predecessor, or of
its successor at the left end of the leaf. Among the intervals
containing that bottom interval, find the largest that would exceed
its density limit. Spread the keys, including the new key, evenly
in its parent. If no limit would be exceeded, spread them in the
bottom interval.

A child's density limit exceeds its parent's by $\beta/(2r)$.
Spreading keys evenly in an interval leaves
each descendant with density at most that of the interval plus
$2/L_0\le\beta/(8r)$. Thus a child that triggers a repacking of its
parent has received $\Omega(\beta/r)$ times its length in insertions
since the last repacking of that parent or an ancestor.

Charging the repacking to these insertions costs $O(r/\beta)$ per
insertion at that height. The charges are disjoint at each height,
even if a rebuild cuts the sequence short. Summing over the
$r$ heights and adding $O(L_0)$ for the bottom interval gives
$O(\beta^{-1}\log^2(m'+2))$ amortized moves per insertion. This also
covers direct repacking when $m'<2L_0$. Since $\beta=b/32$ and
$s\le s'\le s+h$, we have $m'=\Theta(s)$ and the claimed prefix
bound follows. Using the leaf condition $sb^4<H^5$, the charge is at most
\[
      C b^{-1}(1+\log^2 H+\log^2(1/b))
        \le C'(1+\log^2 H)\Phi(U).
\]
Each insertion visits just one leaf, so summing gives the claim.
\end{proof}

\hd{The cost of the insertion sequence.}
Only leaf maintenance needs an extra factor of $1+\log^2 H$.
Since we pay it just once per path, we can allow a full $D$ times
the leaf potential and still aim for $O(D)$ moves per insertion.
Taking expectations and adding Lemmas~\ref{lem:batch-cost}--\ref{lem:leaf-cost}
gives
\begin{equation}
 \E[\text{moves during the $T$ insertions}]
 \le C_\lambda \E\mathcal P,\qquad
 \mathcal P=\sum_{\ell=0}^D \Phi_\ell+D \Phi_D .
 \label{eq:cost}
\end{equation}
It remains to show that $\E\mathcal P=O(DT)$. In other
words, averaged over insertions, we need constant expected potential
both at a typical depth and at the leaf.

\section{Bounding $\Phi$ with the Drift Inequality}\label{sec:potential}

By \eqref{eq:cost}, to pay for the $T$ insertions it
suffices to show that $\E\mathcal P=O(DT)$. Dividing
by $D$ makes the two costs we need to control explicit.
\[
   \frac{\mathcal P}{D}
      =\frac{\Phi_0}{D}
       +\underbrace{\frac1D\sum_{\ell=1}^D\Phi_\ell}_{\text{average over depths}}
       +\underbrace{\Phi_D}_{\text{leaves}} .
\]
The root always has at least two slots per key, so $U\ge\log 2$
and $\Phi_0=O(T)$. Can we use this one bound at the root
to control both the average over depths and the leaves?

Imagine following each insertion down the tree. If the expected
potential never increased from one level to the next, we would
have $\E\Phi_\ell\le\E\Phi_0$ at every depth. But
we want to allow a good prediction at an ancestor to pay for a bad
one at a descendant. We therefore ask how much the potential
increases \emph{in total} on the way down.

The change from level $\ell$ to level $\ell+1$, summed over all
insertions, is $\Phi_{\ell+1}-\Phi_\ell$. We measure both endpoints
of each edge in the same layout, and edges below a leaf contribute
zero. Following each path to the leaf, these changes telescope to
$\Phi_D-\Phi_0$. If instead we stop at a uniformly random depth in
$\{1,\ldots,D\}$, we cross the edge out of level $\ell$ with
probability $1-\ell/D$. Adding the two calculations gives each
change weight $1+(1-\ell/D)=2-\ell/D$. Thus
\begin{equation}
 \sum_{\ell=0}^{D-1}(2-\ell/D)(\Phi_{\ell+1}-\Phi_\ell)
   =(\Phi_D-\Phi_0)+\frac1D\sum_{\ell=1}^D(\Phi_\ell-\Phi_0)
   =\frac{\mathcal P}{D}-(2+1/D)\Phi_0 .
 \label{eq:telescope}
\end{equation}

The left-hand side is the \emph{drift} we need to control. If its
expectation were nonpositive, we would be done. By
\eqref{eq:telescope}, we can even afford a small positive drift,
say half of $\E\mathcal P/D$. The following inequality gives us
this with room to spare, since $D=4H$.

\begin{lemma}[Drift Inequality]\label{lem:drift}
For sufficiently large $\lambda$ and then sufficiently large $n$,
\begin{equation}
 \E\sum_{\ell=0}^{D-1}(2-\ell/D)(\Phi_{\ell+1}-\Phi_\ell)
       \le \frac{C_\lambda}{H^3}\,\E\mathcal P .
 \label{eq:drift}
\end{equation}
\end{lemma}

\begin{proof}[Proof of the move bound in Lemma~\ref{lem:constant-slack} assuming the Drift Inequality]
By \eqref{eq:telescope} and \eqref{eq:drift},
\[
      (1-C_\lambda D/H^3)\E\mathcal P
         \le (2D+1)\E \Phi_0 .
\]
Since $D=4H$, the coefficient on the left is at least $1/2$ for
large $n$. Consequently
\begin{equation}
      \E\mathcal P=O(DT),\qquad
      \E \Phi_D=O(T).
      \label{eq:depth}
\end{equation}
Since $D=4\lceil\log_2(n+2)\rceil$, \eqref{eq:cost} gives
$O(T\log(n+2))$ expected moves for the $T$ insertions after
initial placement.
\end{proof}

\section{Reducing the Drift Inequality to the Shared See-Saw Lemma}\label{sec:reduction}

How much do our predictions have to earn to prove the Drift Inequality?
Suppose the left child holds slightly more than half the keys.
If it gets half the slots, the potential rises as we go left.
If it gets the same fraction of the slots as of the keys, the
potential stays flat, up to rounding. Giving it still more makes
the potential fall. But this same skew hurts us when we go right.
Over the whole tree, the gain from predicting which way we go
must cover both the imbalance in the keys and the quadratic cost
of skewing the slots.

\subsection{The drift over one lifetime}

Fix an internal node that starts with $s$ keys and receives $\sigma$
visits. Write $Y_t=+1$ for a left visit and $Y_t=-1$ for a right
visit. Just before visit $t$, let $d_t$ be the left population minus
the right population, divided by their sum, and let $x_t$ be the skew.
The chosen child gets a fraction $(1+Y_td_t)/2$ of the keys and,
up to rounding, a fraction $(1+Y_tx_t)/2$ of the slots. Write
$U_t^{\mathrm p}$ for the log space per key at the parent and
$U_t^{\mathrm c}$ for that at the chosen child in the same layout.
Taking the ratio of the two fractions gives
\[
    U_t^{\mathrm c}-U_t^{\mathrm p}
       =\log(1+Y_tx_t)-\log(1+Y_td_t)+O(1/s).
\]
Since $\Phi'(U)=-16U^{-17}$, the change in potential to first order is
\[
              16(U_t^{\mathrm p})^{-17}\big(Y_td_t-Y_tx_t\big).
\]
An even split leaves us with the $Y_td_t$ term. A skew reduces
this cost precisely when $Y_tx_t>0$, to first order.

To sum over visits, factor out $16u^{-17}$, the magnitude of the
derivative at the node's reference value $u$. The remaining factor
is $Q_t=(u/U_t^*)^{17}$, where $U_t^*$ approximates $U_t^{\mathrm p}$
by ignoring rounding in the changes of width at ancestors
(see \eqref{eq:factor}). Taylor expansion gives
\begin{equation}
 \frac{\Phi(U_t^{\mathrm c})-\Phi(U_t^{\mathrm p})}{16u^{-17}}
 \le Q_tY_t(d_t-x_t)+C\frac{d_t^2+x_t^2}{b}+\frac Cs .
 \label{eq:edge}
\end{equation}
Indeed, the normalized second derivative is $O(1/b)$ throughout
this interval by Lemma~\ref{lem:geometry}. Using $U_t^*$ in the
derivative costs $O(1/s)$ since $|U_t^{\mathrm p}-U_t^*|\le C/s$ and
$|d_t|+|x_t|=O(b^2)$.

How large can the imbalance cost be? Write
\[
 D_t=\sum_{i=1}^t Y_i,\qquad M=\max_{0\le t\le\sigma}|D_t|.
\]
Even if the two children receive equally many visits in the end,
one may have been far ahead for part of the lifetime. We measure
this by $M$. To track the quadratic cost of the skew, separate the
contributions $x_j(t)$ of the different classes, writing
\[
 x_t=\sum_j x_j(t),\qquad Z_t^2=\frac1{b^2}\sum_j z_j^2 x_j(t)^2 .
\]

\begin{lemma}[Drift over one lifetime]\label{lem:lifetime}
For every internal node,
\begin{equation}
 \sum_{t=1}^{\sigma}\frac{\Phi(U_t^{\mathrm c})-\Phi(U_t^{\mathrm p})}{16u^{-17}}
 \le \underbrace{C\frac{M^2+\sigma}{s}}_{\text{imbalance and rounding}}
       -\underbrace{\sum_t Q_tY_tx_t}_{\text{prediction gain}}
       +\underbrace{C\sum_t Z_t^2}_{\text{quadratic cost}} .
 \label{eq:lifetime}
\end{equation}
\end{lemma}

\begin{proof}
The pivot was a median, so $d_t=(D_{t-1}+O(1))/(s+t-1)$. The key
to summing the signed terms $Y_td_t$ is that
\[
               2Y_tD_{t-1}=D_t^2-D_{t-1}^2-1 .
\]
If the denominator stayed at $s$ and $Q_t$ stayed at $1$, the main
term would telescope to $(D_\sigma^2-\sigma)/(2s)$.

The same argument works because the weights change slowly.
By Lemma~\ref{lem:variation}, $Q_t$ stays within $1/\lambda$ of $1$
and has total variation at most $1/\lambda$. Thus
$q_t=Q_t/(1+(t-1)/s)$ has bounded magnitude and total variation.
Summing by parts, each change in $q_t$ multiplies a square of
size at most $M^2$. Hence
\[
 \sum_t Q_tY_td_t
 \le \frac1{2s}\sum_t q_t(D_t^2-D_{t-1}^2)+O(\sigma/s)
 \le C\frac{M^2+\sigma}{s}.
\]
This also covers $\sum_t d_t^2/b\le C\sigma(M+1)^2/(bs^2)$,
since $\sigma\le b^4s$. Finally, Cauchy--Schwarz gives
$x_t^2\le(\sum_j z_j^{-2})b^2 Z_t^2=O(b^2 Z_t^2)$.
Summing \eqref{eq:edge} proves the claim.
\end{proof}

\subsection{Summing over the tree}

Each visit to an internal node accounts for exactly one edge on
an insertion path. We can therefore add up the drift either by
following the insertions down the tree or by summing over node
lifetimes. The edges we added below the leaves contribute zero.

For an internal lifetime $v$ at depth $\ell$, put
\[
                     w_v=(2-\ell/D)u_v^{-17}.
\]
The first factor comes from the Drift Inequality and the second
from the derivative of the potential. We will bound the imbalance
at $v$ by its \emph{energy} $E_v$, which also counts imbalances on
shorter intervals. These matter because even a brief imbalance at
an ancestor can throw off a descendant's clock. We defer the
definition to \eqref{eq:energy} in Section~\ref{sec:signs}.
Here we need only $E_v\ge M_v^2+\sigma_v$.

Write the expected energy, prediction gain, and quadratic cost over
the insertion sequence as
\[
 \cE=\E\sum_v w_v\frac{E_v}{s_v},\qquad
 \cG=\E\sum_v w_v\sum_{t=1}^{\sigma_v} Q_tY_tx_t,\qquad
 \cC=\E\sum_v w_v\sum_{t=1}^{\sigma_v} Z_t^2 ,
\]
where the visit variables in each inner sum belong to $v$.
Multiplying \eqref{eq:lifetime} by $16w_v$, summing over internal
lifetimes, and taking expectations gives
\begin{equation}
 \E\sum_{\ell=0}^{D-1}(2-\ell/D)(\Phi_{\ell+1}-\Phi_\ell)
       \le 16\big(C\cE-\cG+C\cC\big).
 \label{eq:total-drift}
\end{equation}

\subsection{How much gain survives sharing?}\label{sec:shared-gain}

Recall the two runs from Section~\ref{sec:clocks}. The first $2L$
visits go left and the next $2L$ go right. Using the first window
of $2L$ visits to predict the second gives all the extra space to
the wrong side. But halve the
window size and the first half of each run predicts the second
half perfectly.
A loss at one \emph{time scale} can create an opportunity at another.

The original See-Saw Lemma~\cite{BCFKKKS24} turns this intuition
into a guarantee at a single node. At a node that starts at least
half full, See-Saw tracks a lower bound on the change in free-slot
density from parent to chosen child. Averaged over a random visit
and the random window size, the mean of this bound pays for its
second moment, up to a small error. Thus if the second moment is
large, the fraction of slots that are free \emph{increases} on
average as we go from parent to child.

The key to the \emph{Shared See-Saw Lemma} is that a similar
tradeoff holds across \emph{levels of the tree}. Suppose a child
shares its parent's clock. If visits split evenly, the parent can
tell when the child has received $L$ visits simply by counting
$2L$ visits of its own. If this estimate is far off, the visits
at the parent must have been very uneven. The very imbalance that
spoils the child's timing gives the parent a chance to earn a
large prediction gain.

This is why we summed over the tree in \eqref{eq:total-drift}.
The gain at one node can pay for a loss at another. Our analogue
of the original tradeoff is that the linear gain $\cG$ pays for
the quadratic cost $\cC$, with enough left over to pay for the
imbalance itself. The lemma, proved in Section~\ref{sec:loss},
allows a small error measured by
\[
                 \cR=\frac1{H^3}\E\sum_v w_v b_v\sigma_v .
\]

\begin{lemma}[Shared See-Saw Lemma]\label{lem:loss}
For sufficiently large $\lambda$ and then sufficiently large $n$,
\begin{equation}
       \cG\ge c\lambda\cE-C_\lambda\cR,\qquad \cC\le\cE ,
       \label{eq:strong}
\end{equation}
where $c>0$ is an absolute constant.
\end{lemma}

Indeed, each of the two costs in \eqref{eq:total-drift} is at most
$C\cE$. Taking $c\lambda\ge 2C$ gives
\[
 C\cE-\cG+C\cC
    \le (2C-c\lambda)\cE+C_\lambda\cR
    \le C_\lambda\cR .
\]
It remains to see why we can afford the residual error.

\subsection{Charging the residual error to the potential}

The factor $b_v$ in $\cR$ is crucial. At a crowded node, the
magnitude of the derivative grows like $u_v^{-17}$, while the
potential grows like $u_v^{-16}$. Multiplying by the slack makes
up the difference.

\begin{proof}[Proof of the Drift Inequality assuming Lemma~\ref{lem:loss}]
At visit $t$ to $v$, write $U_{v,t}$ for the current log space
per key. Since $b_v\le u_v$ and $U_{v,t}\le u_v+b_v^2/8$ by
Lemma~\ref{lem:geometry},
\[
       w_v b_v\le 2u_v^{-17}b_v\le 2u_v^{-16}
                    \le C\Phi(U_{v,t}).
\]
Summing once per internal visit gives
\[
   \cR\le\frac C{H^3}\E\sum_v\sum_{t=1}^{\sigma_v}\Phi(U_{v,t})
       \le\frac C{H^3}\E\sum_{\ell=0}^{D-1}\Phi_\ell
       \le\frac C{H^3}\E\mathcal P .
\]
The right-hand side of \eqref{eq:total-drift} is therefore at most
$16C_\lambda\cR\le C'_\lambda H^{-3}\E\mathcal P$, proving
\eqref{eq:drift}.
\end{proof}

We can afford a little positive drift. For example, we can forgo
the gain from predictions on very short windows, provided the loss
fits within $O_\lambda(\cR)$. The telescoping argument in
Section~\ref{sec:potential} multiplies the error by $D=4H$, leaving
only an $O_\lambda(H^{-2})$ fraction of $\E\mathcal P$ to absorb.
For $T>0$, choose one of the $T$ insertions uniformly at random.
Then \eqref{eq:depth} bounds the expected sum of potentials on its
path, even counting the repeated leaf values, by
\[
            \frac1T\E\sum_{\ell=0}^D\Phi_\ell
                   =O(\log n).
\]

\section{The Shared See-Saw Lemma}\label{sec:loss}

A node makes a prediction for its next $L$ visits. Most of the time
we do nothing. When we do act, we start late and let the group
root decide when to stop. How much of the gain survives?
To prove Lemma~\ref{lem:loss}, we need
\[
       \frac{\cG}{\lambda}\ge c\cE-C_\lambda\cR,
       \qquad \cC\le\cE .
\]
Recall from Section~\ref{sec:reduction} that $\cE$ measures imbalance
throughout the tree, $\cG$ is the gain from the predictions we actually
implement, and $\cC$ is their quadratic cost. We divide gains and
losses by $\lambda$ throughout this section, leaving $\cC$ in its
original units. All loss bounds are for the entire insertion
sequence, and $o(1)$ tends to zero as $\lambda$ grows, uniformly
for sufficiently large $n$.

We start by imagining that every node implements every prediction
for exactly the visits in its prediction window. Sampling predictions
and scaling up the ones we use preserves their expected linear gain.
Sharing a clock changes \emph{which visits} a prediction covers.
Small changes affect only the endpoints, where a random shift lets
us charge the loss to the node's own energy. Large changes reveal an
imbalance at an ancestor. We will charge the loss to the very
imbalance that caused the clocks to disagree.

\subsection{What must a prediction earn on its own clock?}\label{sec:signs}

Return to the two runs from Section~\ref{sec:shared-gain}. A group
root sees $2L$ visits go left and then $2L$ go right,
\[
       \underbrace{+\,+\,\cdots\,+}_{2L\text{ visits}}\quad
       \underbrace{-\,-\,\cdots\,-}_{2L\text{ visits}} .
\]
Over all $4L$ visits, each child gets exactly its share. But
suppose a prediction for the left child's next $L$ visits takes
effect at the start of the first run. It lasts for $2L$ visits
to the root, so it covers \emph{twice} as many visits to the
child as intended. During the second run the left child gets
no visits at all.

Repeat this pattern as often as we like. The final imbalance
is always zero and the largest prefix imbalance stays at $2L$.
But each repetition can throw off another prediction at the child.
To pay for these errors, we need the root to earn a gain
\emph{each time} the imbalance builds up.

\hd{The energy of a lifetime.}
Fix the signs $Y_1,\ldots,Y_\sigma$ of one lifetime $v$ and extend
them by zeros on both sides. Write $S_I$ for the imbalance on an
interval $I$, $M_I$ for its largest absolute prefix imbalance,
and $M$ for the largest absolute prefix imbalance of the lifetime.
Let $M(t,L)$ be the largest absolute imbalance of any subinterval
of $[t-8L,t+8L]$. We define the \emph{energy} of $v$ by
\begin{equation}
 \begin{aligned}
 E_v &= \sigma+M^2+E_{\mathrm{length}}+E_{\mathrm{density}},\\
 E_{\mathrm{length}}
   &=\sum_{t,L}\frac{M(t,L)^2}{L}
        \left(\min\left\{\frac LN,\frac NL\right\}\right)^\nu,\\
 E_{\mathrm{density}}
   &=\sum_{t,L}\frac{M(t,L)^2}{L}
        \left(\frac{M(t,L)}{L}\right)^\nu .
 \end{aligned}
 \label{eq:energy}
\end{equation}
Both sums range over $t\in\mathbb Z$ and $L=1,2,4,\ldots$.
Recall that the longest windows have length $N$ and $\nu=1/4096$.
We write $E=E_v$ when the node is clear.

\hd{Energy as an idealized gain.}
Imagine knowing the imbalance of an interval $I$ in advance.
Ignoring the common factor $w_v/s_v$, a prediction $f$ earns
$f S_I$ on that interval. Predicting the imbalance exactly would
therefore earn $S_I^2$. Predicting every individual sign would
earn $\sigma$, and predicting the most imbalanced prefix would
earn $M^2$.

The two additional terms count opportunities to earn a squared
imbalance throughout the lifetime. In our example $M^2$ counts
the peak only once, while each run gives a fresh chance to earn
$(2L)^2$. Neighborhoods let us count a run even if it straddles
two prediction windows. We divide by $L$ because $\Theta(L)$ centers
see the same run at this scale.

\hd{Why discount the squares?}
For independent fair signs, every prediction based on the past earns
zero in expectation. Yet the expected squared imbalance of $L$
visits is $L$. Even counting just the disjoint intervals at each
dyadic scale up to $\sigma$ would give $\Theta(\sigma\log\sigma)$
apparent gain from pure noise.

The two weights in \eqref{eq:energy} keep this noise under control.
For a typical fluctuation of size $\sqrt L$ at scale $L\le N$,
they are $(L/N)^\nu$ and $L^{-\nu/2}$, respectively. Each sums
to a constant over dyadic scales. The first gives more weight to
long intervals. The second gives more weight to intervals with
a large imbalance per visit, even if they are short. This is the
sense in which we use the word \emph{density}.

\hd{Where does the additional gain come from?}
We used neighborhoods because a clock error can occur anywhere.
To see what the algorithm can earn, we measure peaks in its
prediction windows. For \emph{any} shift of the window hierarchy,
\begin{equation}
 E_v\asymp \sigma+\sum_{\text{windows }J}\left[
   \underbrace{\left(\frac{|J|}{N}\right)^\nu M_J^2}_{\text{length}}
   \;+\;
   \underbrace{\frac{M_J^{2+\nu}}{|J|^\nu}}_{\text{density}}
 \right].
 \label{eq:windowenergy}
\end{equation}
Here the length and density terms sum to $E_{\mathrm{length}}$
and $E_{\mathrm{density}}$, respectively, up to constant factors.
The longest windows already account for $M^2$. Now we can read
off the contributions of the two terms in \eqref{eq:prediction}.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\hline
Prediction component & Term before division by $4B$ & Energy earned\\
\hline
Running-extrema correction & $A_K$ & $E_{\mathrm{length}}$\\
Random threshold & $X\,\ind_{\{|X|>q(B+2i)L\}}$ & $E_{\mathrm{density}}$\\
\hline
\end{tabular}
\end{center}
For fixed signs and a fixed shift, each component earns at least
a constant fraction of its indicated energy up to an additive
$O(\sigma)$ error. This guarantee holds over the whole lifetime,
in expectation over the random choice of $r$.

\hd{Length.}
The algorithm rounds $\max(1,qN)$ up to a window length $m_*$. In
each window $J$ of that length, the running extrema retain a peak
even if the imbalance later returns to zero. This lets us earn
order $M_J^2$ up to a linear error. Multiplying by the probability
$\Pr(m_*=|J|)\asymp (|J|/N)^\nu$ of choosing that scale gives
the first summand in \eqref{eq:windowenergy}.

\hd{Density.}
Let $K$ be the $i$th child window of $J$. Write $L=|K|$ and let
$X$ be the imbalance in $J$ before $K$ starts. The second term
adds $X$ to the numerator of $f_K$ with probability
\[
  \Pr\!\left(q<\frac{|X|}{(B+2i)L}\right)
       \approx \left(\frac{|X|}{(B+2i)L}\right)^\nu .
\]
The denominator lies between $|J|$ and $3|J|$. Thus when $|X|$
is comparable to the peak $M_J$, the probability is of order
$(M_J/|J|)^\nu$. This is precisely the weight multiplying $M_J^2$
in the second summand. For example, if all visits in $J$ go
left, the window contributes the full $|J|^2$ to the density
sum however short it is.

\hd{The connection to prediction classes.}
The two weights also explain why we can share a prediction across
many levels only when it is \emph{both short and weak}. For a
class-$j$ prediction on a window $K$ of length $L$, \eqref{eq:class} and
$z_j=2^{\lfloor\nu j\rfloor}$ give
\begin{equation}
 \frac1{z_j}\asymp a_j^\nu
       \asymp \left(\frac Ls\right)^\nu
                  +\left(\frac{|f_K|}{L}\right)^\nu .
 \label{eq:class-weight}
\end{equation}
The length weight covers the first term since $N\le s$. The
density weight of the parent window $J$ covers the second since
$|f_K|\le C M_J$ and $|J|=BL$. We will use this correspondence
to bound the cost of sharing by the same energy the predictions earn.

\hd{Gain on the intended visits.}
Imagine using skew $\lambda f_K/s_v$ on precisely the visits in
window $K$. Ignoring the factor $Q_t$ for now, the normalized gain
through visit $l$ at $v$ is $(w_v/s_v)F(l)$, where
\[
                 F(l)=\sum_K f_K S_{K\cap[1,l]} .
\]
Here $K$ ranges over prediction windows that start at actual visits
and have $f_K\ne 0$. Write $t_K,L_K$ for the start and length of
$K$ and $z_K$ for the value of $z$ in its class.

\begin{lemma}[Ideal predictions]\label{lem:gain}
For fixed signs and any shift, averaging only over the random
number $r$ in Section~\ref{sec:details} gives
\[
 \E F(\sigma)\ge cE-C\sigma,\qquad
 \E\max_{0\le l\le\sigma}|F(l)|\le CE .
\]
For every outcome of the choices,
\begin{equation}
 \sum_K f_K^2/z_K\le CE,\qquad
 \sum_{K\text{ of class }j}|f_K| M(t_K,L_K)\le C z_j E .
 \label{eq:squares}
\end{equation}
\end{lemma}

The first bound says that we earn a constant fraction of the
energy up to an additive $O(\sigma)$ error. This is exactly the
allowance we need for noise. For independent fair signs,
$\E F(\sigma)=0$, so the bound implies $\E E=O(\sigma)$, while
$E\ge\sigma$ by definition. We prove the lemma in
Section~\ref{sec:ideal-proof} by comparing neighborhoods with
the prediction windows determined by the shift.

A node's visits are independent of its own shift and random scale
by Section~\ref{sec:details}. Thus, summing over internal lifetimes,
\begin{equation}
  \E\sum_v\frac{w_v}{s_v}F_v(\sigma_v)
       \ge c_0\cE-C\E\sum_v\frac{w_v\sigma_v}{s_v}
       \ge c_0\cE-C\cR .
  \label{eq:ideal-total}
\end{equation}
The last step uses $s_v b_v^4\ge H^5$, so $1/s_v\le b_v/H^5$.

\subsection{Why rare rebuilds preserve the linear gain}\label{sec:sampling}

Fix an eligible prediction for a window $K$ of length $L$ at $v$,
at distance $d$ below its group root $g$. Its duration on the group
clock is $W=2^dL$ visits to $g$.
For the moment suppose that every one of the $\delta W$ possible
starts would be kept and would cover exactly the visits in $K$.
By \eqref{eq:change}, the expected normalized gain is then
\[
 \underbrace{\delta W}_{\text{starts}}\quad
 \underbrace{\pi}_{\text{ringing probability}}\quad
 \underbrace{\frac{w_v x_K}{\lambda}}_{\text{normalized coefficient}}\quad
 \sum_{t\in K}Y_t
   =\frac{w_v f_K}{s_v}\sum_{t\in K}Y_t .
\]
This is exactly the ideal gain. The reasoning uses only that each
start has ringing probability $\pi$ once the available predictions,
selection decisions and visit sequences are fixed
(Section~\ref{sec:details}).
The ringings need not be independent.

\hd{One share per possible start.}
Divide the ideal gain into $\delta W$ equal shares. At any start
where the prediction would be kept, we get exactly the coefficient of
one share in expectation,
\begin{equation}
          \frac{w_v}{\lambda}\,\pi x_K
              =\frac{w_v f_K}{s_v\delta W}.
          \label{eq:share}
\end{equation}
We can therefore compare each share with what it would earn if
the clock rang at that start. If the prediction is no longer
available, the start is \emph{missed}. If it is available but fails
\eqref{eq:select}, the start is \emph{rejected}. Both earn zero.
We count missed starts with the timing errors and rejected starts
with the other discarded predictions. A kept prediction can run for
far more than $L$ local visits. We first count at most $2L$ of them
and handle any excess in Section~\ref{sec:amplification}.

\hd{Restoring the derivative.}
There is one subtlety in applying \eqref{eq:share}. A ringing can
change the skews at ancestors of $v$, and hence the derivative
factor $Q_t$ in the gain. For a class-$j$ prediction we use a factor
$Q^{<j}_t$ that is fixed before we reveal the phase of its clock.

Specifically, let $x_w^0$ be the skew used at ancestor $w$ for
$v$'s reference width, and let $y_w=\pm1$ designate the side
containing $v$. Just before visit $t$ put
\begin{equation}
 U_t^*=u_v-\log(1+(t-1)/s_v)
       +\sum_{w\text{ above }v}\log\frac{1+y_w x_w(t)}{1+y_w x_w^0},
 \qquad Q_t=(u_v/U_t^*)^{17}.                                    \label{eq:factor}
\end{equation}
This ignores only rounding, so $|U_t^{\mathrm p}-U_t^*|\le C/s_v$.
To obtain $Q^{<j}$, retain the reference skews and add only the
contributions of classes $i<j$ omitted from them. These additional
contributions come from groups containing $v$'s level. Since the
dyadic groups are nested, their last levels are no deeper than the
last level of the class-$j$ group at $v$. Thus Section~\ref{sec:details}
lets us fix these contributions, including those of earlier classes
with the same last level.

For a finite sequence $q$ write
$\norm q=\max_t|q_t|+\sum_t|q_{t+1}-q_t|$, with norm zero for an
empty sequence. By summation by parts, weighting a signed sum by
$q$ bounds its magnitude by $\norm q$ times the largest absolute
prefix sum on the interval.

\begin{lemma}[Variation of the derivative factor]\label{lem:variation}
The factors in \eqref{eq:factor} satisfy
\[
 \norm{Q-1}\le 1/\lambda,\qquad
 \norm{Q-Q^{<j}}\le z_j^{-4}/\lambda\quad\text{for every }j.
\]
\end{lemma}

We prove this in Section~\ref{sec:variation-proof}. For each
class-$j$ prediction, we now take as our target the weighted gain
\begin{equation}
      \frac{w_v f_K}{s_v}\sum_{t\in K} Q^{<j}_t Y_t .
      \label{eq:target}
\end{equation}
All sums stop with the lifetime.

\begin{lemma}[Derivative correction]\label{lem:derivative-loss}
Replacing $1$ by $Q^{<j}$ in the ideal gain changes its expectation
by at most $O(\cE/\lambda)$. The same bound holds for replacing
$Q$ by $Q^{<j}$ in the normalized gain on the first $2L$ visits
covered by each implemented prediction.
\end{lemma}

\begin{proof}
First consider the intended visits. Replacing $1$ by $Q$ in
\eqref{eq:ideal-total} costs at most $C\cE/\lambda$ by summation
by parts against $F(l)$ and the prefix bound in
Lemma~\ref{lem:gain}. Replacing $Q$ by $Q^{<j}$ on each window
costs at most
\[
 \frac C\lambda\E\sum_v\frac{w_v}{s_v}
       \sum_j z_j^{-4}\sum_{K\text{ of class }j}|f_K|M(t_K,L_K)
        \le \frac C\lambda\sum_j z_j^{-3}\cE=O(\cE/\lambda)
\]
by \eqref{eq:squares}.

The same bound lets us use $Q^{<j}$ on the actual interval. A kept
prediction starts while the next local visit is still in $K$, so its
first $2L$ visits lie within $3L$ of $t_K$. The change in their
weighted sign sum is at most $Cz_j^{-4}M(t_K,L)/\lambda$ for
\emph{every} clock phase. Multiplying by the absolute coefficient
in \eqref{eq:share} and summing over the possible starts therefore
gives the same estimate. This comparison requires no independence
between $Q$ and the ringing.
\end{proof}

For the next two lemmas, the \emph{timing loss} of a share is
the absolute change in its value when we replace the intended
interval in \eqref{eq:target} by the first $2L$ local visits
covered by that start, or all of them if fewer. Use the empty
interval for missed starts and set rejected starts aside.

\subsection{Small clock errors affect only the endpoints}\label{sec:small-errors}

Suppose a prediction meant for $[t,t+L)$ instead covers
$[t+\epsilon_1,t+L+\epsilon_2)$, with
$|\epsilon_1|,|\epsilon_2|\le 2\delta L$. Only the signs near
$t$ and $t+L$ can affect the difference in gain. We first give
a test that guarantees this for every possible start of a prediction.
We then use the random shift to show that these neighborhoods
typically contain little imbalance.

\hd{Three comparisons of the clocks.}
Let $t$ and $r_0$ be the visit numbers on the prediction and group
clocks at the origin of an eligible prediction. A possible start
is $r_0+h$ with $1\le h\le\delta W$, and its duration ends just
before $r_0+h+W$. It suffices to check the latest start and two
bounds on the end. Count visits to $v$ and $g$ in the three intervals
\[
  [r_0,r_0+m),\qquad m\in\{\delta W,W,(1+\delta)W\}.
\]
Stop both counts when $v$ dies or the insertion sequence ends. Call
the origin \emph{good} if in each interval the count at $v$ differs from
$2^{-d}$ times the count at $g$ by at most $\delta L$.
Otherwise the origin is \emph{bad}.

\begin{lemma}[Small clock errors]\label{lem:small-clock-loss}
The expected total timing loss at good origins is $o(1)\cE$.
\end{lemma}

\begin{proof}
For a good origin at most $2\delta L<L$ local visits precede any
possible start, so the prediction is still available if $v$ survives.
If $v$ dies before the start, this initial interval contains all
remaining visits. By the end of the middle interval at least
$L-\delta L$ local visits have occurred unless the lifetime has
ended. The longest interval contains at most $L+2\delta L$ local
visits. Thus, after clipping the prediction window and the actual
coverage to the lifetime, any disagreement lies within $2\delta L$
of an endpoint, and no start covers more than $2L$ visits.

Since $\norm{Q^{<j}}=O(1)$ by Lemma~\ref{lem:variation},
summing the endpoint errors over the shares of $K$ costs at most
\begin{equation}
  C\frac{w_v}{s_v}|f_K|
       \big(M(t,\delta L)+M(t+L,\delta L)\big).
  \label{eq:endpoint}
\end{equation}

\hd{Where the random shift saves a factor of $\delta$.}
For fixed signs each visit starts a prediction window of length $L$ with
probability $1/L$. Thus, for a fixed class parameter $\delta$,
the expected sum of squared imbalances at all such starts is
\[
 \frac1L\sum_{t=1}^{\sigma} M(t,\delta L)^2
   =\delta\sum_{t=1}^{\sigma}\frac{M(t,\delta L)^2}{\delta L}.
\]
The same calculation applies at the other endpoint with $t+L$
in place of $t$. On the right we recognize the squared imbalance
common to both sums in \eqref{eq:energy} at scale $\delta L$,
with a factor $\delta$ to spare. We still have to account for
the two weights and the product with $|f_K|$.

\hd{Comparing with the energy.}
Let $M'$ be either maximum in \eqref{eq:endpoint} and take
$\theta=\lambda^{-1/3}$. If $M'\le\theta|f_K|/z$, then
$|f_K|M'\le\theta f_K^2/z$. These terms sum to $O(\theta\cE)$
by \eqref{eq:squares}.

Otherwise $|f_K|M'\le z(M')^2/\theta$. In this case the weight
at scale $\delta L$ satisfies
\[
       (\delta L/N)^\nu+(M'/(\delta L))^\nu
                       \ge c(\theta\delta)^\nu/z .
\]
Indeed, by \eqref{eq:class} either $L>as_v/2$ or $|f_K|>aL/2$.
In the first case $\delta L/N\ge\delta a/2$, since $N\le s_v$.
In the second $M'/(\delta L)>\theta a/(2\delta z)\ge\theta a/2$.
Now use $a^\nu\ge1/(2z)$.

After this comparison we can drop all tests except that $t$ starts
a window of length $L$. In particular we drop the class test
\emph{before} averaging over the shift. For fixed $j$, the scales
$\delta_j L$ are distinct dyadic powers as $L$ varies, and for
fixed $L$ the centers $t+L$ are distinct. Thus the total expected
loss at good origins is at most
\[
 C\left(\theta+\theta^{-1-\nu}
           \sum_j z_j^2\delta_j^{1-\nu}\right)\cE=o(1)\cE .
\]
Indeed $\delta_j=1/(\lambda z_j^4)$, so the sum over $j$ is
$O(\lambda^{-1+\nu})$.
\end{proof}

\subsection{Large clock errors are paid for by an ancestor}\label{sec:large-errors}

Suppose $v$ is the left child of $g$. In $2L$ visits to $g$, say
$3L/2$ go left and $L/2$ go right. The prediction at $v$ covers
$50\%$ more visits than intended. But the imbalance at $g$ is
$L$. At scale $L$ this gives the parent energy $\Omega(L^2)$
by \eqref{eq:energy}. Even losing the whole prediction costs at most
$O(aL^2)$ before weighting, since $|f_K|\le aL$. The two nodes
have comparable weights and populations, so the loss is only an
$O(a)$ fraction of the parent's weighted energy.

This is why we share weak predictions. To make the argument work
over many levels we must find the ancestor responsible for the
clock error and bound how often we charge it.

\begin{lemma}[Large clock errors]\label{lem:large-clock-loss}
The expected total timing loss at bad origins is $o(1)\cE$.
\end{lemma}

\begin{proof}
Write the path as $v_0=g,v_1,\ldots,v_d=v$. In any one interval of
group visits, let $N_i$ count the visits reaching $v_i$, and let
$D'_i$ be the number sent toward $v_{i+1}$ minus the number sent
to its sibling. Use the same interval at every node, stopping when
$v$ dies. Write $\ell_i=2^{-i}W$ for the number of visits expected
under an even split of $W$ visits. Then $\ell_d=L$ and
\begin{equation}
  2N_{i+1}=N_i+D'_i,\qquad
  \frac{N_d}{L}-\frac{N_0}{W}
       =\sum_{i=0}^{d-1}\frac{D'_i}{\ell_i}.
  \label{eq:witness}
\end{equation}
Indeed each summand is $N_{i+1}/\ell_{i+1}-N_i/\ell_i$.
Thus the discrepancy between the clocks is exactly the sum of
the normalized imbalances along the path.

For a bad origin take the first interval that fails the test in
Section~\ref{sec:small-errors}. The discrepancy exceeds $\delta$
in absolute value, so some split satisfies
\[
              |D'_i|\ge(\delta/G)\ell_i .
\]
Take the \emph{first} such split $w=v_i$ and write $\ell=\ell_i$.
The earlier terms sum in absolute value to at most $\delta$.
Consequently $N_i/\ell\le N_0/W+\delta\le1+2\delta\le3$.
This is why we take the first split. The entire imbalance lies
in a short neighborhood of the origin's visit $t_w$ to $w$, so
\[
                    M_w(t_w,\ell)\ge(\delta/G)\ell .
\]

\hd{How much can one origin cost?}
For a bad origin we allow the loss of the whole intended gain
and the absolute gain on the first $2L$ actual visits, even if
the prediction has the wrong sign throughout. Summing over the
shares of $K$ gives at most $CaL^2 w_v/s_v$ by \eqref{eq:share}.
Fix the visits through $v$'s depth. Given $j,L$ and a candidate
origin, the failed interval and the first offending split are
determined. We can drop the class test after using $|f_K|\le aL$.
Averaging over the shift at $v$ now replaces $aL^2$ by $aL$,
since the candidate starts a window of length $L$ with probability $1/L$.

To transfer this charge to $w$, observe that $L/s_v\asymp
\ell/s_w$ by \eqref{eq:path}. For any two nodes on a path within
$G$ edges of each other, their weights differ by a factor at most
$\Gamma_G=C G^{34}$. Indeed, if the smaller $u$ is at least
$1/(8G)$, the edge bound in the proof of Lemma~\ref{lem:geometry}
bounds the ratio of the two $u$'s by $1+32G^2$. Otherwise
\eqref{eq:reciprocal} gives comparable $b$'s, both small, and
hence comparable $u$'s.

With $p=2+\nu$, the expected charge per candidate origin is at most
\[
 C a\Gamma_G\frac{w_w}{s_w}\,
 \ell\,\ind_{\{M_w(t_w,\ell)\ge\delta\ell/G\}}
 \le C a\Gamma_G(G/\delta)^p\frac{w_w}{s_w}\,
           \ell\left(\frac{M_w(t_w,\ell)}{\ell}\right)^p .
\]
The factor $\ell(M_w(t_w,\ell)/\ell)^p$ is exactly the contribution
of this center and scale to $E_{\mathrm{density}}$ at $w$.

\hd{How often can we charge the same imbalance?}
Fix $j,w,\ell$ and the target depth. The position of $w$ in its
group fixes $i$, hence $W$ and $L$. Each visit $t_w$ to $w$
reaches at most one node at the target depth, so it accounts
for at most one candidate origin there. We pay for at most $G$
depths, even though the group can have exponentially many nodes.
Thus the total loss for class $j$ is at most
\begin{equation}
             C a\Gamma_G G(G/\delta)^{2+\nu}\cE .
             \label{eq:bad-cost}
\end{equation}
A bad origin requires $G>1$, hence $z>\lambda$. In this range
\[
   G\le z^{16},\qquad \Gamma_G=O(z^{544}),\qquad
   \delta^{-1}\le z^5,\qquad a\le z^{-4096}.
\]
The factor $a$ more than offsets all three other factors in
\eqref{eq:bad-cost}. Summing over these classes gives $o(1)\cE$.
\end{proof}

\subsection{Why amplification is affordable}\label{sec:amplification}

Sampling preserves a linear gain, but a skew used with probability
$\rho$ and amplified by $1/\rho$ has its expected square multiplied
by $1/\rho$. To bound $\cC$, we use the sampling identity for one
factor of $x_K^2$ and the deterministic skew bound for the other.

By \eqref{eq:change} and \eqref{eq:size},
\begin{equation}
  \pi\delta W L x_K^2
    =\underbrace{\pi\delta W|x_K|}_{\lambda |f_K|/s_v}
       \cdot L|x_K|
    \le \frac{C b_v^2}{\lambda z^6}\,\frac{f_K^2}{s_v}.
    \label{eq:sample-square}
\end{equation}
The factor $\pi\delta W$ accounts for all possible starts of $K$.
At any visit at most $Cz\log\lambda$ contributions of this class
overlap by Section~\ref{sec:skew}. Thus Cauchy--Schwarz gives
\[
   \frac{z^2 x_j(t)^2}{b_v^2}
       \le \frac{C z^3\log\lambda}{b_v^2}
              \sum_{K\text{ active in class }j} x_K^2 .
\]
Multiplying by $w_v$, we can charge each active prediction $f_K$
its own term on the right. Equation~\eqref{eq:sample-square} suffices
to pay for $O(L)$ visits per prediction. What if a prediction lasts
much longer? Each visit beyond the first $2L$ reveals an especially
large clock error, so we can use the ancestor argument again.

\begin{lemma}[Visits beyond $2L$]\label{lem:excess-loss}
On visits beyond the first $2L$ covered by each prediction, the
expected sum of absolute normalized gains and quadratic charges
is $o(1)\cE$.
\end{lemma}

\begin{proof}
Fix one possible start and one such visit. By \eqref{eq:size}
and $|f_K|\le aL$, the ratio of the quadratic charge to
$w_v|x_K|/\lambda$ is at most
\[
      \frac{C\lambda z^3\log\lambda}{b_v^2}|x_K|
       \le \frac{Ca\log\lambda}{\lambda z^3}\le 1 .
\]
Since $Q_t=O(1)$, the expected sum of both charges is at most
\[
     C\frac{w_v\pi |x_K|}{\lambda}
        = C\frac{w_v |f_K|}{s_v\delta W}
        \le C\frac{w_v a}{\delta s_g}
\]
by \eqref{eq:share} and \eqref{eq:path}.

Apply \eqref{eq:witness} to the actual duration of this start,
clipped to the lifetime. Now $N_d>2L$ and $N_0\le W$, so the
discrepancy exceeds $1$. At the first split $w=v_i$ with
$|D'_i|\ge\ell_i/G$ we have $N_i\le2\ell_i$. Writing
$\ell=\ell_i$, we can center the neighborhood at the excess
visit itself. Its visit number $t_w$ at $w$ satisfies
$M_w(t_w,\ell)\ge\ell/G$.

For fixed $j,w,\ell$, target depth and visit $t_w$, there are
at most $W$ possible starts covering this visit. At each start
the visited node has at most one available prediction of that length.
Multiplying the preceding bound by $W$ and using
$W/s_g\asymp\ell/s_w$ gives at most
$Ca\Gamma_G(w_w/s_w)\ell/\delta$. As in
\eqref{eq:bad-cost}, the threshold $\ell/G$ now gives a total of
\[
           C a\Gamma_G G^{p+1}\delta^{-1}\cE
\]
for this class. Again $z>\lambda$, so the sum is $o(1)\cE$.
\end{proof}

\begin{lemma}[Quadratic cost]\label{lem:quadratic-cost}
For sufficiently large $\lambda$ and then sufficiently large $n$,
$\cC\le\cE$.
\end{lemma}

\begin{proof}
It remains to pay for the first $2L$ visits of each prediction.
Summing the quadratic charge over all possible starts of $K$
and applying \eqref{eq:sample-square} bounds its expected cost by
\[
    \frac{C w_v z^3\log\lambda}{b_v^2}\,\pi\delta W L x_K^2
        \le \frac{C\log\lambda}{\lambda}
                 \frac{w_v f_K^2}{s_v z^3}.
\]
Summing by \eqref{eq:squares} gives $O((\log\lambda)/\lambda)\cE$.
By Lemma~\ref{lem:excess-loss}, the remaining charges total
$o(1)\cE$ in expectation. Together these bounds give the claim.
\end{proof}

\subsection{Which predictions can we afford to discard?}\label{sec:discard}

We have compared each eligible prediction with what it earns on
the group clock, setting aside rejected shares. We now bound
those shares and the predictions that were never eligible.

Section~\ref{sec:finish} used the selection rule to limit how many
times we move a key. What does that rule cost us in gain? A short
prediction can be rejected only because other available predictions
cover enough of the same keys. Each prediction counted in $D(y)$ has
$|f_K|>aL/2$, so we can use the squares $f_K^2$ to pay for the lost gain.

\begin{lemma}[Rejected predictions]\label{lem:rejection-loss}
The expected sum of the absolute values of the shares rejected
by \eqref{eq:select} is $O(\cE/\lambda)$.
\end{lemma}

\begin{proof}
Fix a class and a possible ringing at $g$. At $v$, the absolute
value of one share of \eqref{eq:target} is at most
\[
    C\frac{w_v a L^2}{s_v\delta W}
       \le C\frac{w_v n_v a W}{\delta s_g^2}
\]
by \eqref{eq:path}, since $n_v\asymp s_v$. Rejection means
$RW<\overline D_v$ by \eqref{eq:select}. The durations at $v$
are distinct dyadic powers, so the rejected ones sum to at most
$2\overline D_v/R$. Summing over nodes in the group gives a loss
of at most
\[
 \frac{C a}{R\delta s_g^2}\sum_v w_v n_v\overline D_v
 \le \frac{C a G\Gamma_G}{R\delta s_g^2}
       \sum_{K:\ |f_K|>aL/2} w_v n_v W .
\]
For the inequality, sum first over keys. Each duration in $D(y)$
is counted at most once per level on the path of $y$, with
weights within a factor $\Gamma_G$ of its own. The right-hand sum
is over the available predictions, including any that are rejected.

For each such prediction, \eqref{eq:path} and $|f_K|>aL/2$ give
\[
       \frac{w_v f_K^2}{z s_v\delta W}
                   \ge c\frac{w_v n_v a^2 W}{z\delta s_g^2}.
\]
The left side allocates the squared prediction evenly over its
$\delta W$ possible starts. Summing over starts and using
\eqref{eq:squares} therefore bounds the total expected loss by
\[
 C\sup_j\left(\frac{G\Gamma_G z}{Ra}\right)\cE
       =O(\cE/\lambda),
\]
since $R=\lambda/a^2$ and $a\le z^{-4096}$.
\end{proof}

For a prediction that is never eligible, we lose the entire target
in \eqref{eq:target}. We first consider the two cutoffs on size,
then the path test for the predictions that remain.

\begin{lemma}[Omitted lengths and classes]\label{lem:omission-loss}
The expected loss from omitting predictions with $\delta L<1$ or
$G>H$ is $O_\lambda(\cR)$.
\end{lemma}

\begin{proof}
For a fixed class and length, the absolute target of a prediction is
at most $CaL^2 w_v/s_v$. Dropping the class test and averaging
over the shift gives at most $CaL w_v/s_v$ per visit.
For $\delta L<1$ the lengths sum to at most $2/\delta$.
Since $\sum_j a_j/\delta_j=O_\lambda(1)$, the loss is at most
\[
      C_\lambda\E\sum_v w_v\sigma_v/s_v=O_\lambda(\cR)
\]
as in \eqref{eq:ideal-total}. For $G>H$ use $\sum_L L\le2h$
and $h/s_v\le b_v$. Since $\sum_{j:G_j>H}a_j=O(H^{-3})$,
the loss is again $O(\cR)$.
\end{proof}

\begin{lemma}[Failed path tests]\label{lem:path-loss}
Among predictions with $\delta L\ge1$ and $G\le H$, the expected
loss from failed path tests is $o(1)\cE$.
\end{lemma}

\begin{proof}
Summing over lengths as in Lemma~\ref{lem:omission-loss} gives
an expected loss of at most $Cw_v a$ per visit. A failed test
tells us that the path was already uneven when $v$ was born.
At some ancestor $w$, either the fractional population imbalance
or the magnitude of the skew used for $v$'s reference width
exceeded $1/(1000G^2)$.

In the first case $M_w+1\ge s_w/(1000G^2)$ since $w$ started at
a median. When there is a visit to charge,
\[
               \sigma_w\le s_w\le C G^4(M_w^2+\sigma_w)/s_w .
\]
In the second case the skew used at $w$ for $v$'s reference
width is a sum of whole classes that stays fixed while $v$
survives. Its magnitude is at most $Cb_w Z_{w,t}$ by the same
Cauchy--Schwarz bound as in Lemma~\ref{lem:lifetime}. Thus
$1\le C G^4 Z_{w,t}^2$ at each charged visit.

There are at most $G$ target depths per ancestor visit. Thus the
expected loss for class $j$ is at most
\[
           Ca\Gamma_G G^5(\cE+\cC).
\]
The empty path always passes, so we need only sum over $z>\lambda$.
By Lemma~\ref{lem:quadratic-cost}, $\cC\le\cE$, so this costs
$o(1)\cE$.
\end{proof}

\subsection{Putting the bounds together}

\begin{proof}[Proof of Lemma~\ref{lem:loss} assuming Lemmas~\ref{lem:gain} and~\ref{lem:variation}]
By \eqref{eq:ideal-total}, we start with expected normalized gain
at least $c_0\cE-C\cR$. After correcting for the derivative,
we lose the entire target of each ineligible prediction. For eligible
predictions we lose the rejected shares, pay for timing errors on
the remaining shares, and account separately for visits beyond $2L$.
This gives the following bounds on the losses in passing to
$\cG/\lambda$.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrc@{}}
\hline
Source of loss & What pays for it & Expected loss & Lemma\\
\hline
Derivative correction & Bounded variation of $Q$ & $O(\cE/\lambda)$ & \ref{lem:derivative-loss}\\
Small clock errors & Energy near the endpoints & $o(1)\cE$ & \ref{lem:small-clock-loss}\\
Large clock errors & Imbalance at an ancestor & $o(1)\cE$ & \ref{lem:large-clock-loss}\\
Visits beyond $2L$ & Imbalance at an ancestor & $o(1)\cE$ & \ref{lem:excess-loss}\\
Rejected predictions & $f_K^2$ for $K$ counted in $D(y)$ & $O(\cE/\lambda)$ & \ref{lem:rejection-loss}\\
Omitted lengths and classes & Residual error & $O_\lambda(\cR)$ & \ref{lem:omission-loss}\\
Failed path tests & Ancestor imbalance or skew & $o(1)\cE$ & \ref{lem:path-loss}\\
\hline
\end{tabular*}
\end{center}
Thus for sufficiently large $\lambda$,
\[
   \frac{\cG}{\lambda}
     \ge \big(c_0-o(1)\big)\cE-C_\lambda\cR
     \ge \frac{c_0}{2}\cE-C_\lambda\cR .
\]
Multiplying by $\lambda$ and absorbing this factor into $C_\lambda$
gives the gain bound in \eqref{eq:strong}. Lemma~\ref{lem:quadratic-cost}
gives the other bound, $\cC\le\cE$.
\end{proof}

The reason one energy suffices is that it measures imbalance
wherever it occurs. The same predictions that protect a node from
crowding earn enough to tolerate small shifts of their own
endpoints and large timing errors at descendants.

\subsection{Proof of the ideal prediction bounds}\label{sec:ideal-proof}

We return to a single node with fixed signs and a fixed shift.
First we verify that \eqref{eq:windowenergy} measures energy using
prediction windows. We then analyze the two components of the
prediction separately.

\begin{proof}[Proof of Lemma~\ref{lem:gain}]
Put $p=2+\nu$. We compare the two sums in \eqref{eq:energy}
with their counterparts in \eqref{eq:windowenergy} one at a time.
Every center in $J$ sees all of $J$ at scale $|J|$, so
$M(t,|J|)\ge M_J$ for all $t\in J$. Summing over these $|J|$
centers covers the term for $J$ in each sum.

Conversely, for $L\le N$, round $L$ up to a power of $B$. A
neighborhood meets at most $18$ windows of that size, and every
subinterval sum in a window is bounded in magnitude by twice its
prefix maximum. Each window serves $O_B(L)$ centers at $O_B(1)$
lengths. Replacing $L$ by the rounded length changes either
weight by at most a constant factor.

For $L>N$ there are $O(L)$ nonzero centers and $M(t,L)\le2M$.
Summing the geometric tails costs $O(M^2)$ for length and
$O(M^p/N^\nu)$ for density. At most two windows of length $N$
meet the lifetime, and their prefix maxima sum to at least $M$.
Their respective terms therefore cover both tails, and the length
term also covers $M^2$. This proves \eqref{eq:windowenergy}.

In analyzing the two components we include windows with $f_K=0$,
since the components may cancel. This leaves every $F(l)$ unchanged.

\hd{The basic See-Saw identity.}
Recall from Section~\ref{sec:pred} that predicting the imbalance
$X_i=\sum_{h<i}S_{V_h}$ on child window $V_i$ earns $X_i S_{V_i}$.
Summing \eqref{eq:basic} down to length-one windows gives total gain
$(S_V^2-\sum_{t\in V}Y_t^2)/2$, where the sum of squares counts only
actual visits. We now show how the two terms of \eqref{eq:prediction}
improve on this identity.

\hd{How the running extrema earn $E_{\mathrm{length}}$.}
Suppose a positive imbalance builds up and then returns to zero.
The running maximum remembers the peak, reducing the prediction
$2X_i$ on the way back down. Here is how much this saves.
Fix a window $J$ of length $m_*$. Let $H^+,H^-$ be the final prefix
maxima of the signs and their negatives in $J$, and put $A=(H^+)^2+(H^-)^2$.
Summation by parts for the two running maxima gives
\[
 A\le 2(H^+-H^-)S_J-2\sum_{t\in J} F_J(t)Y_t
 \le A/2+2 S_J^2-2\sum_{t\in J}F_J(t)Y_t .
\]
For the first inequality, a rise from $h_0$ to $h_1$ occurs at prefix
value $h_1$ and contributes $h_1(h_1-h_0)\ge(h_1^2-h_0^2)/2$.
The second uses $(H^+-H^-)^2\le A$.

Inside $J$, before division by $4B$, the gain from the first term is
exactly
\[
 S_J^2-\sum_{t\in J}Y_t^2-\sum_{t\in J} F_J(t)Y_t .
\]
Indeed the squares in \eqref{eq:basic} telescope inside $J$.
For each visit $t$, the corrections on the chain from $J$ to the
length-one window $\{t\}$ telescope to $F_J(t)$. This gain is at
least $M_J^2/4-\sum_{t\in J}Y_t^2$. Its absolute value on any prefix
is at most $C M_J^2+\sum_{t\in J}Y_t^2$, since $F_J$ has total variation
at most $2M_J$. Truncating the signs leaves every earlier prediction
unchanged.
For each possible length $m$, the probability of $m_*=m$ is within
$2\cdot 2^{-4H}$ of $(1-B^{-\nu})(m/N)^\nu$ for $m>1$, and of
$N^{-\nu}$ for $m=1$. Since $N\le s\le 2n$ for $\lambda^{16}\ge B$, these
probabilities are comparable to $(m/N)^\nu$. Thus the first component
earns at least $cE_{\mathrm{length}}-C\sigma$ in expectation,
and its expected maximum absolute prefix gain is at most
$C(E_{\mathrm{length}}+\sigma)$.

\hd{How the random threshold earns $E_{\mathrm{density}}$.}
The random threshold in \eqref{eq:prediction} changes the exponent in
\eqref{eq:basic} from $2$ to $p=2+\nu$. This time we want each window
to contribute even after paying for its children. Put
$U_J=|S_J|^p/|J|^\nu$. For a parent $V$ with children of length $L$ let
$h_i=(B+2i)L$ for $0\le i\le B$. The inequality we need is
\begin{equation}
 |x+y|^p\le (h_i/h_{i-1})^\nu |x|^p+p|x|^\nu xy
                 +(1+4\nu) B^{\nu/2}|y|^p .                      \label{eq:young}
\end{equation}
Taylor's remainder at $x$ is at most
$(1+4\nu)\max(|x|,|y|)^\nu y^2$ since $p(p-1)2^\nu/2\le1+4\nu$.
If $|x|>|y|$, use Young's inequality
\[
 |x|^\nu y^2\le \frac{\nu}{pB}|x|^p+\frac{2}{p}B^{\nu/2}|y|^p
\]
and $\log(h_i/h_{i-1})\ge2/(3B)>(1+4\nu)/(pB)$.
This proves \eqref{eq:young}.

Substitute $x=X_i$, $y=S_{V_i}$ for the $i$th child window $V_i$.
Divide by $h_i^\nu$ and sum over $i$. The first terms telescope, giving
\[
 3^{-\nu}U_V\le p\sum_i X_i(|X_i|/h_i)^\nu S_{V_i}
                      +(1+4\nu)B^{-\nu/2}\sum_i U_{V_i}.
\]
The child coefficient is strictly less than $3^{-\nu}$. Thus summing
over parents leaves a constant fraction of $\sum_J U_J$, up to an
error of order $\sum_{J:\,|J|=1}U_J=\sigma$. The sum of products
is the expected gain from the second term before normalization,
apart from rounding the random number. The rounding costs
$O(2^{-4H}nH\sigma)=O(\sigma)$ because $|X_i|\le T\le n$ and the
windows at each length are disjoint. For the upper bound on every prefix, use
$|X_i|\le M_V$ and $|S_{V_i\cap[1,l]}|\le2M_V$. The expected sum of
absolute upper bounds is at most $C\sum_V M_V^p/|V|^\nu+O(\sigma)$.

To pass from sums to maxima, decompose a prefix of $J$ into at most
$B$ windows of each length $|J|/B^r$. The triangle inequality in $\ell^p$
over $J$ gives
\[
 \left(\sum_J M_J^p/|J|^\nu\right)^{1/p}
 \le B\sum_{r\ge0} B^{-r\nu/p}\left(\sum_I U_I\right)^{1/p}.
\]
At distance $r$ bound the largest descendant sum to the power $p$ by
the sum of those powers. Each descendant has at most one such ancestor.
Thus the second component
earns at least $cE_{\mathrm{density}}-C\sigma$ in expectation,
and its expected maximum absolute prefix gain is at most
$C(E_{\mathrm{density}}+\sigma)$. Adding the bounds for the two
components and using \eqref{eq:windowenergy} proves the claims
about $F$.

\hd{Bounding the sizes of the predictions.}
Finally $|f_K|\le C M_V$ since each extremum changes by at most $M_V$
between the two starts. Thus \eqref{eq:class-weight} and $|V|=BL$ give
\[
  \frac1{z_K}\le C\left((|V|/N)^\nu+(M_V/|V|)^\nu\right),
\]
using $N\le s$ and absorbing $B^\nu$ into the constant.
Summing over the $B$ children proves the first bound of
\eqref{eq:squares} by \eqref{eq:windowenergy}. For the second bound use
that first bound when $M(t_K,L)\le |f_K|$. Otherwise
$(L/N)^\nu+(M(t_K,L)/L)^\nu\ge c/z_j$ by \eqref{eq:class}.
Every center in $K$ sees this neighborhood at length $2L\le N$.
The windows of a fixed length are disjoint, proving the claim.
\end{proof}

\subsection{Proof of the variation bounds}\label{sec:variation-proof}

\begin{proof}[Proof of Lemma~\ref{lem:variation}]
Only a class shared with an ancestor can change $v$'s width during its
lifetime. The larger the group, the smaller the change. We show that
the changes shrink fast enough to pay even for their total variation.

Growth alone contributes $O(\alpha b_v^3)$ by monotonicity.
Adding class $i$ changes the log width by at most
$C b_v^2G_i^3 a_i$ by the proof of Lemma~\ref{lem:geometry}. The
resulting change in $Q$ has magnitude at
most $C b_v G_i^3 a_i$. Between changes of the included skews its
total variation, summed over all such intervals, has the same bound.
Indeed the derivative of $(u_v/U)^{17}$ is $O(1/b_v)$ on this range,
its second derivative is $O(1/b_v^2)$, and total log growth is at most
$\alpha b_v^4$.

For each included class $l\le i$ with $G_l>1$, the group root lives
throughout this lifetime. Its clock rings at most $1+\lambda^4 z_l^{10}$
times in its own lifetime, by its visit limit. From one batch at most
$C G_l z_l\log\lambda$ removals can affect this path, counting the possible
ancestors and their retained durations. This includes batches that
began before $v$ was born. Thus there are at most
$C\lambda^5 z_i^{27}$ jumps from all classes through $i$, since
$G_l\le z_l^{16}$ and each dyadic $z_l$ occurs at most $4096$ times.
Adding class $i$ therefore changes $Q$ by a sequence of norm at most
$C\lambda^5 z_i^{75}a_i$. There is no change unless $z_i>\lambda$.
For $z_i>\lambda$ the bound is $C z_i^{-4016}$. Summing over $i$, or over
$i\ge j$ for the second bound, proves the lemma.
\end{proof}

\appendix
\section{Implementation on the Word RAM}\label{sec:ram}

We prove the time and space bounds in Lemma~\ref{lem:constant-slack}.
Starting with $n$ sorted keys in $4n$ slots, we use $O(n)$ auxiliary
words and $O(n+TH)$ expected time for initial placement and $T\le n$
insertions by rank, where $H=\lceil\log_2(n+2)\rceil$.

The data structure needs the signs of past visits only when a clock
rings. At that point it can recover the available predictions directly
from the signs. All arithmetic uses $O(H)$-bit numbers, each fitting
in a constant number of words.

\hd{Finding available predictions.}
At each internal node store the signs in a bit string. For each length
$L$, only the prediction for the window containing the next local
visit can be available. The window's start $t$ follows
from the shift and the current count. Ignore the window if $t<1$
or visit $t$ has yet to occur. A range sum gives $X$. Two range
maxima and minima of prefix sums give the difference
$F_J(t)-F_J(t_V)$, since the starting value for $J$ cancels.

For each child store the parent's visit count $c$ at its birth. The
child's visit $t$ occurred at the $t$th occurrence of its direction
after position $c$ in the parent's string. Repeating this search up
to $g$ recovers $r_0$. All these strings still exist.

\hd{Storing signs.}
Pack $H$ signs per word. For each full word store cumulative direction
counts and the extrema of the prefix sums within the word, measured
from the start of the lifetime. A segment tree over full words supports
range extrema in $O(H)$ time, scanning the two partial words directly.
Binary search on the counts and a scan within one word find an occurrence
in $O(H)$ time. A completed word takes $O(H)$ time to index, hence
constant amortized time per append. Allocate $O(1+s/H)$ words at birth.
At one depth the birth sizes in a subtree of current size $s_*$ sum to
at most $s_*$. Over all depths the strings thus take $O(s_*)$ words
and initialization time.

\hd{Inspecting and rebuilding a subtree.}
Every leaf has $\Omega(H^5)$ keys by the proof of Lemma~\ref{lem:geometry}, so a
subtree of size $s_*$ contains $O(s_*/H^5)$ nodes. A ringing
can afford $O(H^4)$ operations per node. There are $O(H)$ lengths,
each requiring $O(H)$ searches in bit strings. To test \eqref{eq:select},
pass the sums defining $D(y)$ down the tree and return their population
totals up the tree. Below the last level all keys on the same branch
have the same sum. A second traversal finds the highest nodes for each
duration. Reference widths and path tests can be computed by walking
the ancestor path and summing the appropriate classes at each ancestor.
All of this fits in the allowance. Use a sorted list of the keys and
array indices for choosing new medians. Only the occupied positions
and the local leaf arrays need to be scanned.

\hd{Processing one insertion.}
Use an order-statistic tree on the keys to translate ranks.
Store links in list order and pointers to their slots.
Maintain population counts for the bisected intervals at leaves.
These operations cost $O(H)$ per insertion plus the lengths of the
intervals repacked.

Precompute the list of group roots and classes by depth, in order
of $(k,j)$. It has $O(H)$ entries by \eqref{eq:groupcost}.
Extend the search path as the last level $k$ increases, checking whether
the corresponding clocks ring. A surviving group root must be checked even
if the path reaches a leaf before the group's last level. Each class
at a group root needs only the current batch. Store its removals in
order of duration, with a linked list of highest nodes for each duration.
Unlink a node when it is replaced. Checking the next removal takes
constant time. Charge empty lists to the start and visit only the
recorded subtrees for nonempty lists. These lists, the
active terms and all other tree records need at most $O(H^3)$ words
per node besides the sign strings and the arrays themselves.

\hd{Arithmetic.}
Compute the logarithm in the leaf threshold by bit length.
All random choices use uniform bits. In particular the comparison
with $q$ in \eqref{eq:prediction} uses a fixed integer power, and every
$f_K$ is an integer multiple of $1/(4B)$. At one node the terms in
\eqref{eq:change} have common denominator $s_v$ times a power of two
with $O(H)$ bits. Thus both the sums and the rounded splits are exact.
The time bound allows $O(H)$ word operations per division at a tree
node. To spread keys evenly in a leaf, use one division followed by
additions with remainders. The logarithms in the
potential are used only in the proof.

The total space is $O(n)$ words. We can build the tree and lay out
the initial $n$ keys in $O(n)$ time. Each inspection or rebuild takes
time linear in the population charged for it in Section~\ref{sec:finish}.
By \eqref{eq:depth}, these charges and the work at the leaves total
$O(TH)$ in expectation. Adding $O(H)$ time per insertion for the
search path gives the claimed $O(n+TH)$ expected time.

\section{Packed-memory arrays with a single layout}\label{sec:packed}

A \emph{packed-memory array} (PMA) asks in addition that the number
of empty slots between consecutive live keys be bounded by a constant.
This requirement changes the role of deletions. Deleting a whole
interval of keys can leave an arbitrarily long gap unless we move
some of the surviving keys. Even within a single leaf, using just
the leftmost part of the subarray can leave a long gap at its right
end. We give a variant that handles both issues. It maintains just
one split of space at each node.

\begin{theorem}\label{thm:packed}
Let $0<\epsilon\le 1$ and $H=\lceil\log_2(2+\epsilon n)\rceil$.
In $\lceil(1+\epsilon)n\rceil$ slots we can maintain up to $n$ live
keys with an absolute constant bound on the gaps between successive
keys, for every outcome of the random choices. For an oblivious
sequence of $T$ insertions and deletions starting with $N_0$ keys,
the expected number of moves, including initial placement, is
\[
                 O\big(N_0+T H(\epsilon^{-1}+\log H)\big).
\]
On the word RAM the algorithm uses $O(n)$ auxiliary words and
$O(n+T H(\epsilon^{-1}+\log H))$ expected time.
\end{theorem}

Here is the difficulty with mixing the two kinds of updates.
Starting at a median cut, alternate an insertion on the left with a
deletion on the right. After each pair the visit imbalance is zero,
but the difference of the two populations has increased by two.
Thus the calculation of $d_t$ in Lemma~\ref{lem:lifetime} no longer
applies. The proof of Lemma~\ref{lem:path-loss} encounters exactly
the same problem when a path test fails.

We will keep the original signs, $+1$ for a left visit and $-1$ for
a right visit, regardless of the type of update. For a node born with
$s$ keys, after $t$ visits use \emph{two} estimates of its population,
\[
                        s+t\qquad\text{and}\qquad s-t.
\]
The first counts every visit as an insertion, the second as a
deletion. Near the crowded end we use the first estimate and give
the busier side more slots. Near the sparse end we use the second
and give the busier side fewer slots. In both cases we predict the
imbalance between left and right visits.

The two ends play different roles. Space may be very tight at the
root, but we can afford to get quite a bit sparser before gaps
become a problem. We take advantage of this asymmetry by placing
the switch between orientations on the sparse side of the root.
A subtree approaching the sparse limit falls back on a classical
PMA. A subtree approaching the crowded limit starts a fresh copy
of our algorithm at a smaller scale. We will show that the fraction
of visits reaching such copies drops faster than their cost grows.

\subsection{Choosing the scale of a call}\label{sec:pma-scale}

Put $k_*=\lceil\log_2 H\rceil$ and $\alpha=\lambda^{-16}$.
As in the main proof, take $\lambda$ sufficiently large and then $H$
sufficiently large. For bounded $H$, packing all live keys into the
first available slots on each update suffices since $n=O(1/\epsilon)$.
We use live keys throughout this appendix. The insertion-only
algorithm's slack parameter $b$ is no longer needed.

\hd{Top-level calls.}
Let $\xi$ be the largest dyadic power at most
$\min\{\epsilon/2,1/(64k_*)\}$. Let $S$ be the current number of
live keys. If $\xi S<256/\alpha$, perform one update and pack the
resulting list into the first slots of the array. This includes the
case $S=0$ and costs $O_\lambda(1/\xi)$ per update. Otherwise start
a \emph{call} on these $S$ keys in the first
$m=\lceil(1+\xi)S\rceil$ slots. After the single update or the end
of the call, repeat with the new value of $S$.

\hd{One call.}
The parameters of a call, including a recursive one, are fixed by
its initial population $S$ and width $m$. Set
\[
       b_* = m/S-1,\qquad \eta=b_*/128,\qquad
       c_*=\log(1+b_*+k_*\eta).
\]
Here $b_*$ is the excess width per key at entry. The separation
between the initial log width per key and $c_*$ is about
$k_*\eta$. In Section~\ref{sec:pma-drift} this will give us
enough potential at the root to pay a constant loss per level.
At the top $\xi\le b_*\le 2\xi$. We will maintain
$0<b_*\le 1/(16k_*)$ in every call. Run for
$\lfloor\alpha\eta S\rfloor$ updates or until interrupted from
outside. A completed top call pays for the next linear rebuild
at rate $O_\lambda(1/\xi)$ per update. Each call starts its own
tree at depth zero, with the same global $H$.

Keep a median cut by storing its current left and right live counts.
At birth put $\lceil s/2\rceil$ keys on the left. Route by rank,
breaking an insertion tie at the cut to the left. A deletion removes
its key immediately. A node's quota is
$h=\lfloor\alpha\eta s\rfloor$ visits of either kind. As before,
replace the highest expiring node and retain the reference-width
rule in Section~\ref{sec:details}. The root's expiration ends the call.
A node with reference log width per key $u=\log(m_0/s)$ is a leaf if
\begin{equation}
   s\eta<H^5,\qquad
   e^u\le 1+b_*/2,\qquad\text{or}\qquad
   e^u\ge 1+b_*+3k_*\eta .
           \label{eq:pma-stop}
\end{equation}
Use the first applicable test and call these leaves \emph{small},
\emph{crowded} and \emph{sparse}, respectively. Small and sparse
leaves use the local rule in Section~\ref{sec:pma-leaves}.
At a crowded leaf start a recursive call on its current keys
in its entire current subarray. Discard that call whenever the
leaf is repacked or replaced. If the recursive call finishes
first, restart it with the then current population and the same
width. Every such restart uses fresh randomness. Only the top
call may leave an unused suffix of the physical array.

\hd{Predictions.}
Freeze the orientation $\rho=+1$ if $u\le c_*$ and $\rho=-1$
otherwise. Use the new $h$ to set the prediction window lengths
as in Section~\ref{sec:pred} and apply the prediction rule of
Section~\ref{sec:details} to the signs of the visits. Round
\[
                    \max\{|f_K|/L,L/(\eta s)\}
\]
up to a dyadic power $a=2^{-j}$ to assign a class. Thus the relevant
population scale for lengths is now $\eta s$. In particular
$N\le Bh\le\eta s$, where $N$ is the longest window length.
Keep $z,G,\delta,R$ from \eqref{eq:params}, the two cutoffs, and the
rules for prediction availability, selection, and rebuilds. Make
three changes to Section~\ref{sec:when}.
\begin{itemize}
\item At the birth of $v$, test each ancestor $p$ on the path from
$g$ down to but excluding $v$. Write $D_p$ for its cumulative
\emph{visit} imbalance and $x_p^0$ for the physical skew used in the
reference layout of $v$. Require
\begin{equation}
          \max\{|D_p|/s_p,|x_p^0|\}\le\eta/(1000G^2).
          \label{eq:pma-test}
\end{equation}
\item Round $\eta s_g/(\lambda^4 z^{10})$ up to a power of two
at least one for the period $P$. Write $\pi=1/P$.
\item Compute $x_K$ by \eqref{eq:change} as before. Use the physical
skew $\rho x$ in \eqref{eq:split}, where $x=\sum_K x_K$ at the
node. All contributions there have the same orientation.
\end{itemize}
Follow the order in Section~\ref{sec:insert}, processing the requested
update in place of the insertion. The conditioning in
Section~\ref{sec:details} still applies. A rebuild preserves the live
counts at every cut it retains. A node's orientation and leaf tests
depend only on its birth data. In particular, the node's sign sequence
and stopping time remain fixed when we expose its own shift and
random scale. The enclosing tree treats each recursive call as
local packing in a leaf. Fixing all random choices in the enclosing
tree fixes the local rank sequence up to the next repacking or
replacement, independently of the random choices in the call.

\subsection{Comparing populations on a path}\label{sec:pma-path}

Fix an instant and an edge from $p$ to its current child $v$ on
side $y\in\{+1,-1\}$. Write $t_p,t_v$ for their ages, i.e., their
numbers of visits so far. Put $o_p=s_p\bmod 2$. The side started
with $(s_p+y o_p)/2$ keys. Of its $(t_p+yD_p)/2$ visits, exactly
$t_v$ came after the current child was born. Counting all earlier
ones first as insertions and then as deletions gives
\begin{equation}
 \begin{split}
       2(s_v+t_v)&\le s_p+t_p+y(o_p+D_p),\\
       2(s_v-t_v)&\ge s_p-t_p+y(o_p-D_p).
 \end{split}                                                     \label{eq:pma-edge}
\end{equation}
These inequalities hold through arbitrarily many replacements on
either side. They will also let us telescope the potential.

In particular $s_v$ is between $s_p/3$ and $2s_p/3$ at every
internal split, using $t_p\le\alpha\eta s_p$. The depth is at most
$D=4H$ since internal sizes are at least $H^5/\eta$. Consider a path
of at most $G$ edges passing \eqref{eq:pma-test} at the birth of its
last node. In \eqref{eq:pma-edge} each error relative to
$s_p\pm t_p$ is $O(\eta/G^2+1/s_p)$. Multiplying the upper and lower
bounds separately gives, for any ancestor $w$ on that path and the
last node $v$ at distance $i$ below it,
\begin{equation}
       \left|\log\frac{2^i s_v}{s_w}\right|
                 \le C(\alpha\eta+\eta/G+1/s_v).
                  \label{eq:pma-size}
\end{equation}
Here $t_v=0$ and the rounding terms sum geometrically.
The same comparison holds on a subpath with an extra
$O(\alpha\eta)$ for the age at its lower end. Thus $s_v\asymp
2^{-d}s_g$ for every eligible prediction, regardless of the mix of
insertions and deletions.

\hd{Skews and widths.}
The proof of Lemma~\ref{lem:skew} now needs only this population
comparison. Indeed $W/s_g\asymp L/s_v$ and
\[
     \pi W\le C\lambda^4z^{10}\min\{a,\alpha\}
       \le C\lambda^4z^{10}\sqrt{\alpha a}<1/2 .
\]
Whenever a prediction is available, its clock satisfies
$\pi\asymp\lambda^4z^{10}/(\eta s_g)$.
The selection argument counts the same $O(z\log\lambda)$ kept
lengths, since the durations with $|f_K|\le aL/2$ are all
$\asymp a\eta s_g$. Consequently
\begin{equation}
 |x_K|\le\frac{C\eta}{\lambda^2z^6}\frac{|f_K|}{L},
 \qquad |x_{v,j}|\le\eta a_j/\lambda,\qquad |x_v|\le 2\eta/\lambda .
 \label{eq:pma-skew}
\end{equation}

Write $m_v$ for the current width. For $r=\pm1$ let
$U_{v,r}=\log(m_v/(s_v+r t_v))$. Throughout a lifetime,
\begin{equation}
           |U_{v,r}-u_v|\le C\eta/\lambda+O(1/s_v).
           \label{eq:pma-geometry}
\end{equation}
Indeed the classes omitted from $m_{0,v}$ change log width by at
most $(C\eta/\lambda)\sum_{j:G_j>1}G_j a_j$. This applies also to
any subset of the omitted classes. The age contributes
$O(\alpha\eta)$. To justify rounding and space simultaneously,
induct from the root. Its width is constant and $u=\log(1+b_*)$.
At a child, apply the subset bound at its internal parent and
\eqref{eq:pma-edge} at birth. A single split changes log width per
key by $O(\eta/\lambda+1/s_p)$, including rounding. Thus the
child's reference value differs by $O(\eta/\lambda)$ from the
interval between the two density thresholds in \eqref{eq:pma-stop},
since $1/s_v=O(\eta/H^5)$ at every
nonroot node. With widths comparable to populations, all rounding
errors in comparing layouts sum to $O(1/s_v)$ by geometric decay.
This proves the induction. In particular the actual density lies in
$[1/3,1-c_1 b_*]$ for an absolute $c_1>0$, also at leaves.

At a crowded leaf the reference ratio crossed the lower threshold
in just one edge. The actual ratio therefore stays within
$O(\eta/\lambda)$ of $1+b_*/2$, including after each visit.
Consequently the entry parameter $b_*'$ of every recursive call
there satisfies
\begin{equation}
                  2b_*/5\le b_*'\le3b_*/5 .
                  \label{eq:pma-recursion}
\end{equation}
This verifies the promised range of $b_*$ by induction.
Such a leaf has $s\eta\ge H^5$, so the new root has positive quota.
It can be small, but cannot itself start as a crowded leaf.
The recursion terminates since each descent to a crowded leaf
reduces the population by a constant factor.

One more consequence will be useful. On any passing suffix as in
\eqref{eq:pma-size}, the product of the reference slot fractions
differs from $2^{-i}$ by a relative $O(\eta/G+1/s_v)$. At its top
use the subset bound in \eqref{eq:pma-geometry}. Hence
\begin{equation}
                         |u_v-u_w|\le C\eta .
                         \label{eq:pma-compare}
\end{equation}
The bound holds also across any single edge by the induction above.
Thus it extends one edge above a passing suffix.

\subsection{Drift at the two ends of the density range}\label{sec:pma-drift}

Just before each update, after all starts, use the actual width at
that instant to evaluate the potential
\[
 \Psi_v=\sum_{r=\pm1}\Psi_{v,r},\qquad
 \Psi_{v,r}=\exp\left(\frac{r(c_*-U_{v,r})}{\eta}\right).
\]
The two summands measure crowding and sparsity, respectively. We
will follow only the summand with $r=\rho_v$ closely. The other
summand costs $O(1)$ per edge. This avoids dividing by the
derivative of a two-sided potential at its minimum.

For now work in one call with $T'$ updates, stopping each path at
its first leaf in this call. Whenever $v$ is internal put
\[
 w_v=\exp(|u_v-c_*|/\eta),\qquad
 Z_t^2=\eta^{-1}\sum_j z_j^2 x_j(t)^2 .
\]
The internal weights are $O(H^3)$. Indeed the exponent is at most
$\max\{64+k_*,2k_*\}$ by \eqref{eq:pma-stop}, and
$\exp(2k_*)=O(H^{2/\log 2})$. Write
\[
           w_*=\exp\big((c_*-\log(1+b_*))/\eta\big)
\]
for the corresponding root weight. It is at least
$\exp(0.9 k_*)$ since $b_*\le 1/(16k_*)$.
Use the energy $E_v$ from \eqref{eq:energy}, and put
\[
 \mathcal E_*=\E\sum_v w_v E_v/s_v,\quad
 \mathcal G_*=\E\sum_v w_v\sum_t Q_tY_tx_t,\quad
 \mathcal C_*=\E\sum_v w_v\sum_t Z_t^2 ,
\]
summing over internal lifetimes. Here $x_t$ is the skew before
multiplying by $\rho_v$. We define $Q_t$ below.

\hd{One edge.}
Number visits starting at one, let $t-1$ be the age, and write
$D_{t-1}=\sum_{i<t}Y_i$. Suppress the subscript $v$ at the parent.
For each $r$, use the provisional child population
\[
             \widehat n_r=
             \frac{s+r(t-1)+Y_t(o+rD_{t-1})}{2},
             \qquad o=s\bmod 2.
\]
By \eqref{eq:pma-edge}, the child's own estimate at this visit
is at most $\widehat n_+$ for the crowded summand and at least
$\widehat n_-$ for the sparse one. These changes can only decrease
the corresponding potentials. This comparison is pointwise and
includes a child born at the current update.

Let $U^*_t$ be $U_{v,\rho}$ with the changes above $v$ evaluated
without rounding, as in \eqref{eq:factor}. More explicitly, for the
side $y_p$ of ancestor $p$ containing $v$, write $x_p(t)$ for its
unoriented skew at the instant of $v$'s $t$th visit. Put
\[
 U^*_t = u-\log(1+\rho(t-1)/s)
          +\sum_{p\text{ above }v}
               \log\frac{1+y_p\rho_p x_p(t)}{1+y_p x_p^0},
 \qquad
 Q_t=\exp\big(-\rho(U^*_t-u)/\eta\big).
\]
The provisional change in $U_{v,\rho}$ across the edge is
\[
    \log(1+Y_t\rho x_t)-
    \log\left(1+Y_t\frac{o+\rho D_{t-1}}{s+\rho(t-1)}\right)+O(1/s).
\]
Both logarithms are $O(\eta)$ by \eqref{eq:pma-skew} and the quota.
The inactive summand is at most a constant at both provisional
endpoints by \eqref{eq:pma-geometry}. Taylor expansion of the active
one therefore gives, for the visited child $v'$,
\begin{equation}
 \Psi_{v'}-\Psi_v\le C+\frac{w_v}{\eta}\left[
 Q_tY_t\left(\frac{D_{t-1}}{s+\rho(t-1)}-x_t\right)
 +C\left(\frac1s+\frac{D_{t-1}^2}{\eta s^2}+\frac{x_t^2}{\eta}\right)
 \right].                                                     \label{eq:pma-taylor}
\end{equation}
Indeed the normalized second derivative is $O(1/\eta)$.
The change of $O(1/s)$ in $U$ when ignoring rounding changes
the normalized derivative by $O(1/(\eta s))$, multiplied here by
$O(\eta)$. The two occurrences of $\rho$ in each linear term
cancel. This is why the signed gain is the same at either end.

\hd{Variation.}
Form $Q^{<j}$ as in Section~\ref{sec:sampling}, restoring only
classes $i<j$ omitted from the reference width. Then
\begin{equation}
       \norm{Q-1}\le 1/\lambda,\qquad
       \norm{Q-Q^{<j}}\le z_j^{-4}/\lambda .
       \label{eq:pma-variation}
\end{equation}
To see this, the age term divided by $\eta$ is monotone with total
change $O(\alpha)$. Adding a shared class $i$ changes the exponent
by $O(G_i a_i/\lambda)$, from at most $G_i$ ancestors in
\eqref{eq:pma-skew}. On intervals between ancestor changes the
difference of exponentials is a constant times the same monotone
age factor. All exponents here are bounded. The number of jumps
through class $i$ is at most $C\lambda^5 z_i^{27}$ by the count in
Section~\ref{sec:variation-proof}, since a clock rings at most
$1+\lambda^4 z_i^{10}$ times in its root's lifetime, and a batch
has $O(G_i z_i\log\lambda)$ relevant removals on one path. Thus the
variation norm contributed by this class is at most
$C\lambda^4 z_i^{43}a_i$. Only $z_i>\lambda$ can contribute,
and $a_i\le z_i^{-4096}$. Summing proves \eqref{eq:pma-variation}.

\hd{Summing over a lifetime.}
The sequence $Q_t/(1+\rho(t-1)/s)$ has bounded variation.
As in Lemma~\ref{lem:lifetime}, summation by parts against
$2Y_tD_{t-1}=D_t^2-D_{t-1}^2-1$ bounds the sum of the imbalance
terms in brackets by $C(M^2+\sigma)/s$, since
$\sigma\le\alpha\eta s$. Also $x_t^2/\eta\le C Z_t^2$.
Summing \eqref{eq:pma-taylor} along all paths, with $\Psi_{\rm end}$
the potential of the leaf reached on each path, now gives
\begin{equation}
 \E\sum_{\rm updates}\Psi_{\rm end}
 \le 3w_* T'+ C D T' +\eta^{-1}
          (C\mathcal E_*-\mathcal G_*+C\mathcal C_*).
 \label{eq:pma-telescope}
\end{equation}
The root potential is at most $3w_*$ by the quota. Here we telescope
only to the leaf. The common scale lets us price internal moves
directly, without charging the sum of the intermediate potentials.

\subsection{Sharing predictions at scale $\eta$}\label{sec:pma-sharing}

\begin{lemma}\label{lem:pma-shared}
For sufficiently large $\lambda$ and then sufficiently large $H$,
\[
    \mathcal G_*\ge c\lambda\mathcal E_*-C_\lambda\eta DT',
        \qquad \mathcal C_*\le\mathcal E_* .
\]
\end{lemma}

\begin{proof}
We give the changes to the proof of Lemma~\ref{lem:loss}.
The following three comparisons are the ones used in passing
charges between nodes.

\begin{enumerate}
\item At the birth of an eligible target, \eqref{eq:pma-size}
gives $W/s_g\asymp L/s_v$ and the analogous comparison at each
intermediate node. All these nodes survive while the target does.
By \eqref{eq:pma-compare} their weights are comparable. Thus two
eligible targets in the same group at a ringing have weights
comparable to $w_g$, even if they were born at different times.
\item At a target failing the path test, take the \emph{deepest}
failed split $p$. The suffix below that split passes, so
$w_p\asymp w_v$ by \eqref{eq:pma-compare} and the one-edge bound.
\item At every internal visit, $w_v=O(H^3)$ and $s_v\eta\ge H^5$,
so $w_v/s_v=O(\eta/H^2)$.
\end{enumerate}

\hd{Ideal gain and timing.}
In Lemma~\ref{lem:gain}, the class weight is now comparable to
$(L/(\eta s_v))^\nu+(|f_K|/L)^\nu$. The proof of \eqref{eq:squares}
and the endpoint comparison in Lemma~\ref{lem:small-clock-loss}
use $N\le\eta s_v$ in place of $N\le s_v$. The remainder of the
ideal calculation depends only on the signs and window lengths.
Even for very small $\epsilon$ the discretization of the random
scale costs only $O(2^{-4H}NH\sigma)=O(\sigma)$ since
$N\le\eta n\le 2^H$.
The ideal error $\sum_v w_v\sigma_v/s_v$ is $O(\eta DT'/H^2)$.

The sampling identity \eqref{eq:share} is unchanged.
Equation~\eqref{eq:pma-variation} gives the two derivative
corrections of Lemma~\ref{lem:derivative-loss}. The good-origin
argument thus costs $o(1)\mathcal E_*$ as before. For a bad origin
the identity \eqref{eq:witness} counts visits of either type.
Use comparison 1 above for its witnessing ancestor. The loss for
each shared class is at most
$CaG(G/\delta)^{2+\nu}\mathcal E_*$ by \eqref{eq:bad-cost}, with a
constant in place of $\Gamma_G$. The sum is $o(1)\mathcal E_*$.

\hd{Quadratic costs and excess visits.}
By \eqref{eq:pma-skew}, the new form of \eqref{eq:sample-square} is
\[
           \pi\delta W L x_K^2
              \le\frac{C\eta}{\lambda z^6}\frac{f_K^2}{s_v}.
\]
The factor $\eta$ cancels the denominator in $Z_t^2$.
Thus the first $2L$ visits cost at most
$C(\log\lambda)/\lambda$ times $\mathcal E_*$ by
Lemma~\ref{lem:quadratic-cost}. On excess visits the ratio of
quadratic charge to absolute normalized amplitude is at most
$C\lambda z^3(\log\lambda)|x_K|/\eta\le1$.
The proof of Lemma~\ref{lem:excess-loss} with comparison 1 charges
both terms at most $CaG^{3+\nu}\delta^{-1}\mathcal E_*$ per shared
class. This sums to $o(1)\mathcal E_*$.

\hd{Rejected and omitted predictions.}
In Lemma~\ref{lem:rejection-loss} the threshold $|f_K|>aL/2$ for
including a prediction in $D(y)$ is unchanged. In the double count, sum
$w_v n_v\overline D_v$ only over nodes with a rejected prediction.
Both these nodes and the nodes contributing to $D(y)$ passed the
path test, so comparison 1 gives the same bound with a constant in
place of $\Gamma_G$. Current populations are within a factor two
of birth sizes. As in Lemma~\ref{lem:omission-loss}, windows with
$\delta L<1$ cost $O_\lambda(w_v/s_v)$ per visit. For $G>H$ the
sum of lengths is at most $2h$, so the loss per visit is at most
$C w_v\eta\sum_{j:G_j>H} a_j=O_\lambda(\eta)$.
These bounds use comparison 3 and
$\sum_{j:G_j>H}a_j=O_\lambda(H^{-3})$.

\hd{Failed path tests.}
Keeping the factor $h/s_v\le\alpha\eta$ in the same summation
over lengths gives at most $C w_v a\eta$ per visit for class $j$.
For the split $p$ in comparison 2, either
\[
       M_p\ge \eta s_p/(1000G^2)
       \quad\text{or}\quad |x_p^0|\ge \eta/(1000G^2).
\]
In the first case $\eta\sigma_p\le C G^4 M_p^2/s_p$.
In the second, the reference skew is a sum of whole classes
unchanged while $v$ lives. Cauchy--Schwarz gives
$|x_p^0|^2\le C\eta Z_t^2$ at each charged visit to $p$, so
$\eta\le C G^4 Z_t^2$. There are at most $G$ target depths per
ancestor visit. The total charge is at most
\[
              C\sum_{j:G_j>1}a_j G_j^5
                         (\mathcal E_*+\mathcal C_*)=o(1)\mathcal E_* .
\]
This uses the quadratic bound already proved. Adding the losses
in units of normalized gain and multiplying by $\lambda$ gives
the lemma.
\end{proof}

\subsection{Paying for moves and bounding the gaps}\label{sec:pma-leaves}

\begin{proof}[Proof of Theorem~\ref{thm:packed}]
Take $\lambda$ large enough that the gain in
Lemma~\ref{lem:pma-shared} absorbs both costs in
\eqref{eq:pma-telescope}. Thus
\[
       \E\sum_{\rm updates}\Psi_{\rm end}
          \le (3w_*+C_\lambda D)T'\le 4w_*T',
\]
since $w_*\ge \exp(0.9k_*)$ grows faster than $H$.
Consider a visit reaching a crowded leaf. Its potential is at
least $e^{50}w_*$ by \eqref{eq:pma-geometry}, since
\[
   \frac{\log(1+b_*)-\log(1+b_*/2)}{\eta}
                         \ge \frac{64}{1+b_*}.
\]
At a sparse leaf the exponent of the sparse summand is at least
$1.8k_*-1$ by \eqref{eq:pma-stop} and \eqref{eq:pma-geometry}.
Since $w_*\le e^{k_*}$ and $0.8>\log 2$, the potential there
is at least $Hw_*$ for large $H$. Thus if $T_{\rm c}$ and
$T_{\rm s}$ count the updates to the two kinds of leaves,
\begin{equation}
      \E T_{\rm c}\le T'/10,\qquad \E T_{\rm s}\le 4T'/H .
      \label{eq:pma-terminal}
\end{equation}

\hd{Internal moves.}
A replacement costs $O(s)$ after $\lfloor\alpha\eta s\rfloor$
visits, hence $O_\lambda(1/\eta)$ per visit.
As in Section~\ref{sec:finish}, starting and expiring a batch costs
$O_\lambda(zs_g)$ moves. The duration count charges the keys
present at installation, even if some are later deleted. A
surviving recorded subtree still has at most twice its starting
population. At a visit to $g$ the expected charge is therefore
$O_\lambda(z^{11}/\eta)$. The sum of $z_j^{11}\lceil D/G_j\rceil$
over $G_j\le H$ is $O_\lambda(D)$ by \eqref{eq:groupcost}.
All internal moves together cost $O_\lambda(DT'/\eta)$ in
expectation, including the cost of laying out leaves during rebuilds.

\hd{The local packing rule.}
Use the following rule in a small or sparse leaf of integer width
$m$, including a small root. Take $\beta=c_2 b_*$ for a sufficiently small
absolute $c_2>0$. By the density bounds the whole leaf stays
between $1/4$ and $1-2\beta$ full. Bisect to a common depth $r$
with bottom lengths between $L_0$ and $2L_0+1$, where
\[
             L_0=\left\lceil 32\beta^{-1}
                               \log_2(2+\beta m)\right\rceil .
\]
For $m<2L_0$ spread the entire leaf evenly on each visit.
Otherwise at height $i$ from the bottom use density limits
\[
         \frac1{16}+\frac{i}{16r}
           \qquad\text{and}\qquad 1-\beta-\frac{i\beta}{r}.
\]
Use the insertion rule and spacing of keys from the proof of
Lemma~\ref{lem:leaf-cost}. Assign each deletion to the interval
containing the key. Test the new counts and spread
the parent of the highest violating interval, or the affected
bottom interval if there is no violation. Initialize by spreading
the full leaf.

Indeed $r\le\log_2(2+\beta m)$ and even spreading leaves a
discrepancy of at most $2/L_0$ in the density of each descendant.
Taking $\beta\le1/16$, this is at most half the separation between
successive limits on either side. A violation at length $l$ thus
requires $\Omega(\beta l/r)$ updates since the parent or an
ancestor was spread. The disjoint charging by height in
Lemma~\ref{lem:leaf-cost} gives the prefix bound
\[
             O\big(\beta^{-1}\log^2(2+\beta m)\big)
\]
per update beyond setup. Each bottom interval is nonempty and
its contents are a restriction of an even spread at density at
least $1/16$. Thus internal gaps and gaps at both ends have an
absolute constant bound. This holds across adjacent leaves too.
Unused slots after the active prefix lie beyond the last key.

\hd{Total cost.}
For a small leaf $\beta m=O(H^5)$, so its charge is
$O(\eta^{-1}\log^2 H)$ per update. For a sparse leaf we have
$\beta m=O(\epsilon n)$ and can afford $O(\eta^{-1}H^2)$ per
update by \eqref{eq:pma-terminal}. Starting a recursive call
when a crowded leaf is laid out costs linear work, already paid
for by that layout. If a recursive root completes its own quota
before the enclosing leaf is repacked, charge its next setup to
the completed quota at rate $O_\lambda(1/\eta)$ per visit by
\eqref{eq:pma-recursion}.

Charge each call for its own updates and for setting up its
direct recursive calls. We have bounded this charge in expectation
by $C_\lambda T'H/\eta$. The sum of the corresponding charges one
generation below has expectation at most a quarter as much.
Indeed, condition on the enclosing tree and apply the same bound
to each fixed local sequence. By \eqref{eq:pma-recursion}
and \eqref{eq:pma-terminal},
\[
     \E\sum_{\text{direct recursive calls }i}\frac{T_i'}{\eta_i}
           \le \frac{5}{2\eta}\E T_{\rm c}
           \le \frac{T'}{4\eta}.
\]
Summing the geometric series and including the cost of starting
each top-level call proves the movement bound since
$1/\xi=O(\epsilon^{-1}+\log H)$. Every recursive call uses the
entire assigned subarray, so the gap bound across leaves also
holds across calls.

\hd{Word RAM.}
The implementation of Appendix~\ref{sec:ram} applies to the tree
of each call with a few changes. We may round $\epsilon$ down
to a dyadic power, changing $H$ by at most one. For $\epsilon n<1$
direct repacking suffices. All parameters that the algorithm uses
can be compared by integer arithmetic on $O(\log(n+2))$ bits.
In particular, $b_*$ is a ratio of counts, and the orientation
and stopping tests compare $m_0/s$ to rational thresholds.
Take $c_2$ dyadic and use bit length for the logarithm in $L_0$.
The exponential and the log width per key occur only in the proof.

Append the direction of every visit to the packed sign strings,
regardless of update type, and maintain the cuts by live counts.
Index each string up to its quota $h\le\eta n\le 2^H$, so searches
still take $O(H)$ time and appends take constant amortized time.
Within a call, the birth populations of
current nodes at one depth still sum to $O(s_*)$ in a subtree of
current size $s_*$, since each has retained at least a constant
fraction of its birth population. In a nontrivial tree all leaves
have size $\Omega(H^5/\eta)$. Thus even allowing
$O(H^4\log(n+2))$ time per node during an inspection or rebuild
fits in $O_\lambda(s_*)$ time because $\log(n+2)=O(H/\eta)$.
Fresh initialization of a full call uses only median cuts and zero
skews. It reaches small leaves directly, since the total rounding
error in a ratio down any such path is $O(\eta/H^5)$.
Spreading a local interval takes linear time after one division,
whose $O(\log(n+2))$ time fits the per-node rebuild allowance or
the cost of a local update. Maintaining the live list
and finding a local update by rank take $O(\log(n+2))$ time per
call on the path, within its charge. For a tree consisting of a
single small root, charge the $O(\log(n+2))$ setup arithmetic to
the first update or to initialization. A recursive root, even
if small, has $S\eta=\Omega(H^5)$ by \eqref{eq:pma-recursion}.
These bounds, including empty inspections, obey the same geometric
sum as moves.

For space, regard a crowded leaf and its recursive root as two
records at the same depth. Every actual split reduces population
by a constant factor, and requires $\Omega(H^5/\epsilon)$ keys.
Thus there are $O(H)$ depths in the combined tree. The sign
strings use $O(n)$ words in total as in Appendix~\ref{sec:ram},
and the other per-node records fit by the same bottom size bound.
The final local arrays are disjoint. Using one live list and
reusing the temporary space between rebuilds gives $O(n)$ words.
\end{proof}

\hd{Where the extra factor enters.}
The crowded end now costs only a geometric series. At the sparse
end, \eqref{eq:pma-terminal} requires the potential to grow by
a factor $H$ relative to the root to pay for the classical leaf
rule. With the present exponential this takes distance
$\Theta(\eta\log H)$ in log width per key. To keep gaps bounded
we therefore take $\eta=O(1/\log H)$ even for constant $\epsilon$.
This is where the additional $\log H$ in the update bound arises.

\section{Logarithmic updates with bounded gaps}\label{sec:packed-tight}

The extra $\log H$ in Theorem~\ref{thm:packed} comes from keeping
the sparse leaves rare. We can remove it if we allow a different
algorithm inside these leaves. This section proves a reduction.
The only result we need from the companion proof
\emph{A logarithmic movement bound for packed arrays}~\cite{packed-proof}
is its construction at one fixed density. In particular, we need
neither a uniform dependence on $\epsilon$ nor a logarithmic bound
on its running time. That construction keeps several possible
widths for each interval. Only one of them describes the physical
array. The tree outside the sparse leaves still uses a single
layout.

\begin{theorem}\label{thm:packed-tight}
For $0<\epsilon\le 1$, let $H=\lceil\log_2(2+\epsilon n)\rceil$.
There is a randomized packed-memory array for up to $n$ keys in
$\lceil(1+\epsilon)n\rceil$ slots with an absolute constant bound
on gaps between successive live keys for every outcome. Starting
with $N_0$ keys, on any oblivious sequence of $T$ insertions and
deletions the expected number of moves, including initial placement,
is $O(N_0+\epsilon^{-1}TH)$. On the word RAM the expected running
time is $O(n+\epsilon^{-1}TH)$ and the auxiliary space is $O(n)$
words. All implicit constants are absolute.
\end{theorem}

There are two steps. First we show that a sparse leaf can afford
a polylogarithmic amount of auxiliary computation per update of a
smaller PMA. Then we show how to get by with the crowded summand
of the potential in Section~\ref{sec:pma-drift}. This second step
is what removes the need for a large separation between the two
density thresholds.

\subsection{The fixed-density subproblem}\label{sec:fixed-density}

We record the exact interface we use. A gap at an end is the number
of unused slots before the first key or after the last one, measured
within the assigned interval. The end condition matters when we put
two PMAs next to one another.

\begin{lemma}\label{lem:fixed-density}
There are absolute constants $\gamma>0$ and $p$ with the following
property. Start with $q$ keys in $M=\lceil 3q/2\rceil$ slots and
put $J=\lceil\log_2(2+2q)\rceil$. For any fixed sequence of
$V\le\gamma q$ rank updates, one can maintain constant gaps,
including at both ends, for every outcome. Including setup, the
expected number of moves is $O(q+VJ)$. Total expected word RAM time is
$O((q+V)J^p)$ and space is $O(qJ^p)$ words.
\end{lemma}

\begin{proof}
Initialize the construction of~\cite{packed-proof}, Sections~1
and~11, with capacity $2q$ and slack parameter one. Its active
prefix has exactly $M$ slots. The root quota is a fixed positive
fraction of $q$, so we may choose $\gamma$ small enough that all
$V$ updates occur before the root reaches its quota.
Section~11 bounds both end gaps of this prefix.
The movement bound follows from Sections~10--11, including the
initial placement and the last incomplete runs. For bounded $q$
use direct packing, decreasing $\gamma$ if needed. All section
and appendix numbers in the rest of this proof refer to
the companion draft.

\hd{Accounting for computation.}
The cited movement bound does not charge for work on hypothetical
widths. Here we only need a polynomial in $J$ per update, with
arbitrary fixed exponent. We detail why that weaker time bound
holds. Use the finite-precision implementation in Appendix~C
of~\cite{packed-proof}. Round the factor $K^{13/4}$ in the
dominating public trial probability of its Section~6 up to a power
of two as well. This preserves domination and changes the estimate
for possible slots by at most a constant factor. Use the actual
trial probability divided by this new dominating probability on
a possible slot. All rational probabilities can be sampled exactly
in expected polynomial time in their bit lengths, by rejection
from the next power of two.

Write $P(J)$ for a fixed polynomial that may increase from line
to line. The bounds on list lengths, rational bit lengths, public
counters and prediction grids in Appendix~C give $P(J)$ work per
comparison for computing its local tests, including evaluating
all possible marks. Running sums and extrema at the geometric
scales in Appendix~A can be updated online. For each available
prediction, store its origin on the relevant ancestor's clock.
We can then find the prediction and determine when it expires
without replaying the history.
The saved trees of Section~5 make no predictions. There are
$O(J)$ copies per key at each of $O(J)$ depths by the space
accounting in Section~11. In particular a rank update can be
routed in the current tree and all relevant saved trees using
$P(J)$ work, maintaining live counts in each. A scan, copy or
initialization within an interval of $s$ keys uses at most
$O((1+s)P(J))$ work. One can traverse the trees by rank, visiting
the two boundary paths and the intervening subtrees. Each
comparison visited contains a live key, and the same multiplicity
bound applies to the two boundary paths.

Three kinds of work can require more than these update paths.
\begin{enumerate}
\item The public schedule in Section~6 uses only $P(J)$ slots per
update, since $K=O(J^{50})$ and the size rows are geometric. A slot
of size $L$ is possible with probability at most $P(J)/L$. Only
then need we inspect the $O(L)$ ranks in its neighborhood and
the relevant comparisons. The expected cost summed over all
slots is $P(J)$ per update.
\item At a clock root of size $s$, Appendix~B gives conditional
ring probability at most $P(J)/s$ on a trial. This follows for
both types of clocks from the hazard formula and its denominator
bound. Process the size rows in decreasing order as in Section~7,
following the current rank path to each trial. Even an empty ringing
may inspect the whole subtree. A batch has only $P(J)$ distinct
durations, since each is a dyadic length scaled by a power of two
for the depth. Keep these deadlines at the clock root. At each
deadline we can again scan the whole surviving subtree to refresh
contributions, since its population is still $O(s)$. Charging
these scans at the ringing gives expected cost $P(J)$ per update.
\item For changes and their ends, count the population prices
in the movement summary of Section~11, before testing whether
a marked index is the actual one. The prices in Lemma~1 of that
proof include marks with no physical effect. Where the price is
$s/K$, scanning all $s$ keys loses only a factor $K\le P(J)$.
Initial trims, fresh divisions, corrections, returns and public
replacements have their own population charges in Sections~5--10.
In particular, a change that ends a computation below it can close
all affected copies in one traversal from the deepest ones up.
Saved trees have only the copies counted above. A discarded
subtree needs no replay. Each visit to a covered comparison,
including checking a deadline or recording a mark for later
division, takes $P(J)$ work. Local bottom intervals can be
processed in time linear in their charged lengths.
\end{enumerate}
The population charges used in the movement proof total
$O(q+VJ)$ in expectation. Multiplying by a polynomial in $J$
therefore pays for all traversals. The initial tree takes
$O(qP(J))$ expected time to construct. Together with the
update paths this gives the claimed bounds for a sufficiently
large fixed $p$.
\end{proof}

\subsection{Making the auxiliary work affordable}\label{sec:sparse-buckets}

To reduce the cost in Lemma~\ref{lem:fixed-density} to a single
logarithm per update, we group consecutive keys into \emph{buckets}
and run the lemma's algorithm on the bucket identities. Each bucket
gets an interval whose length can vary. We keep the density of each
interval bounded away from both zero and one.

\begin{lemma}\label{lem:sparse-buckets}
For some absolute $\tau>0$, suppose we are given $S$ keys in
an interval of $m$ slots, with $2.7\le m/S\le 2.8$.
For any fixed sequence of $U\le\tau S$ updates we can keep the
gaps, including both end gaps, bounded by an absolute constant.
Expected moves and word RAM time are $O(S+U\log(S+2))$, and
auxiliary space is $O(S)$ words.
\end{lemma}

\begin{proof}
Put $J_0=\lceil\log_2(S+2)\rceil$ and
$B=2^{\lceil\sqrt{J_0}\rceil}$. In this proof $B$ denotes a
bucket size parameter. The two useful properties of
this choice are
\[
                  J_0^p=O(B),\qquad
                  \log^2 B=O(J_0).
\]
If $S<B^2$ or $B<100$, use the two-sided local packing rule
of Section~\ref{sec:pma-leaves} with constant slack on the whole
interval. Its $O(\log^2(S+2))$ prefix charge is then $O(J_0)$.
Otherwise proceed as follows.

\hd{Bucket maintenance.}
Initially divide the list as evenly as possible into
$q=\lceil S/(4B)\rceil$ buckets. Each has between $3B$ and $4B$
keys. Keep each bucket between $2B$ and $6B$ keys. Assign an
insertion to the bucket of its successor, or to the last bucket
at the right end. Delete from the bucket containing the key.
Split an overflowing bucket evenly. On underflow combine the
bucket with its right neighbor, or with its left neighbor at
the right end. If the total is at most $5B$, merge the pair.
Otherwise redistribute their keys evenly. There are always at
least two buckets for sufficiently small $\tau$.

Every new or redistributed bucket has between $5B/2$ and $5B$
keys. The triggering bucket has therefore had at least $B/2$
updates since its last initialization. These sets of updates are
disjoint, since we clear the counts of both participants in a
repair. Thus there are at most $2U/B$ repairs on every prefix.
A split inserts a bucket identity, a merge deletes one, and a
redistribution leaves the list of identities unchanged. In a split
or merge the left bucket keeps its identity. All bucket
contents and ranks are determined by the input, independently
of the random choices below.

\hd{Placing the buckets.}
Partition the $m$ slots into $M=\lceil3q/2\rceil$ consecutive
cells of lengths differing by at most one. Apply
Lemma~\ref{lem:fixed-density} to place the bucket identities in
these $M$ cells, at most one per cell. The number $V$ of updates
to the list of identities satisfies $V\le 2U/B\le 8\tau q$, so
take $\tau\le\gamma/8$. Since $S\ge B^2$ and $B\ge100$,
\[
            \frac{3S}{8B}\le M\le 0.4S/B.
\]
Each cell consequently has between $6.5B$ and $8B$ slots.
A bucket owns its cell and all empty cells up to the next
occupied cell or the end. The first bucket also owns the
leading empty cells. By the gap bound in Lemma~\ref{lem:fixed-density},
each bucket owns only constantly many cells and hence $O(B)$ slots.
Its density is bounded away from both zero and one by absolute
constants.

Inside each bucket run the local packing rule of
Section~\ref{sec:pma-leaves} with fixed density limits appropriate
to this range. Choose an absolute dyadic $0<d<1/4$ so the whole
density stays between $d$ and $1-d$. Use lower limits
$d/4+id/(4r)$ and upper limits $1-d/4-id/(4r)$ at height $i$,
and bottom length $(32/d)\lceil\log_2(m'+2)\rceil$ for an
interval of length $m'$. The same discrepancy and charging
argument gives $O(\log^2 B)$ per update after initialization
and constant gaps at both ends. Test for a bucket repair before
doing local repacking. A repair can directly install the final
layout. Thus the gap guarantee holds also between buckets and at
the two ends of the original interval.

\hd{Movement and computation.}
If an update to the list of bucket identities moves $c$ old
identities, only $O(c+1)$ buckets need new layouts. The endpoints
of a bucket other than the first depend only on its cell and the
cell of its successor, or the end of the array for the last bucket.
Include the edited buckets,
the old and new predecessors of changed identities, and the old
and new first buckets. A merge or split changes the successor
of at most one other surviving identity. Rebuild these intervals
in $O(B(c+1))$ time and moves. For a redistribution $O(B)$
suffices. For each identity touched by the algorithm of
Lemma~\ref{lem:fixed-density}, compare its initial and final cell
numbers before moving any keys. This lets us ignore intermediate
changes of cell. Listing these identities and comparing cell
numbers takes time proportional to the running time of that algorithm.

Lemma~\ref{lem:fixed-density} gives $O((q+V)J_0^p)=O(S+U)$
expected time for that computation including setup and $O(S)$
space. The physical work, including initial placements, is at most
\[
     O\big(S+U\log^2 B+B(U/B+q+VJ_0)\big)
                       =O(S+UJ_0)
\]
in expectation. An order-statistic tree and list links suffice
to find the buckets and maintain the ranks in $O(J_0)$ time per
update. During a repair we can change the bucket pointers of
$O(B)$ keys by one scan. The space is linear.
\end{proof}

\subsection{A one-sided analysis outside the sparse leaves}
\label{sec:packed-one-sided}

\begin{proof}[Proof of Theorem~\ref{thm:packed-tight}]
Use Appendix~\ref{sec:packed} with the following changes.
\begin{enumerate}
\item Take $\xi$ to be the largest dyadic power at most
$\min\{\epsilon/2,1/64\}$. Keep $b_*=m/S-1$ and $\eta=b_*/128$
in each call. Thus $b_*\le1/32$ in the top call.
\item Always take $\rho=+1$. Keep the small and crowded tests
in \eqref{eq:pma-stop}, in the same order. Change the sparse
test to $e^u\ge 11/4$.
\item At every layout of a sparse leaf run the bucket algorithm of
Lemma~\ref{lem:sparse-buckets} in its entire subarray, with
fresh random choices. Discard the instance at the next repacking
or replacement of that leaf.
\end{enumerate}

\hd{Space and order.}
The two inequalities \eqref{eq:pma-edge} are still needed to
compare populations, even though we will use only one of them
for the drift. The proof through \eqref{eq:pma-compare} applies
unchanged to the new interval of allowed ratios. More explicitly,
\eqref{eq:pma-skew} bounds the absolute skew independently of
orientation. The one-edge estimate and \eqref{eq:pma-geometry}
place every actual ratio between
$1+b_*/2-O(\eta/\lambda)$ and $11/4+O(\eta/\lambda)$.
The density is therefore still in $[1/3,1-c_1 b_*]$ for an
absolute $c_1>0$. A crowded leaf satisfies
\eqref{eq:pma-recursion}, so $b_*\le1/32$ in all calls.

At a sparse leaf the ratio crossed $11/4$ in one edge and remains
within $O(\eta/\lambda)$ of it. Thus it is in $[2.7,2.8]$ every
time we start local packing. A leaf born with $s$ keys gets at
most $\alpha\eta s$ updates in its lifetime, and at any new layout
has at least $(1-\alpha\eta)s$ keys. Take $\lambda$ sufficiently
large for the $\tau$ of Lemma~\ref{lem:sparse-buckets}.
Conditioning on the outer tree fixes the local sequence and the
time of its next interruption. The lemma therefore applies to
every such interval. Its setup is charged to the repacking that
started it. In particular we get the required end gaps even if
two consecutive leaves use different algorithms.

\hd{Only crowding needs a potential.}
In one call put $u_*=\log(1+b_*)$ and use
\[
       \Psi_v=\exp\left(\frac{u_*-U_{v,+}}{\eta}\right),
       \qquad w_v=\exp\left(\frac{u_*-u_v}{\eta}\right).
\]
The root has $w_*=1$, and every internal weight is at most
$e^{64}$ by the crowded test. There is no uniform positive
lower bound on $w_v$. The comparison of weights in
Lemma~\ref{lem:pma-shared} used only
$|u_v-u_w|\le C\eta$ on a passing path and one edge above it.
This still bounds their ratio in both directions.

In \eqref{eq:pma-taylor}, use $\rho=+1$ and remove the initial
$C$ on the right. That entire term was for the inactive summand.
Indeed the provisional population for $r=+1$ upper bounds the
child estimate, and the remaining Taylor calculation is exactly
the one for the active summand. Equation~\eqref{eq:pma-variation}
is unchanged. For $T'$ updates the resulting telescope is
\[
 \E\sum_{\rm updates}\Psi_{\rm end}
     \le 2T'+\eta^{-1}(C\mathcal E_*-\mathcal G_*+C\mathcal C_*).
\]
Here the root potential is at most $\exp(\alpha)\le2$.

We need the smaller additive error now available in
Lemma~\ref{lem:pma-shared}. With the new weights its proof gives
\[
  \mathcal G_*\ge c\lambda\mathcal E_*
                 -C_\lambda\eta DT'/H^3,\qquad
  \mathcal C_*\le\mathcal E_* .
\]
The errors from the ideal predictions and from omitting short
windows cost $O_\lambda(w_v/s_v)=O_\lambda(\eta/H^5)$ per visit.
The omitted classes with $G>H$ charge
$O(w_v\eta\sum_{j:G_j>H}a_j)=O_\lambda(\eta/H^3)$ per visit.
All other losses were charged to energy or quadratic cost.
Consequently, for large $\lambda$ and then large $H$,
\[
                  \E\sum_{\rm updates}\Psi_{\rm end}\le 3T'.
\]
A crowded leaf still has potential at least $e^{50}$, so
$\E T_{\rm c}\le T'/10$. We no longer need any bound on the
number of visits reaching sparse leaves.

\hd{Costs.}
The internal costs, small leaves and recursive calls have exactly
the charges of Section~\ref{sec:pma-leaves}. A sparse leaf with
$S$ keys at setup costs $O(S+U\log(S+2))$ in expectation over
any fixed prefix of $U$ updates. We have $\log(S+2)=O(H/\eta)$
since $\log(n+2)=O(H+\log(1/\epsilon))$ and $\eta=O(\epsilon)$.
Counting all $T'$ updates that enter a call, its own work and
the setup of direct recursive calls again cost $O_\lambda(T'H/\eta)$
in expectation. Equation~\eqref{eq:pma-recursion} and the bound
on $\E T_{\rm c}$ give the same factor of $1/4$ per generation
as in Section~\ref{sec:pma-leaves}. The disjoint sparse leaves use linear space
in total. Since $1/\xi=O(1/\epsilon)$, including the cost of
initializing all top-level calls proves the theorem.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@inproceedings{IKR81,
  author    = {Alon Itai and Alan G. Konheim and Michael Rodeh},
  title     = {A Sparse Table Implementation of Priority Queues},
  booktitle = {Proceedings of the 8th International Colloquium on Automata, Languages and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {115},
  pages     = {417--431},
  publisher = {Springer},
  year      = {1981},
  doi       = {10.1007/3-540-10843-2_34},
}

@inproceedings{Willard82,
  author    = {Dan E. Willard},
  title     = {Maintaining Dense Sequential Files in a Dynamic Environment (Extended Abstract)},
  booktitle = {Proceedings of the 14th Annual ACM Symposium on Theory of Computing (STOC)},
  pages     = {114--121},
  year      = {1982},
  doi       = {10.1145/800070.802183},
}

@inproceedings{Willard86,
  author    = {Dan E. Willard},
  title     = {Good Worst-Case Algorithms for Inserting and Deleting Records in Dense Sequential Files},
  booktitle = {Proceedings of the 1986 ACM SIGMOD International Conference on Management of Data (SIGMOD)},
  pages     = {251--260},
  year      = {1986},
  doi       = {10.1145/16894.16879},
}

@article{Willard92,
  author    = {Dan E. Willard},
  title     = {A Density Control Algorithm for Doing Insertions and Deletions in a Sequentially Ordered File in a Good Worst-Case Time},
  journal   = {Information and Computation},
  volume    = {97},
  number    = {2},
  pages     = {150--204},
  year      = {1992},
  doi       = {10.1016/0890-5401(92)90034-D},
}

@inproceedings{BFGKM17,
  author    = {Michael A. Bender and Jeremy T. Fineman and Seth Gilbert and Tsvi Kopelowitz and Pablo Montes},
  title     = {File Maintenance: When in Doubt, Change the Layout!},
  booktitle = {Proceedings of the 28th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
  pages     = {1503--1522},
  year      = {2017},
  doi       = {10.1137/1.9781611974782.98},
}

@phdthesis{Zhang93,
  author    = {Ju Zhang},
  title     = {Density Control and On-Line Labeling Problems},
  school    = {University of Rochester},
  year      = {1993},
}

@phdthesis{kuszmaul-thesis,
  author    = {William Kuszmaul},
  title     = {Randomized Data Structures: New Perspectives and Hidden Surprises},
  school    = {Massachusetts Institute of Technology},
  year      = {2023},
  month     = sep,
  url       = {https://hdl.handle.net/1721.1/155068},
}

@article{BirdSa07,
  author    = {Richard S. Bird and Stefan Sadnicki},
  title     = {Minimal On-Line Labelling},
  journal   = {Information Processing Letters},
  volume    = {101},
  number    = {1},
  pages     = {41--45},
  year      = {2007},
  doi       = {10.1016/j.ipl.2006.07.011},
}

@inproceedings{Dietz82,
  author    = {Paul F. Dietz},
  title     = {Maintaining Order in a Linked List},
  booktitle = {Proceedings of the 14th Annual ACM Symposium on Theory of Computing (STOC)},
  pages     = {122--127},
  year      = {1982},
  doi       = {10.1145/800070.802184},
}

@article{Tsakalidis84,
  author    = {Athanasios K. Tsakalidis},
  title     = {Maintaining Order in a Generalized Linked List},
  journal   = {Acta Informatica},
  volume    = {21},
  number    = {1},
  pages     = {101--112},
  year      = {1984},
  doi       = {10.1007/BF00289142},
}

@inproceedings{DS87,
  author    = {Paul F. Dietz and Daniel D. Sleator},
  title     = {Two Algorithms for Maintaining Order in a List},
  booktitle = {Proceedings of the 19th Annual ACM Symposium on Theory of Computing (STOC)},
  pages     = {365--372},
  year      = {1987},
  doi       = {10.1145/28395.28434},
}

@inproceedings{BCDFZ02,
  author    = {Michael A. Bender and Richard Cole and Erik D. Demaine and Mart{\'\i}n Farach-Colton and Jack Zito},
  title     = {Two Simplified Algorithms for Maintaining Order in a List},
  booktitle = {Proceedings of the 10th Annual European Symposium on Algorithms (ESA)},
  series    = {Lecture Notes in Computer Science},
  volume    = {2461},
  pages     = {152--164},
  publisher = {Springer},
  year      = {2002},
  doi       = {10.1007/3-540-45749-6_17},
}

@inproceedings{DZ90,
  author    = {Paul F. Dietz and Ju Zhang},
  title     = {Lower Bounds for Monotonic List Labeling},
  booktitle = {Proceedings of the 2nd Scandinavian Workshop on Algorithm Theory (SWAT)},
  series    = {Lecture Notes in Computer Science},
  volume    = {447},
  pages     = {173--180},
  publisher = {Springer},
  year      = {1990},
  doi       = {10.1007/3-540-52846-6_87},
}

@article{DSZ04,
  author    = {Paul F. Dietz and Joel I. Seiferas and Ju Zhang},
  title     = {A Tight Lower Bound for Online Monotonic List Labeling},
  journal   = {SIAM Journal on Discrete Mathematics},
  volume    = {18},
  number    = {3},
  pages     = {626--637},
  year      = {2004},
  doi       = {10.1137/S0895480100315808},
}

@article{BKS15,
  author    = {Jan Bul{\'a}nek and Michal Kouck{\'y} and Michael Saks},
  title     = {Tight Lower Bounds for the Online Labeling Problem},
  journal   = {SIAM Journal on Computing},
  volume    = {44},
  number    = {6},
  pages     = {1765--1797},
  year      = {2015},
  doi       = {10.1137/130907653},
  note      = {Preliminary version in STOC 2012},
}

@inproceedings{BKS13,
  author    = {Jan Bul{\'a}nek and Michal Kouck{\'y} and Michael Saks},
  title     = {On Randomized Online Labeling with Polynomially Many Labels},
  booktitle = {Proceedings of the 40th International Colloquium on Automata, Languages, and Programming (ICALP)},
  series    = {Lecture Notes in Computer Science},
  volume    = {7965},
  pages     = {291--302},
  publisher = {Springer},
  year      = {2013},
  doi       = {10.1007/978-3-642-39206-1_25},
}

@inproceedings{Saks18,
  author    = {Michael Saks},
  title     = {Online Labeling: Algorithms, Lower Bounds and Open Questions},
  booktitle = {Proceedings of the 13th International Computer Science Symposium in Russia (CSR)},
  series    = {Lecture Notes in Computer Science},
  volume    = {10846},
  pages     = {23--28},
  publisher = {Springer},
  year      = {2018},
  doi       = {10.1007/978-3-319-90530-3_3},
}

@inproceedings{BCFKKW22,
  author    = {Michael A. Bender and Alex Conway and Mart{\'\i}n Farach-Colton and Hanna Koml{\'o}s and William Kuszmaul and Nicole Wein},
  title     = {Online List Labeling: Breaking the $\log^2 n$ Barrier},
  booktitle = {Proceedings of the 63rd Annual IEEE Symposium on Foundations of Computer Science (FOCS)},
  pages     = {980--990},
  year      = {2022},
  doi       = {10.1109/FOCS54457.2022.00096},
}

@inproceedings{BCFKKKS24,
  author    = {Michael A. Bender and Alex Conway and Mart{\'\i}n Farach-Colton and Hanna Koml{\'o}s and Michal Kouck{\'y} and William Kuszmaul and Michael Saks},
  title     = {Nearly Optimal List Labeling},
  booktitle = {Proceedings of the 65th Annual IEEE Symposium on Foundations of Computer Science (FOCS)},
  pages     = {2253--2274},
  year      = {2024},
  doi       = {10.1109/FOCS61266.2024.00132},
}

@article{BCFKK24,
  author    = {Michael A. Bender and Alex Conway and Mart{\'\i}n Farach-Colton and Hanna Koml{\'o}s and William Kuszmaul},
  title     = {Layered List Labeling},
  journal   = {Proceedings of the ACM on Management of Data},
  volume    = {2},
  number    = {2},
  pages     = {101:1--101:19},
  year      = {2024},
  doi       = {10.1145/3651602},
  note      = {PODS 2024},
}

@inproceedings{MMNS23,
  author    = {Samuel McCauley and Benjamin Moseley and Aidin Niaparast and Shikha Singh},
  title     = {Online List Labeling with Predictions},
  booktitle = {Advances in Neural Information Processing Systems 36 (NeurIPS)},
  pages     = {60278--60290},
  year      = {2023},
  doi       = {10.52202/075280-2633},
}

@article{BenderHu07,
  author    = {Michael A. Bender and Haodong Hu},
  title     = {An Adaptive Packed-Memory Array},
  journal   = {ACM Transactions on Database Systems},
  volume    = {32},
  number    = {4},
  pages     = {26},
  year      = {2007},
  doi       = {10.1145/1292609.1292616},
}

@inproceedings{BBJKMPSSZ16,
  author    = {Michael A. Bender and Jonathan W. Berry and Rob Johnson and Thomas M. Kroeger and Samuel McCauley and Cynthia A. Phillips and Bertrand Simon and Shikha Singh and David Zage},
  title     = {Anti-Persistence on Persistent Storage: History-Independent Sparse Tables and Dictionaries},
  booktitle = {Proceedings of the 35th ACM SIGMOD-SIGACT-SIGAI Symposium on Principles of Database Systems (PODS)},
  pages     = {289--302},
  year      = {2016},
  doi       = {10.1145/2902251.2902276},
}

@inproceedings{DFGK17,
  author    = {William E. Devanny and Jeremy T. Fineman and Michael T. Goodrich and Tsvi Kopelowitz},
  title     = {The Online House Numbering Problem: Min-Max Online List Labeling},
  booktitle = {Proceedings of the 25th Annual European Symposium on Algorithms (ESA)},
  series    = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume    = {87},
  pages     = {33:1--33:15},
  publisher = {Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik},
  year      = {2017},
  doi       = {10.4230/LIPIcs.ESA.2017.33},
}

@misc{TCS500,
  author       = {V{\'a}clav Rozho{\v{n}} and Michal Kouck{\'y}},
  title        = {{TCS500} Benchmark},
  howpublished = {\url{https://vaclavrozhon.github.io/TCS500/}},
  year         = {2026},
  note         = {Problem 234 (TCS-0300), ``Logarithmic randomized online labeling''},
}

@article{BDF05,
  author    = {Michael A. Bender and Erik D. Demaine and Mart{\'\i}n Farach-Colton},
  title     = {Cache-Oblivious {B}-Trees},
  journal   = {SIAM Journal on Computing},
  volume    = {35},
  number    = {2},
  pages     = {341--358},
  year      = {2005},
  doi       = {10.1137/S0097539701389956},
  note      = {Preliminary version in FOCS 2000},
}

@article{BDIW04,
  author    = {Michael A. Bender and Ziyang Duan and John Iacono and Jing Wu},
  title     = {A Locality-Preserving Cache-Oblivious Dynamic Dictionary},
  journal   = {Journal of Algorithms},
  volume    = {53},
  number    = {2},
  pages     = {115--136},
  year      = {2004},
  doi       = {10.1016/j.jalgor.2004.04.014},
}

@inproceedings{BFJ02,
  author    = {Gerth St{\o}lting Brodal and Rolf Fagerberg and Riko Jacob},
  title     = {Cache Oblivious Search Trees via Binary Trees of Small Height},
  booktitle = {Proceedings of the 13th Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
  pages     = {39--48},
  year      = {2002},
}

@inproceedings{WX18,
  author    = {Brian Wheatman and Helen Xu},
  title     = {Packed Compressed Sparse Row: A Dynamic Graph Representation},
  booktitle = {Proceedings of the 2018 IEEE High Performance Extreme Computing Conference (HPEC)},
  pages     = {1--7},
  year      = {2018},
  doi       = {10.1109/HPEC.2018.8547566},
}

@inproceedings{WX21,
  author    = {Brian Wheatman and Helen Xu},
  title     = {A Parallel Packed Memory Array to Store Dynamic Graphs},
  booktitle = {Proceedings of the Symposium on Algorithm Engineering and Experiments (ALENEX)},
  pages     = {31--45},
  year      = {2021},
  doi       = {10.1137/1.9781611976472.3},
}

@inproceedings{PWXB21,
  author    = {Prashant Pandey and Brian Wheatman and Helen Xu and Ayd{\i}n Bulu{\c{c}}},
  title     = {Terrace: A Hierarchical Graph Container for Skewed Dynamic Graphs},
  booktitle = {Proceedings of the 2021 International Conference on Management of Data (SIGMOD)},
  pages     = {1372--1385},
  year      = {2021},
  doi       = {10.1145/3448016.3457313},
}

@misc{packed-proof,
  key       = {Logarithmic movement},
  title     = {A logarithmic movement bound for packed arrays},
  note      = {Companion proof draft, 32 pages. Included with the manuscript as \path{references/logarithmic-pma.pdf}},
}

\end{document}